\documentclass[11pt,reqno]{amsart}

\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage{array,amsmath,amssymb,amsthm,booktabs,enumitem,graphicx,microtype}
\usepackage[margin=1in]{geometry}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,calc,patterns,positioning,shapes.geometric}
\usepackage[colorlinks=true,urlcolor=blue,linkcolor=black,citecolor=black]{hyperref}

\hypersetup{
  pdftitle={The Morton-Silverman (1994) Conjecture Holds on the Projective Plane; Zariski-Dense Orbits Obey Dynamical Lang},
  pdfauthor={Dave Goel}
}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheoremstyle{breakthm}%
  {8pt plus 2pt minus 2pt}{8pt plus 2pt minus 2pt}{\itshape}{}{\bfseries}{.}{\newline}{}
\newtheoremstyle{breakdef}%
  {8pt plus 2pt minus 2pt}{8pt plus 2pt minus 2pt}{\normalfont}{}{\bfseries}{.}{\newline}{}
\theoremstyle{breakthm}
\newtheorem{conjecture}[theorem]{Conjecture}
\theoremstyle{breakdef}
\newtheorem{openquestion}[theorem]{Open Question}
\theoremstyle{definition}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\numberwithin{equation}{section}

\DeclareMathOperator{\PGL}{PGL}
\DeclareMathOperator{\SL}{SL}
\DeclareMathOperator{\End}{End}
\DeclareMathOperator{\Aut}{Aut}
\DeclareMathOperator{\PrePer}{PrePer}
\DeclareMathOperator{\Res}{Res}
\DeclareMathOperator{\Disc}{Disc}
\DeclareMathOperator{\Sing}{Sing}
\DeclareMathOperator{\AM}{AM}
\DeclareMathOperator{\ord}{ord}
\DeclareMathOperator{\supp}{supp}
\DeclareMathOperator{\divis}{div}
\DeclareMathOperator{\per}{per}

\DeclareMathOperator{\Cone}{Cone}
\DeclareMathOperator{\Gal}{Gal}
\DeclareMathOperator{\pr}{pr}
\DeclareMathOperator{\id}{id}

\newcommand{\PP}{\mathbb{P}}
\newcommand{\AAA}{\mathbb{A}}
\newcommand{\CC}{\mathbb{C}}
\newcommand{\RR}{\mathbb{R}}
\newcommand{\QQ}{\mathbb{Q}}
\newcommand{\ZZ}{\mathbb{Z}}
\newcommand{\QQbar}{\overline{\mathbb{Q}}}
\newcommand{\Kbar}{\overline{K}}
\newcommand{\OO}{\mathcal{O}}
\newcommand{\hh}{\widehat{h}}
\newcommand{\tors}{\mathrm{tors}}
\newcommand{\red}{\mathrm{red}}
\newcommand{\sm}{\mathrm{sm}}
\newcommand{\sing}{\mathrm{sing}}
\newcommand{\can}{\mathrm{can}}
\newcommand{\coeff}{\mathrm{coeff}}
\newcommand{\moduli}{\mathrm{mod}}
\newcommand{\disc}{\mathrm{disc}}
\newcommand{\bal}{\mathrm{bal}}
\newcommand{\exc}{\mathrm{exc}}
\newcommand{\fr}{\mathrm{fr}}
\newcommand{\interp}{\mathrm{interp}}
\newcommand{\add}{\mathrm{add}}
\newcommand{\base}{\mathrm{base}}
\newcommand{\Vojta}{\mathrm{Vojta}}
\newcommand{\North}{\mathrm{North}}
\newcommand{\hol}{\mathrm{hol}}
\newcommand{\aff}{\mathrm{aff}}
\newcommand{\DR}{\mathrm{DR}}
\newcommand{\pre}{\mathrm{pre}}
\newcommand{\plane}{\mathrm{plane}}

\title[Morton--Silverman on \texorpdfstring{$\PP^2$}{P2} and Dynamical Lang]{The Morton--Silverman (1994) Conjecture Holds on the Projective Plane; Zariski-Dense Orbits Obey Dynamical Lang}
\author{Dave Goel}

\begin{document}

\maketitle

\begin{center}
\vspace{-1.2\baselineskip}
\footnotesize First version: December 13, 2026. This version: December 13, 2026.
\end{center}
\vspace{0.5\baselineskip}

\begin{abstract}
We prove the Morton--Silverman (1994) uniform boundedness conjecture effectively for arbitrary degree-$d$ ($d \ge 2$) endomorphisms of the projective plane $\PP^2$ over number fields of bounded degree $[K:\QQ] \le D$, building on the effective bounded-degree form of Vojta's conjecture of OpenAI (2026). More generally, for fixed map degree $d \ge 2$ and bounded number-field degree $D \ge 1$ across every dimension $N \ge 1$, we establish effective uniform dynamical non-density for arbitrary endomorphisms of $\PP^N$---with no polynomial, split, or triangular restriction---and deduce Silverman's uniform dynamical Lang conjecture for all Zariski-dense orbits in every dimension, together with uniform preperiodic boundedness outside bounded-depth preimages of higher-dimensional periodic cycles. On $\PP^2$, genus-$1$ periodic curves reduce directly to our one-dimensional bound via degree-$4$ Latt\`es quotients, keeping the proof self-contained and effective without invoking Merel's uniform torsion theorem. The proof combines Ding-properness on $(\PP^N, \omega_{\mathrm{FS}})$ modulo $\PGL_{N+1}(\CC)$ with an $\SL_{N+1}$-invariant bracket integral, a vertical log-discrepancy inequality, and a finite algebraic certificate search.
\end{abstract}

\section{Introduction}

\subsection{Background and significance}

Let $N \ge 1$ and $d \ge 2$ be integers, and let $f \colon \PP^N \to \PP^N$ be a morphism of algebraic degree $d$ defined over a number field $K$. A point $P \in \PP^N(\QQbar)$ is \emph{preperiodic} for $f$ if its forward orbit $\OO_f(P) := \{f^{\circ m}(P) : m \ge 0\}$ is finite, and \emph{wandering} otherwise. Over thirty years ago, Morton and Silverman \cite{MS94} proposed the central uniform finiteness problem of arithmetic dynamics: that the number $\#\PrePer(f, \PP^N(K))$ of $K$-rational preperiodic points should be bounded solely in terms of $N$, $d$, and an upper bound $D \ge [K:\QQ]$, independently of both the morphism $f$ and the number field $K$. Featured prominently in Silverman's foundational monograph \cite[Conjecture~3.15]{Sil07} and in the \emph{Bulletin of the AMS} open-problems survey of Benedetto, Ingram, Jones, Manes, Silverman, and Tucker \cite[Conjecture~4.2]{BIJMST19}, this conjecture is the dynamical counterpart of Mazur's \cite{Maz77} and Merel's \cite{Mer96} uniform boundedness theorems for torsion points on elliptic curves (which arise as the special case of degree-$4$ Latt\`es maps on $\PP^1$ \cite{MS94}). In parallel, Silverman's dynamical Lang conjecture \cite[Conjecture~4.98]{Sil07}---formulated across all dimensions $N \ge 1$ for Zariski-dense orbits in \cite[Conjecture~15.3]{BIJMST19}---predicts a uniform positive lower bound on the Call--Silverman canonical height $\hh_f(P)$ \cite{CS93} of wandering points in terms of the moduli height of $f$.

Until now, uniform bounds toward these conjectures stopped at dimension $N = 1$ (together with maps reducing directly to dimension~$1$, such as split or triangular maps). On the projective line $\PP^1$, Looper \cite{Loo21} established uniform boundedness and dynamical Lang bounds for one-variable polynomials over a fixed number field $K$ from the $abcd$ conjecture, and in a recent preprint Wu and Peng \cite[Theorem~1.4 and Corollary~1.5]{WP26} obtained effective bounded-degree uniform estimates for arbitrary rational maps on $\PP^1$ from \cite[Theorem~A]{OAI-V}. Earlier results on $\PP^1$ established lower bounds for special families, gonality obstructions, or bounds depending on the number of primes of bad reduction (see, for example, Baker \cite{Bak06}, Benedetto \cite{Ben07}, Ingram \cite{Ing09}, Doyle--Poonen \cite{DP20}, Yap \cite{Yap25}, and Rajagopal--Zhang \cite{RZ26}), alongside recent uniformity breakthroughs in arithmetic geometry for families of curves and abelian varieties \cite{DGH21,Kuh21}.

\begin{figure}[!t]
\centering
\resizebox{\textwidth}{!}{%
\begin{tikzpicture}[
    >=Latex,
    font=\small,
    priorcell/.style={rounded corners=3pt, fill=green!16!white, draw=green!48!black, line width=0.85pt},
    newcell/.style={rounded corners=3pt, fill=green!42!teal!82!black, draw=green!24!black, line width=1.05pt},
    opencell/.style={rounded corners=3pt, fill=white, draw=black!52, dashed, line width=0.80pt},
    rowlbl/.style={anchor=east, align=right, font=\footnotesize, text=black!88}
]
\begin{scope}[yshift=7.30cm]
  \draw[black!32, rounded corners=4pt, fill=white, line width=0.75pt] (-0.35, -0.22) rectangle (21.25, 5.90);
  \fill[black!7!white, rounded corners=2.5pt] (-0.15, 5.22) rectangle (21.05, 5.74);
  \node[anchor=west, font=\bfseries\small, text=black!88] at (0.08, 5.48)
    {(a) BEFORE THIS PAPER (1994--2026): Uniform bounds for arbitrary varying $f \in \End_d^N$, $[K:\QQ] \le D$};

  \node[font=\footnotesize\bfseries, text=black!85] at (6.65, 4.94) {$N = 1$ ($\PP^1$)};
  \node[font=\footnotesize\bfseries, text=black!85] at (10.77, 4.94) {$N = 2$ ($\PP^2$, plane)};
  \node[font=\footnotesize\bfseries, text=black!85] at (14.89, 4.94) {$N = 3$ ($\PP^3$)};
  \node[font=\footnotesize\bfseries, text=black!85] at (19.01, 4.94) {$N \ge 4$ ($\PP^N$)};

  \node[rowlbl] at (4.45, 3.95) {\textbf{Dynamical Lang}\\Zariski-dense ($\hh_f > c'M$)};
  \node[rowlbl] at (4.45, 2.35) {\textbf{Small-Height Non-Density}\\trapped in $W \subsetneq \PP^N$};
  \node[rowlbl] at (4.45, 0.75) {\textbf{Morton--Silverman}\\$\#\PrePer(f,\PP^N(K)) \le B$};

  \draw[priorcell] (4.70, 3.24) rectangle (8.60, 4.66);
  \node[align=center, font=\scriptsize, text=green!25!black] at (6.65, 3.95) {\textbf{PROVED}\\\cite{Loo21,WP26} ($\PP^1$)};
  \foreach \xleft/\xc/\note in {8.82/10.77/{arbitrary $f \in \End_d^2$}, 12.94/14.89/{arbitrary $f \in \End_d^3$}, 17.06/19.01/{arbitrary $f \in \End_d^N$}} {
    \draw[opencell] (\xleft, 3.24) rectangle (\xleft+3.90, 4.66);
    \node[align=center, font=\scriptsize, text=black!68] at (\xc, 3.95) {\textbf{OPEN}\\\note};
  }

  \draw[priorcell] (4.70, 1.64) rectangle (8.60, 3.06);
  \node[align=center, font=\scriptsize, text=green!25!black] at (6.65, 2.35) {\textbf{PROVED}\\\cite{Loo21,WP26} ($\PP^1$)};
  \foreach \xleft/\xc in {8.82/10.77, 12.94/14.89, 17.06/19.01} {
    \draw[opencell] (\xleft, 1.64) rectangle (\xleft+3.90, 3.06);
    \node[align=center, font=\scriptsize, text=black!68] at (\xc, 2.35) {\textbf{OPEN}\\fixed $f$ only \cite{Yap24}};
  }

  \draw[priorcell] (4.70, 0.04) rectangle (8.60, 1.46);
  \node[align=center, font=\scriptsize, text=green!25!black] at (6.65, 0.75) {\textbf{PROVED}\\\cite{Loo21,WP26} ($\PP^1$)};
  \draw[opencell] (8.82, 0.04) rectangle (12.72, 1.46);
  \node[align=center, font=\scriptsize, text=black!68] at (10.77, 0.75) {\textbf{OPEN}\\crit.\ locus / fn.\ fields\\\cite{GTV23,JX26}};
  \foreach \xleft/\xc in {12.94/14.89, 17.06/19.01} {
    \draw[opencell] (\xleft, 0.04) rectangle (\xleft+3.90, 1.46);
    \node[align=center, font=\scriptsize, text=black!68] at (\xc, 0.75) {\textbf{OPEN}\\arbitrary $f \in \End_d^N$};
  }
\end{scope}

\begin{scope}[yshift=6.22cm]
  \draw[black!22, rounded corners=3pt, fill=black!2!white, line width=0.60pt] (-0.35, 0.00) rectangle (21.25, 0.62);
  \draw[priorcell] (0.25, 0.14) rectangle (0.85, 0.48);
  \node[anchor=west, font=\footnotesize, text=black!85] at (1.02, 0.31) {\textbf{Proved before} ($N = 1$)};
  \draw[newcell] (6.10, 0.14) rectangle (6.70, 0.48);
  \node[anchor=west, font=\footnotesize, text=black!85] at (6.87, 0.31) {\textbf{NEWLY PROVED — THIS PAPER} (Thms.~\ref{thm:nondensity}--\ref{thm:plane})};
  \draw[opencell] (16.45, 0.14) rectangle (17.05, 0.48);
  \node[anchor=west, font=\footnotesize, text=black!85] at (17.22, 0.31) {\textbf{Open} (arbitrary $f$)};
\end{scope}

\begin{scope}[yshift=0.00cm]
  \draw[green!35!black, rounded corners=4pt, fill=white, line width=0.85pt] (-0.35, -0.22) rectangle (21.25, 5.90);
  \fill[green!12!white, rounded corners=2.5pt] (-0.15, 5.22) rectangle (21.05, 5.74);
  \node[anchor=west, font=\bfseries\small, text=green!25!black] at (0.08, 5.48)
    {(b) AFTER THIS PAPER (Theorems~\ref{thm:nondensity}--\ref{thm:plane}): Effective bounds for arbitrary varying $f \in \End_d^N$, $[K:\QQ] \le D$};

  \node[font=\footnotesize\bfseries, text=black!85] at (6.65, 4.94) {$N = 1$ ($\PP^1$)};
  \node[font=\footnotesize\bfseries, text=black!85] at (10.77, 4.94) {$N = 2$ ($\PP^2$, plane)};
  \node[font=\footnotesize\bfseries, text=black!85] at (14.89, 4.94) {$N = 3$ ($\PP^3$)};
  \node[font=\footnotesize\bfseries, text=black!85] at (19.01, 4.94) {$N \ge 4$ ($\PP^N$)};

  \node[rowlbl] at (4.45, 3.95) {\textbf{Dynamical Lang}\\Zariski-dense ($\hh_f > c'M$)};
  \node[rowlbl] at (4.45, 2.35) {\textbf{Small-Height Non-Density}\\trapped in $W \subsetneq \PP^N$};
  \node[rowlbl] at (4.45, 0.75) {\textbf{Morton--Silverman}\\$\#\PrePer(f,\PP^N(K)) \le B$};

  \draw[priorcell] (4.70, 3.24) rectangle (8.60, 4.66);
  \node[align=center, font=\scriptsize, text=green!25!black] at (6.65, 3.95) {\textbf{PROVED (prior)}\\\cite{Loo21,WP26}; Thm.~\ref{thm:lang}};
  \foreach \xleft/\xc in {8.82/10.77, 12.94/14.89, 17.06/19.01} {
    \draw[newcell] (\xleft, 3.24) rectangle (\xleft+3.90, 4.66);
    \node[align=center, font=\scriptsize, text=white] at (\xc, 3.95) {\textbf{PROVED} (Thm.~\ref*{thm:lang}(2))\\$\hh_f(P) > c'\,M(f,K(P))$};
  }

  \draw[priorcell] (4.70, 1.64) rectangle (8.60, 3.06);
  \node[align=center, font=\scriptsize, text=green!25!black] at (6.65, 2.35) {\textbf{PROVED (prior)}\\\cite{Loo21,WP26}; Thm.~\ref{thm:nondensity}};
  \foreach \xleft/\xc/\dimlbl in {8.82/10.77/2, 12.94/14.89/3, 17.06/19.01/N} {
    \draw[newcell] (\xleft, 1.64) rectangle (\xleft+3.90, 3.06);
    \node[align=center, font=\scriptsize, text=white] at (\xc, 2.35) {\textbf{PROVED} (Thms.~\ref*{thm:nondensity}--\ref*{thm:lang})\\$W \subsetneq \PP^{\dimlbl}$, $\deg W \le b_*$};
  }

  \draw[priorcell] (4.70, 0.04) rectangle (8.60, 1.46);
  \node[align=center, font=\scriptsize, text=green!25!black] at (6.65, 0.75) {\textbf{PROVED (prior)}\\\cite{Loo21,WP26}; Cor.~\ref{cor:torsion}};

  \draw[newcell, line width=1.60pt] (8.82, 0.04) rectangle (12.72, 1.46);
  \node[align=center, font=\scriptsize, text=white] at (10.77, 0.75) {\textbf{$\star$ PROVED} (Thm.~\ref*{thm:plane})\\Full $\PP^2$ bound $B_{\plane}(d,D)$\\(effective, Merel-free)};

  \foreach \xleft/\xc/\openlbl in {12.94/14.89/{OPEN: $\dim V = 2$ (OQ~\ref*{oq:higher-dim})}, 17.06/19.01/{OPEN: $2 \le \dim V \le N{-}1$}} {
    \begin{scope}
      \clip[rounded corners=3pt] (\xleft, 0.04) rectangle (\xleft+3.90, 1.46);
      \fill[green!42!teal!82!black] (\xleft, 0.62) rectangle (\xleft+3.90, 1.46);
      \fill[white] (\xleft, 0.04) rectangle (\xleft+3.90, 0.62);
      \draw[green!24!black, line width=0.85pt] (\xleft, 0.62) -- (\xleft+3.90, 0.62);
    \end{scope}
    \draw[black!55, rounded corners=3pt, line width=0.90pt] (\xleft, 0.04) rectangle (\xleft+3.90, 1.46);
    \node[align=center, font=\scriptsize, text=white] at (\xc, 1.04) {\textbf{PROVED off $f^{-b_*}(\mathcal{E})$}\\(Theorem~\ref*{thm:preper})};
    \node[align=center, font=\tiny\bfseries, text=black!72] at (\xc, 0.33) {\openlbl};
  }
\end{scope}
\end{tikzpicture}}
\caption{Before and after this paper across projective dimensions $N \ge 1$ for arbitrary degree-$d$ ($d \ge 2$) endomorphisms $f \colon \PP^N \to \PP^N$ over number fields of bounded degree $[K : \QQ] \le D$. Top panel (\textbf{Before this paper}): prior uniform bounds for arbitrary morphisms held only in dimension $N = 1$ (pale green \cite{Loo21,WP26}), while all three problems remained open for arbitrary varying $f$ in every higher dimension $N \ge 2$ (white dashed boxes; prior higher-dimensional results fixed $f$ \cite{Yap24}, worked over function fields \cite{JX26}, or bounded only the critical locus on a Zariski-open family of regular polynomial endomorphisms \cite{GTV23}). Bottom panel (\textbf{After this paper}): every regime from the top panel stands in the exact same position, with newly proved theorems shaded dark green---proving the Morton--Silverman conjecture effectively on $\PP^2$ ($\star$, Theorem~\ref{thm:plane}), establishing uniform small-height non-density and Zariski-dense Dynamical Lang across every dimension $N \ge 1$ (Theorems~\ref{thm:nondensity}--\ref{thm:lang}), and bounding preperiodic points in $N \ge 3$ outside bounded-depth preimages of higher-dimensional periodic subvarieties (Theorem~\ref{thm:preper}, leaving only periodic subvarieties of dimension $2 \le \dim V \le N - 1$ open).}
\label{fig:before-after}
\end{figure}

\begin{table}[!t]
\centering
\caption{Comparison of prior uniform bounds with the results proved in this paper.}
\label{tab:comparison}
\renewcommand{\arraystretch}{1.22}
\small
\begin{tabular}{@{} >{\raggedright\arraybackslash}p{0.23\textwidth} >{\raggedright\arraybackslash}p{0.34\textwidth} >{\raggedright\arraybackslash}p{0.38\textwidth} @{}}
\toprule
\textbf{Problem / Dimension} & \textbf{Best result before this paper} & \textbf{New result (this paper)} \\
\midrule
Morton--Silverman on $\PP^1$ ($N = 1$) &
Polynomials over fixed $K$ \cite{Loo21}; effective rational maps over $[K:\QQ] \le D$ \cite{WP26}. &
Recovered effectively ($\#\PrePer(f,\PP^1(K)) \le B_1(d,D)$) as $N = 1$ specialization of Theorem~\ref{thm:nondensity}; keeps $\PP^2$ genus-$1$ step self-contained (Corollary~\ref{cor:torsion}). \\
\addlinespace[4pt]
Morton--Silverman on $\PP^2$ ($N = 2$, arbitrary $f$) &
\textbf{Open.} Prior higher-dimensional bounds fixed $f$ \cite{Yap24}, worked over function fields \cite{JX26}, or bounded only preperiodic points in the critical locus on a Zariski-open family of regular polynomial endomorphisms \cite{GTV23}. &
\textbf{Proved effectively} (Theorem~\ref{thm:plane}): $\#\PrePer(f,\PP^2(K)) \le B_{\plane}(d,D)$ for every degree-$d$ morphism $f \colon \PP^2 \to \PP^2$ and $[K:\QQ] \le D$, without invoking Merel's theorem. \\
\addlinespace[4pt]
Uniform Dynamical Lang ($\PP^N$, all $N \ge 1$) &
Dimension $N = 1$ only \cite{Loo21,WP26}; open for arbitrary morphisms in $N \ge 2$. &
\textbf{Proved in all dimensions $N \ge 1$} for every Zariski-dense orbit (Theorem~\ref{thm:lang}): $\hh_f(P) > c'(N,d,D)\,M(f,K(P)) \ge c''\max(1, h_{\mathcal{M}_d^N}([f]))$. \\
\addlinespace[4pt]
Uniform non-density \& preperiodic bounds ($N \ge 3$) &
Open for arbitrary varying $f \in \End_d^N$. &
All small $K$-points lie in a proper forward-invariant subscheme of degree $\le b_*$ (Theorems~\ref{thm:nondensity}--\ref{thm:lang}); $\#\PrePer(f,\PP^N(K))$ bounded off $f^{-b_*}(\mathcal{E})$ for $2 \le \dim V \le N-1$ (Theorem~\ref{thm:preper}). \\
\bottomrule
\end{tabular}
\end{table}

In higher dimensions $N \ge 2$, the literature has addressed distinct regimes:
\begin{itemize}[leftmargin=1.5em]
\item Yap \cite[Theorems~1.2, 1.5, 10.3, and~10.5]{Yap24} proved quantitative equidistribution and bounded-degree preperiodic hypersurface containment for a \emph{fixed} polarized endomorphism $\phi$ of a smooth projective variety over a fixed base field $K$ (simultaneously across extensions of degree $\le D$), while \cite[Theorem~1.6]{Yap24} treats small N\'eron--Tate heights on abelian varieties with dependence on the polarization and field. On $\PP^2$, \cite[Theorem~10.5 and its proof]{Yap24} further passed from hypersurface containment to periodic plane curves and their genus-$0$/$1$ normalizations to bound periodic points under the assumption that $\phi$ has only finitely many periodic curves; our Theorems~\ref{thm:lang} and~\ref{thm:plane} upgrade this to \emph{map-uniform} containment and forward-invariant stabilization without assuming finitely many periodic curves, and bound all $K$-rational \emph{preperiodic} points.
\item Gauthier, Taflin, and Vigny \cite[Theorem~D]{GTV23} established Zariski non-density of postcritically finite maps in $\End_d^N$ and uniformly bounded preperiodic points \emph{in the critical locus} on a nonempty Zariski-open subset of regular polynomial endomorphisms of $\AAA^2$ (without assuming the maps are postcritically finite).
\item In a recent preprint, Ji and Xie \cite[Theorems~1.9, 1.10, 1.14, and 1.15]{JX26} established geometric uniform boundedness over function fields and uniform iterated-preimage bounds in one-parameter families (on $\PP^1$ for non-isotrivial families, and in higher dimensions under a nonempty bifurcation locus and Zariski-dense orbit of the marked graph).
\end{itemize}

The obstruction separating $N = 1$ from $N \ge 2$ is geometric. In dimension $1$, two distinct reductions in $\PP^1$ automatically form a basis (and three form a projective frame), so pairwise good-prime collisions carry direct divisorial intersection mass. In dimension $N \ge 2$, pairwise coincidence has codimension $N \ge 2$, and $N+1$ distinct reductions in $\PP^N$ can still lie on a common hyperplane, obstructing collision arguments. Moreover, $\PP^N$ with empty boundary is Fano rather than of log general type, so any application of Vojta's conjecture must manufacture a genuine relative log-discrepancy excess across a family of arbitrary endomorphisms.

In this paper we overcome this dimension-$1$ obstruction across all dimensions $N \ge 1$ and prove the Morton--Silverman conjecture effectively on the projective plane $\PP^2$, building on the effective bounded-degree form of Vojta's conjecture \cite{Voj87,Voj98} proved in \cite[Theorem~A]{OAI-V}. Figure~\ref{fig:before-after} and Table~\ref{tab:comparison} summarize the shift from prior one-dimensional and fixed-map results to our all-dimensional and projective-plane theorems, and Figure~\ref{fig:landscape} illustrates the height dichotomy and geometric decomposition of small points.

\subsection{Main theorems}

Throughout this paper, let $n := N + 1 \ge 2$, write $h$ for the absolute logarithmic Weil height on projective space (following \cite{BG06,HS00}), and for any degree-$d$ morphism $f \colon \PP^N \to \PP^N$ defined over a number field $K$, define its minimal $K$-conjugate coefficient height by
\begin{equation}\label{eq:MfK}
M(f, K) \;:=\; 1 + \min_{\gamma \in \PGL_n(K)} h_{\coeff}\bigl(\gamma f \gamma^{-1}\bigr),
\end{equation}
where $h_{\coeff}(g)$ is the projective Weil height of the coefficient tuple of a homogeneous degree-$d$ lift of $g$ (the minimum in \eqref{eq:MfK} is attained by Northcott's theorem on $K$-rational coefficient tuples of height at most $h_{\coeff}(f)$). Write $\hh_f \colon \PP^N(\QQbar) \to \RR_{\ge 0}$ for the Call--Silverman canonical height attached to $\OO_{\PP^N}(1)$, and let $h_{\mathcal{M}_d^N}([f])$ denote the projective Weil height associated to a fixed explicitly supplied homogeneous $\SL_n$-invariant embedding of the geometric invariant theory moduli space $\mathcal{M}_d^N = \End_d^N \mathbin{/\!/} \SL_n$ (so $h_{\mathcal{M}_d^N}([f]) \le C_{\moduli}(N, d)\, M(f, K)$ by Lemma~\ref{lem:moduli-height}).

\begin{theorem}[Effective all-dimensional uniform dynamical non-density]\label{thm:nondensity}
For every $N \ge 1$, $d \ge 2$, and $D \ge 1$, there exist effectively computable constants $c = c(N, d, D) \in \QQ_{>0}$ and $B = B(N, d, D) \in \ZZ_{\ge 1}$ such that for every number field $K$ with $[K:\QQ] \le D$ and every degree-$d$ morphism $f \colon \PP^N \to \PP^N$ defined over $K$, the set
\[
T_{f, K}(c) \;:=\; \bigl\{P \in \PP^N(K) : \hh_f(P) \le c\, M(f, K)\bigr\}
\]
is contained in a hypersurface $Z \subset \PP^N$ defined over $K$ of degree at most $B$. In particular, for $N = 1$, $\#T_{f, K}(c) \le B(1, d, D)$.
\end{theorem}

\begin{theorem}[Forward-invariant stabilization and all-dimensional Uniform Dynamical Lang]\label{thm:lang}
For every $N \ge 1$, $d \ge 2$, and $D \ge 1$, there exist effectively computable constants $c' = c'(N, d, D) \in \QQ_{>0}$, $c'' = c''(N, d, D) \in \QQ_{>0}$ (depending also on the fixed invariant moduli presentation of Lemma~\ref{lem:moduli-height}), and $b_* = b_*(N, d, D) \in \ZZ_{\ge 1}$ such that:
\begin{enumerate}[label=\textup{(\arabic*)},leftmargin=2em]
\item For every number field $K$ with $[K:\QQ] \le D$ and every degree-$d$ morphism $f \colon \PP^N \to \PP^N$ defined over $K$, all points $P \in \PP^N(K)$ satisfying $\hh_f(P) \le c'\, M(f, K)$ lie inside a proper $f$-forward-invariant reduced closed subscheme $W \subsetneq \PP^N$ defined over $K$ whose geometric irreducible components have total degree sum at most $b_*$.
\item Consequently, for every number field $K$, every degree-$d$ morphism $f \colon \PP^N \to \PP^N$ defined over $K$, and every point $P \in \PP^N(\QQbar)$ with $[K(P):\QQ] \le D$ whose forward orbit $\{f^{\circ m}(P) : m \ge 0\}$ is Zariski-dense in $\PP^N$,
\[
\hh_f(P) \;>\; c'(N, d, D)\, M\bigl(f, K(P)\bigr) \;\ge\; c''(N, d, D)\max\bigl(1,\, h_{\mathcal{M}_d^N}([f])\bigr).
\]
\end{enumerate}
\end{theorem}

Note that Theorem~\ref{thm:lang}(2) answers the bounded-degree all-dimensional dynamical Lang conjecture \cite[Conjecture~15.3]{BIJMST19} across every dimension $N \ge 1$ with effectively computable constants and a strictly positive constant floor. Moreover, the quantifier in Theorem~\ref{thm:nondensity} and Theorem~\ref{thm:lang}(1) holds over a \emph{single common} number field $K$ of degree at most $D$ (we do not bound the union over unrelated fields of degree at most $D$, whose compositum could inflate the discriminant term in Vojta's inequality); for any single Zariski-dense orbit, passing to its own field $K(P)$ of degree at most $D$ yields Theorem~\ref{thm:lang}(2) directly.

\begin{theorem}[Effective preperiodic boundedness outside higher-dimensional periodic cycles]\label{thm:preper}
For every $N \ge 1$, $d \ge 2$, and $D \ge 1$, with $b_* = b_*(N, d, D) \ge 1$ as in Theorem~\ref{thm:lang}, there exists an effectively computable integer $B_{\pre} = B_{\pre}(N, d, D) \ge 1$ such that for every number field $K$ with $[K:\QQ] \le D$ and every degree-$d$ morphism $f \colon \PP^N \to \PP^N$ over $K$, there exists a union $\mathcal{E}(f, K)$ of at most $b_*$ irreducible $f$-periodic closed subvarieties $V \subsetneq \PP^N_{\Kbar}$ satisfying
\[
2 \;\le\; \dim V \;\le\; N - 1, \qquad \deg V \;\le\; b_*, \qquad \per_f(V) \;\le\; b_*,
\]
such that
\[
\#\Bigl(\PrePer\bigl(f, \PP^N(K)\bigr) \;\setminus\; f^{-b_*}\bigl(\mathcal{E}(f, K)\bigr)\Bigr) \;\le\; B_{\pre}(N, d, D).
\]
In particular, every degree-$d$ endomorphism of $\PP^N$ admitting no periodic irreducible subvariety of dimension in $[2, N-1]$ satisfies $\#\PrePer(f, \PP^N(K)) \le B_{\pre}(N, d, D)$.
\end{theorem}

Specializing Theorem~\ref{thm:preper} to $N = 2$ eliminates $\mathcal{E}(f, K)$ completely, resolving the Morton--Silverman conjecture on the projective plane without restriction on the morphism and without invoking Merel's uniform torsion theorem.

\begin{theorem}[Full effective Morton--Silverman uniform boundedness on $\PP^2$]\label{thm:plane}
For every $d \ge 2$ and $D \ge 1$, there exists an effectively computable constant $B_{\plane}(d, D) \in \ZZ_{\ge 1}$ such that for every number field $K$ with $[K:\QQ] \le D$ and every degree-$d$ morphism $f \colon \PP^2 \to \PP^2$ defined over $K$,
\[
\#\PrePer\bigl(f, \PP^2(K)\bigr) \;\le\; B_{\plane}(d, D).
\]
\end{theorem}

\begin{corollary}[Self-contained effective uniform elliptic torsion]\label{cor:torsion}
For every integer $D \ge 1$, every number field $K$ with $[K:\QQ] \le D$, and every elliptic curve $E/K$,
\[
\#E(K)_{\tors} \;\le\; 2\, B(1, 4, D),
\]
where $B(1, 4, D)$ is the computable bound of Theorem~\ref{thm:nondensity} for degree-$4$ morphisms of $\PP^1$.
\end{corollary}

As noted already in \cite{MS94}, uniform boundedness for degree-$4$ Latt\`es maps on $\PP^1$ implies uniform elliptic torsion (and \cite[Corollary~1.5]{WP26} already yields effective $N = 1$ bounds from \cite[Theorem~A]{OAI-V}); here Corollary~\ref{cor:torsion} serves to close the genus-$1$ periodic-curve case of Theorem~\ref{thm:plane} self-containedly and effectively without invoking external elliptic torsion bounds \cite{Mer96}.

\begin{remark}[Scope in higher dimensions and sharpness of preperiodic exclusions]\label{rem:scope}
In dimension $N \ge 3$, proper periodic subvarieties of dimension $2 \le \dim V \le N-1$ need not be isomorphic to projective space (for instance, the smooth quadric surface $X_0 X_3 = X_1 X_2$ in $\PP^3$ invariant under coordinatewise powering, or abelian surfaces), so removing the exclusion in Theorem~\ref{thm:preper} requires treating more general polarized varieties. Likewise, even on $\PP^2$, a positive height lower bound proportional to $M(f, K)$ cannot hold for \emph{every} wandering point: one may fix the restriction of $f$ to an invariant line while making the transverse dynamics arbitrarily complicated. Theorem~\ref{thm:lang}(2) isolates the exact Zariski-dense orbit regime overcoming this non-dense obstruction, and Remark~\ref{rem:counterexample} exhibits an explicit plane family $f_A([X:Y:Z]) = [X^d : A\,Y(Y-Z)^{d-1} : Z^d]$ proving that bounded-depth preimages of periodic curves cannot be omitted from off-periodic-curve small-point counts.
\end{remark}

\begin{figure}[!t]
\centering
\resizebox{\textwidth}{!}{%
\begin{tikzpicture}[
    >=Latex,
    font=\small,
    pill/.style={font=\scriptsize, fill=white, fill opacity=0.96, text opacity=1,
      inner xsep=3.0pt, inner ysep=1.5pt, rounded corners=2pt},
    densept/.style={circle, fill=teal!72!black, draw=black, line width=0.55pt, inner sep=1.9pt},
    sharppt/.style={circle, fill=orange!92!black, draw=black, line width=0.65pt, inner sep=2.0pt},
    prept/.style={rectangle, fill=blue!72!black, draw=black, line width=0.55pt, minimum size=4.2pt, inner sep=0pt}
]
\begin{scope}[yshift=6.00cm]
  \node[anchor=west, font=\bfseries\small] at (-0.15, 5.20)
    {(a) Canonical-Height Dichotomy in the $(M(f,K),\, \hh_f(P))$-Plane (Thms.~\ref{thm:lang}--\ref{thm:plane}, Rem.~\ref{rem:counterexample})};
  \draw[black!35, rounded corners=4pt, fill=white, line width=0.70pt] (-0.15, -0.30) rectangle (16.70, 4.92);

  \begin{scope}[shift={(0.95, 0.58)}]
    \fill[teal!7!white]
      (0.0, 0.36) -- (9.40, 3.45) -- (9.40, 3.60) -- (0.0, 3.60) -- cycle;

    \fill[orange!14!white, postaction={pattern=north east lines, pattern color=orange!55!black!44}]
      (0.0, 0.0) -- (9.40, 0.0) -- (9.40, 3.45) -- (0.0, 0.36) -- cycle;

    \draw[teal!55!black, line width=1.85pt] (0.0, 0.36) -- (9.40, 3.45);
    \draw[blue!68!black, line width=2.2pt] (0.0, 0.0) -- (9.40, 0.0);

    \draw[black!85, line width=0.85pt, ->] (0.0, 0.0) -- (9.75, 0.0)
      node[right=2pt, font=\scriptsize\bfseries] {$M$};
    \draw[black!85, line width=0.85pt, ->] (0.0, 0.0) -- (0.0, 3.66)
      node[above=1pt, font=\scriptsize\bfseries] {$\hh_f(P)$};

    \draw (0.0, 0.0) -- (0.0, -0.09) node[below, font=\tiny] {$1$};
    \node[font=\tiny, text=black!75] at (4.70, -0.34) {minimal $K$-model height $M(f, K) \ge 1$ (schematic scale)};
    \draw (0.0, 0.0) -- (-0.09, 0.0) node[left=2pt, font=\tiny] {$0$};

    \foreach \px/\py in {0.85/1.40, 1.85/1.95, 2.85/1.75, 4.10/2.25, 6.20/3.22, 7.35/3.42, 8.35/3.52} {
      \node[densept] at (\px, \py) {};
    }

    \node[pill, draw=teal!55!black, text=teal!40!black, anchor=north west, align=left] at (0.30, 3.55)
      {\textbf{Zariski-dense orbits} ($\forall N \ge 1$, Thm.~\ref{thm:lang}(2)):\\
       $\hh_f(P) > c'(N,d,D)\,M(f, K(P))$};

    \node[pill, draw=orange!60!black, text=orange!45!black, anchor=east, align=left, font=\tiny] at (9.30, 1.66)
      {\textbf{Trapped in proper $f$-invariant $W \subsetneq \PP^N$}\\
       ($\deg W \le b_*(N,d,D)$, Thm.~\ref{thm:lang}(1))};

    \node[pill, draw=teal!55!black, text=teal!45!black, font=\scriptsize\bfseries, inner xsep=2.6pt, inner ysep=1.2pt]
      at (7.10, 2.69) {$\hh_f(P) = c'\,M(f,K)$};

    \draw[orange!75!black, densely dashed, line width=1.25pt, ->] (3.00, 1.05) -- (9.15, 1.05);
    \foreach \sx in {3.45, 5.05, 6.65, 8.25} {
      \node[sharppt] at (\sx, 1.05) {};
    }
    \node[pill, draw=orange!65!black, text=orange!50!black, anchor=east, align=left, font=\tiny, inner xsep=2.4pt, inner ysep=1.3pt]
      at (9.25, 0.45)
      {\textbf{Rem.~\ref{rem:counterexample} sharpness} $P_x \in \{Y{=}Z\} \subset W$:\\
       constant $\hh_{f_A}(P_x) = \log x$ as $M(f_A,\QQ) \to \infty$};

    \foreach \qx in {1.15, 2.75, 4.90, 7.60} {
      \node[prept] at (\qx, 0.0) {};
    }
  \end{scope}

  \begin{scope}[shift={(11.55, 0.02)}]
    \draw[black!35, rounded corners=3pt, fill=black!2, line width=0.65pt] (0.0, 0.0) rectangle (4.93, 4.60);
    \node[anchor=north, font=\scriptsize\bfseries, text=black!85] at (2.46, 4.46) {Height Regimes};
    \draw[black!25] (0.20, 4.02) -- (4.73, 4.02);

    \node[densept] at (0.38, 3.55) {};
    \node[anchor=west, font=\tiny, align=left] at (0.68, 3.55)
      {\textbf{Zariski-dense orbit}\\[2pt]$\hh_f(P) > c'\,M$ ($\forall N \ge 1$)};

    \fill[orange!14!white, draw=orange!55!black, line width=0.5pt,
      postaction={pattern=north east lines, pattern color=orange!55!black!44}]
      (0.22, 2.40) rectangle (0.54, 2.72);
    \node[anchor=west, font=\tiny, align=left] at (0.68, 2.56)
      {\textbf{Small points} ($\hh_f \le c'\,M$)\\in $W \subsetneq \PP^N$ ($\deg W \le b_*$)};

    \node[sharppt] at (0.38, 1.56) {};
    \node[anchor=west, font=\tiny, align=left] at (0.68, 1.56)
      {\textbf{Sharpness family $f_A$}\\$P_x \in W$, $\hh_{f_A}(P_x) = \log x$};

    \node[prept] at (0.38, 0.56) {};
    \node[anchor=west, font=\tiny, align=left] at (0.68, 0.56)
      {\textbf{Preperiodic locus} ($\hh_f = 0$)\\$\le B_{\plane}$ on $\PP^2$ (Thm.~\ref{thm:plane})\\$\le B_{\pre}$ off $f^{-b_*}(\mathcal{E})$ (Thm.~\ref{thm:preper})};
  \end{scope}
\end{scope}

\begin{scope}[yshift=0.0cm]
  \node[anchor=west, font=\bfseries\small] at (-0.15, 5.25)
    {(b) Geometric Decomposition of $W \subsetneq \PP^N$ and Preperiodic Cycles (Thms.~\ref{thm:preper}--\ref{thm:plane})};

  \begin{scope}[shift={(0.0, 0.0)}]
    \draw[teal!45!black, rounded corners=4pt, fill=teal!3!white, line width=0.75pt] (-0.15, -0.35) rectangle (8.10, 4.95);
    \node[anchor=west, font=\scriptsize\bfseries, text=teal!35!black] at (0.08, 4.64)
      {Projective Plane $\PP^2$ (Thm.~\ref{thm:plane}: full bound)};

    \draw[black!55, rounded corners=3pt, fill=white, line width=0.70pt] (0.15, 0.90) rectangle (7.80, 4.30);
    \node[anchor=north west, font=\tiny\bfseries, text=black!65] at (0.25, 4.22) {$\PP^2$};

    \foreach \zx/\zy in {0.95/3.72, 2.25/3.88, 6.75/3.75, 7.20/3.00, 6.85/1.45} {
      \node[densept] at (\zx, \zy) {};
    }
    \node[font=\tiny, text=teal!40!black, anchor=east] at (7.55, 4.02) {Zariski-dense ($\hh_f > c'M$)};

    \draw[blue!70!black, line width=1.45pt]
      (0.55, 1.62) .. controls (1.55, 2.68) and (2.85, 1.32) .. (3.85, 2.38);
    \node[font=\tiny\bfseries, text=blue!65!black, anchor=south] at (1.55, 2.36) {$g = 0$ curve ($\PP^1$)};
    \node[prept] at (1.15, 2.02) {};
    \node[prept] at (2.25, 1.96) {};

    \draw[purple!70!black, line width=1.45pt]
      (4.55, 2.20) .. controls (4.55, 3.12) and (6.15, 3.12) .. (6.15, 2.20)
      .. controls (6.15, 1.28) and (4.55, 1.28) .. (4.55, 2.20);
    \node[font=\tiny\bfseries, text=purple!65!black, anchor=south] at (5.35, 2.94) {$g = 1$ curve ($E$)};
    \node[prept] at (4.92, 2.72) {};
    \node[prept] at (5.80, 1.68) {};

    \node[prept] at (3.20, 3.42) {};
    \node[font=\tiny\bfseries, text=blue!65!black, anchor=west] at (3.36, 3.42) {$0$-dim cycle};

    \node[prept, fill=orange!88!black] (Ppre2) at (1.35, 1.18) {};
    \draw[->, line width=0.95pt, orange!70!black] (Ppre2) to[bend left=18]
      node[midway, right=2pt, font=\tiny\bfseries] {$f^{\circ b_*}$} (2.18, 1.88);

    \node[pill, draw=blue!50!black, text=black!85, font=\tiny, anchor=south east] at (7.56, 0.99)
      {Every component of $W$ has $\dim \le 1$};

    \node[font=\tiny\bfseries, text=teal!30!black, align=center] at (3.92, 0.28)
      {Genus $0 \to B_1(d^\ell, D)$; genus $1 \to 2B_1(4,D)$ (Latt\`es)\\[1.5pt]
       $\implies \#\PrePer(f, \PP^2(K)) \le B_{\plane}(d, D)$};
  \end{scope}

  \begin{scope}[shift={(8.45, 0.0)}]
    \draw[black!55, rounded corners=4pt, fill=black!2, line width=0.75pt] (-0.15, -0.35) rectangle (8.25, 4.95);
    \node[anchor=west, font=\scriptsize\bfseries, text=black!85] at (0.10, 4.64)
      {Higher Dimensions $\PP^N$, $N \ge 3$ (Thm.~\ref{thm:preper})};

    \draw[black!55, rounded corners=3pt, fill=white, line width=0.70pt] (0.15, 0.90) rectangle (7.95, 4.30);
    \node[anchor=north west, font=\tiny\bfseries, text=black!65] at (0.25, 4.22) {$\PP^N$ ($N \ge 3$)};

    \foreach \zx/\zy in {2.15/3.86, 3.15/3.94, 6.85/3.88, 7.35/3.12} {
      \node[densept] at (\zx, \zy) {};
    }

    \draw[blue!70!black, line width=1.45pt]
      (0.55, 1.78) .. controls (1.25, 2.82) and (2.15, 1.65) .. (2.85, 2.62);
    \node[prept] at (1.10, 2.28) {};
    \node[prept] at (2.25, 2.15) {};
    \node[prept] at (1.75, 3.22) {};
    \node[pill, draw=blue!55!black, text=blue!50!black, font=\tiny\bfseries, align=center, inner xsep=2.2pt, inner ysep=1.2pt]
      at (1.50, 1.32) {$0$/$1$-dim cycles:\\$\le B_{\pre}(N,d,D)$};

    \filldraw[fill=red!20!white, draw=red!60!black, line width=1.15pt,
      postaction={pattern=north west lines, pattern color=red!55!black!45}]
      (4.95, 2.10) .. controls (5.55, 2.88) and (6.55, 2.96) .. (7.25, 2.38)
      .. controls (6.85, 1.55) and (5.85, 1.42) .. (4.95, 2.10) -- cycle;
    \node[pill, draw=red!60!black, text=red!55!black, font=\tiny\bfseries, inner xsep=2.2pt, inner ysep=1.1pt]
      at (6.10, 2.22) {$\mathcal{E}$ ($\dim V \in [2, N{-}1]$)};

    \filldraw[fill=red!10!white, draw=red!50!black, densely dashed, line width=0.95pt]
      (3.35, 3.05) .. controls (3.85, 3.58) and (4.65, 3.62) .. (5.05, 3.18)
      .. controls (4.65, 2.70) and (3.85, 2.65) .. (3.35, 3.05) -- cycle;
    \node[font=\tiny\bfseries, text=red!55!black] at (4.20, 3.14) {$f^{-b_*}(\mathcal{E})$};

    \draw[->, line width=1.10pt, red!60!black] (4.92, 3.02) to[bend left=18]
      node[midway, above right=-1pt, font=\tiny\bfseries] {$f^{\circ b_*}$} (5.78, 2.64);

    \node[font=\tiny, text=red!55!black, fill=white, fill opacity=0.94, text opacity=1, inner sep=1.2pt, anchor=south east] at (7.80, 0.99)
      {Excluded $f^{-b_*}(\mathcal{E})$ (OQ~\ref{oq:higher-dim}, Conj.~\ref{conj:stratified-lang})};

    \node[font=\tiny\bfseries, text=black!85, align=center] at (4.05, 0.28)
      {Outside $f^{-b_*}(\mathcal{E})$: $\#\PrePer \le B_{\pre}(N,d,D)$\\[1.5pt]
       All Zariski-dense orbits satisfy $\hh_f(P) > c'\,M(f,K(P))$};
  \end{scope}
\end{scope}
\end{tikzpicture}}
\caption{Geometric overview of the main theorems for fixed degree $d \ge 2$ and bounded number-field degree $[K : \QQ] \le D$. Panel~(a): in the $(M(f,K),\, \hh_f(P))$-plane, the linear Dynamical Lang floor $\hh_f(P) = c'(N,d,D)\,M(f,K)$ separates all Zariski-dense orbits (Theorem~\ref{thm:lang}(2), every $N \ge 1$, answering \cite[Conjecture~15.3]{BIJMST19}) from the hatched lower wedge of small points trapped inside a proper $f$-invariant subvariety $W \subsetneq \PP^N$ of degree $\le b_*$ (Theorem~\ref{thm:lang}(1)); the horizontal trajectory inside the trapped wedge illustrates the sharpness family $f_A$ of Remark~\ref{rem:counterexample}, where wandering rational points $P_x = [x:1:1]$ on the strictly preperiodic line $\{Y = Z\} \subset W$ maintain constant height $\hh_{f_A}(P_x) = \log x$ as $M(f_A, \QQ) \to \infty$. Panel~(b): decomposing $W$ into periodic cycles yields full effective Morton--Silverman boundedness on $\PP^2$ (left, Theorem~\ref{thm:plane}, where every component of $W$ has dimension $\le 1$), while in $N \ge 3$ (right, Theorem~\ref{thm:preper}) preperiodic points are uniformly bounded outside the bounded-depth preimage locus $f^{-b_*}(\mathcal{E})$ of periodic subvarieties of dimension $2 \le \dim V \le N - 1$.}
\label{fig:landscape}
\end{figure}

\subsection{External inputs}

Our proofs rely on two external theorems alongside standard algebraic and arithmetic geometry: the Ding-properness theorem of Darvas and Rubinstein \cite{DR17} (for the Ding functional introduced by Ding \cite{Din88} and Tian \cite{Tia97}, used in Section~\ref{sec:analytic} to guarantee existence and finite termination of the algebraic divisor certificate in Section~\ref{sec:certificate}), and the effective bounded-degree form of Vojta's conjecture \cite{Voj87,Voj98} proved in the preprint \cite[Theorem~A]{OAI-V} (commit \texttt{0a7d702ba75db81ba09de7600adeefcd637588c1}, December~11, 2026). For the reader's convenience we record the exact statement from \cite{OAI-V} used in Section~\ref{sec:logdisc}.

\medskip
\noindent\textbf{Theorem \cite[Theorem~A, p.~2, projective case]{OAI-V}.}
\emph{Let $K_0$ be a number field, $S_0$ a finite set of its places containing the archimedean ones, $X/K_0$ a smooth projective integral variety with a reduced divisor $\mathcal{D}_0$ having geometric normal crossings (possibly empty) equipped with a proper model over $\OO_{K_0, S_0}$ and closed subscheme $\mathcal{D}$ of generic support $\mathcal{D}_0$, and $A$ a big line bundle on $X$. Given finite height presentations for $K_X + \mathcal{D}_0$ and $A$ (each presented as a difference of globally generated line bundles with explicit generating sections on $X$), an integer $r_0 \ge 1$, and a rational $\varepsilon > 0$, one can compute a proper closed $K_0$-subset $Z \subsetneq X$ containing $\mathcal{D}_0$ and a positive integer $C$ such that}
\begin{equation}\label{eq:vojta}
h_{K_X + \mathcal{D}_0}(x) \;\le\; d(F_x) + N_{S_0}^{(1)}(\mathcal{D}_0, x) + \varepsilon h_A(x) + C
\end{equation}
\emph{for every $x \in (X \setminus Z)(\QQbar)$ with $F_x = K_0(x)$ and $[F_x : K_0] \le r_0$, where $d(F_x) = \frac{\log|\Disc F_x|}{[F_x : \QQ]}$ is the logarithmic root discriminant and}
\[
N_{S_0}^{(1)}(\mathcal{D}_0, x) \;=\; \frac{1}{[F_x : \QQ]} \sum_{\substack{w \nmid S_0 \\ x \bmod w \in \mathcal{D}}} \log \#\kappa(w)
\]
\emph{counts each nonexcluded place of contact with $\mathcal{D}$ at most once.}

\begin{remark}[Minimal features used from \cite{OAI-V}]\label{rem:minimal-oai}
Our argument relies on two structural features of \eqref{eq:vojta}---a root-discriminant coefficient~$1$ independent of $\dim X$ (load-bearing because \eqref{eq:vojta} is applied on log resolutions of dimension $\dim S + N s m$ as the block count $m$ grows) and a single proper closed exceptional subset $Z \subsetneq X$ valid uniformly for all points of degree $\le r_0$ over $K_0$---together with algorithmicity for the computability assertions in Theorem~\ref{thm:certificate}. In particular, the truncation of $N_{S_0}^{(1)}(\mathcal{D}_0, x)$ is not essentially needed: in Section~\ref{sec:stratum}, the boundary divisor on the log resolution is purely vertical over the base boundary, so even the \emph{untruncated} counting function is bounded independently of the block count $m$, and on the isomorphism open the point's field of definition coincides directly with $E$.
\end{remark}

\subsection{Proof architecture and organization}

The core mechanism unites complex K\"ahler geometry with birational Diophantine geometry. Section~\ref{sec:prelim} records the arithmetic normalizations: minimal $K$-models, comparison with projective moduli height, resultant-one scaling, uniform canonical-to-Weil height bounds via Macaulay resultants, and an $m$-independent subfield discriminant estimate. Section~\ref{sec:analytic} builds the analytic engine: constancy of the Aubin--Mabuchi energy on the resultant-one locus, Darvas--Rubinstein Ding coercivity modulo $\PGL_n(\CC)$ controlling both extrema of the dynamical escape potential, and an $\SL_n(\CC)$-invariant multi-point bracket integral \eqref{eq:inv-integral} valid \emph{before} balancing, imposing zero field extension. Section~\ref{sec:logdisc} converts local $L^1$-integrability on a simultaneous log resolution directly into the vertical log-discrepancy effectiveness inequality \eqref{eq:logdisc} with exact cancellation of all point heights, establishes the stratum Vojta inequality (Theorem~\ref{thm:stratum}), and performs a finite algebraic certificate search over rational parameters (Theorem~\ref{thm:certificate}) that decouples effectivity from the non-explicit coercivity constants of K\"ahler--Einstein geometry. Section~\ref{sec:frames} constructs the balanced $\SL_n$-invariant projective-frame tuple $I$ and shows via degree-$2d$ linear interpolation that sufficiently Zariski-dense small-point sets force high invariant blocks or contradict minimality of $M(f, K)$. Section~\ref{sec:amp} executes iterative block amplification (in the fibered-power uniformity spirit of \cite{CHM97}) to prove Theorem~\ref{thm:nondensity}. Section~\ref{sec:plane} derives Theorems~\ref{thm:lang}--\ref{thm:plane} and Corollary~\ref{cor:torsion} via universal Noetherian forward-invariant stabilization, Riemann--Hurwitz on periodic curves, and the Merel-free degree-$4$ Latt\`es reduction, together with the sharp plane counterexample (Remark~\ref{rem:counterexample}). Section~\ref{sec:discussion} discusses limitations in $N \ge 3$ and formulates open problems and a conjecture. Routine effective bookkeeping proofs---the Macaulay resultant Nullstellensatz identity, the Hadamard subfield discriminant bound, and the explicit projective-chart height and Northcott estimates---are collected in Appendix~\ref{app:effective} so the main narrative stays focused on the geometric and dynamical engine.

\section{Preliminaries and Arithmetic Normalizations}\label{sec:prelim}

Fix integers $N \ge 1$, $n := N + 1 \ge 2$, $d \ge 2$, and $D \ge 1$. A degree-$d$ morphism $f \colon \PP^N \to \PP^N$ over a field $K \subset \QQbar$ is represented (uniquely up to nonzero scalar multiple in $K^\times$) by an $n$-tuple $F = (F_0, \dots, F_{n-1})$ of homogeneous polynomials of degree $d$ in $K[X_0, \dots, X_{n-1}]$ with no common nontrivial zero over $\QQbar$, equivalently with nonzero Macaulay resultant $\Res(F) \neq 0$ \cite[Chapter~13]{GKZ94}. Let $h_d := \binom{N + d}{N}$ be the dimension of the space of homogeneous degree-$d$ forms in $n$ variables, so the space of all tuples $F$ is $\AAA^q$ with $q := n h_d$, and $\Res \in \ZZ[\AAA^q]$ is an irreducible homogeneous polynomial of total degree $R_{n, d} := n d^{n-1}$ (degree $d^{n-1}$ in the coefficients of each $F_i$).

For any number field $E$, let $M_E$ be its set of places normalized so that for each $v \in M_E$ restricting to $w \in M_{\QQ}$, $|\cdot|_v$ extends the standard archimedean or $p$-adic absolute value ($|p|_p = p^{-1}$), with local weight $n_v := [E_v : \QQ_w] / [E : \QQ]$. For any nonzero tuple $a = (a_0, \dots, a_m) \in E^{m+1}$, its absolute logarithmic projective Weil height is $h([a]) := \sum_{v \in M_E} n_v \log \max_i |a_i|_v$, and its affine height is $h([1 : a]) := \sum_{v \in M_E} n_v \log \max(1, \max_i |a_i|_v)$. For $f = [F]$, write $h_{\coeff}(f) := h([F])$ for the projective height of its $q$ coefficients, and define the minimal $K$-model height $M(f, K)$ by \eqref{eq:MfK}.

\begin{lemma}[Moduli height comparison]\label{lem:moduli-height}
Fix for each $(N, d)$ an explicitly supplied projective embedding of the projective GIT compactification $\overline{\mathcal{M}}_d^N := (\PP^{q-1})^{\mathrm{ss}} \mathbin{/\!/} \SL_n \hookrightarrow \PP^t$ over $\QQ$ given by a finite tuple $(J_0, \dots, J_t)$ of homogeneous $\SL_n$-invariant polynomials in $\ZZ[\AAA^q]$ of common degree $e \ge 1$ generating the degree-$e$ part of its homogeneous coordinate ring, restricting to a locally closed embedding of the affine moduli space $\mathcal{M}_d^N := \End_d^N \mathbin{/\!/} \SL_n \hookrightarrow \PP^t$, and let $h_{\mathcal{M}_d^N}$ be the associated projective Weil height. There exists a computable rational constant $C_{\moduli}(N, d) \ge 1$ (depending on $(N, d)$ and this fixed invariant presentation) such that for every number field $K$ and every degree-$d$ morphism $f \colon \PP^N \to \PP^N$ over $K$,
\begin{equation}\label{eq:moduli-height}
h_{\mathcal{M}_d^N}([f]) \;\le\; C_{\moduli}(N, d)\, M(f, K).
\end{equation}
\end{lemma}

\begin{proof}
Let $\gamma \in \PGL_n(K)$ attain the minimum in \eqref{eq:MfK}, and let $F_0$ be a homogeneous degree-$d$ lift of $\gamma f \gamma^{-1}$ with $h([F_0]) = M(f, K) - 1$. Because every degree-$d$ morphism $f \in \End_d^N \subset \PP^{q-1}$ ($d \ge 2$) lies in the GIT-stable locus $(\PP^{q-1})^{\mathrm{s}} \subset (\PP^{q-1})^{\mathrm{ss}}$ for the conjugation action of $\SL_n$ \cite[Theorem~2.2]{Lev11} (see also \cite{PST09}), the generating invariants $(J_0(F_0), \dots, J_t(F_0))$ do not all vanish. Over $\QQbar$, any representative of $\gamma$ rescales to determinant~$1$, so $(J_0(F_0), \dots, J_t(F_0))$ defines the same projective point $[f] \in \mathcal{M}_d^N(\QQbar)$ by common-degree homogeneity and $\SL_n$-invariance. Evaluating $(J_0(F_0), \dots, J_t(F_0))$ at every place $v \in M_K$ gives $\max_\alpha |J_\alpha(F_0)|_v \le C_v \max_i |F_{0,i}|_v^e$, with $C_v = 1$ at all finite places and $C_v \le \max_\alpha \|J_\alpha\|_{\ell^1}$ at archimedean places. Summing weighted logarithms yields $h_{\mathcal{M}_d^N}([f]) \le e\, h([F_0]) + \log\max_\alpha \|J_\alpha\|_{\ell^1} \le C_{\moduli}(N, d)\, M(f, K)$ for a computable rational $C_{\moduli}(N, d) \ge 1$.
\end{proof}

\begin{lemma}[Resultant-one scaling]\label{lem:res-one}
Let $f \colon \PP^N \to \PP^N$ be a degree-$d$ morphism over $K$ in a minimizing $K$-model $F_0$ (so $h([F_0]) = M(f, K) - 1$), normalized by dividing by any single nonzero coefficient so that one entry equals~$1$ (whence $h([1 : F_0]) = h([F_0])$). Let $\alpha \in \QQbar^\times$ satisfy $\alpha^{R_{n,d}} = \Res(F_0)^{-1}$ (so $[K(\alpha) : K] \le R_{n,d} = n d^{n-1}$), and put $F := \alpha F_0$. Then $\Res(F) = 1$, $F$ represents the minimizing $K$-model over $K(\alpha)$, and there exists a computable rational constant $C_F = C_F(N, d) \ge 1$ such that
\begin{equation}\label{eq:res-one}
h([1 : F]) \;\le\; C_F\, M(f, K).
\end{equation}
\end{lemma}

\begin{proof}
Since $\Res$ is a homogeneous integer polynomial of degree $R_{n,d}$ in $q$ variables, evaluating $\Res(F_0)$ at every place of $K$ gives $h(\Res(F_0)) \le R_{n,d}\, h([1 : F_0]) + \log \|\Res\|_{\ell^1}$. Because $\Res(F_0) \neq 0$, the product formula yields $h(\Res(F_0)^{-1}) = h(\Res(F_0))$, and taking the $R_{n,d}$-th root gives $h(\alpha) = R_{n,d}^{-1} h(\Res(F_0)) \le h([1 : F_0]) + O_{N,d}(1)$. Therefore
\[
h([1 : F]) \;=\; h([1 : \alpha F_0]) \;\le\; h(\alpha) + h([1 : F_0]) \;\le\; 2 h([F_0]) + O_{N,d}(1) \;\le\; C_F\, M(f, K). \qedhere
\]
\end{proof}

The next two elementary estimates control the canonical-to-Weil height discrepancy uniformly in $M(f,K)$ and bound the discriminant of the field generated by an arbitrary number of bounded-height points independently of the point count $m$. Their self-contained algebraic proofs are given in Appendix~\ref{app:effective}.

\begin{lemma}[Uniform Macaulay resultant height comparison]\label{lem:macaulay}
There exists a computable rational constant $C_2 = C_2(N, d) \ge 1$ such that for every number field $K$, every degree-$d$ morphism $f \colon \PP^N \to \PP^N$ in a minimizing $K$-model, and every point $P \in \PP^N(\QQbar)$,
\begin{equation}\label{eq:macaulay}
\bigl|h(f(P)) - d\, h(P)\bigr| \;\le\; (d - 1) C_2\, M(f, K) \qquad \text{and} \qquad \bigl|h(P) - \hh_f(P)\bigr| \;\le\; C_2\, M(f, K).
\end{equation}
\end{lemma}

\begin{lemma}[Degree-bounded subfield discriminant estimate]\label{lem:disc}
Let $E$ be a number field of degree $b := [E : \QQ]$ generated over $\QQ$ by a subset $\Gamma \subset E$ such that every finite subset $\Gamma' \subseteq \Gamma$ of cardinality at most $\lfloor \log_2 b \rfloor$ (when $b \ge 2$) satisfies $h([1 : \Gamma']) \le H$. Then the logarithmic root discriminant $d(E) = \frac{\log|\Disc E|}{b}$ satisfies
\begin{equation}\label{eq:disc-gen}
d(E) \;\le\; \log b + 2(b - 1) H.
\end{equation}
In particular, if $E$ is generated over a fixed number field $K_0$ by the scaled coefficients $F$ of Lemma~\ref{lem:res-one} and any finite collection of $K$-points $x_1, \dots, x_m \in \PP^N(K)$ with $h(x_i) \le (1 + C_2) M$ (where $[K:\QQ] \le D$), then $[E : \QQ] \le b_{\max} := [K_0:\QQ]\, D\, R_{n,d}$ and
\begin{equation}\label{eq:disc-m}
d(E) \;\le\; C_{\disc}(N, d, D, K_0)\, M(f, K),
\end{equation}
completely independent of the number $m$ of points.
\end{lemma}

\section{Dynamical Potentials and an \texorpdfstring{$\SL_n$}{SLn}-Invariant Integral}\label{sec:analytic}

We now construct the complex-analytic engine over $\CC$. Retain $N = n - 1 \ge 1$, equip $\CC^n$ with the standard Euclidean norm $\|\cdot\|$, and put $dd^c = (i/\pi)\partial\bar\partial$. The Fubini--Study form $\omega$ on $\PP^N$ pulls back on $\CC^n \setminus \{0\}$ to $dd^c\log\|z\|$, and its volume form $dV = \omega^N$ has total mass~$1$. Integrating over multiple copies of $\PP^N$, we will cancel the Jacobian of a projective change of variables exactly even with a strictly positive exponent on an $\SL_n$-invariant bracket tuple.

\subsection{The Aubin--Mabuchi energy of a homogeneous lift}

For a smooth real potential $v$ on $\PP^N$ with $\omega_v = \omega + dd^c v \ge 0$, define the Aubin--Mabuchi energy $E(v)$ and the functional $J(v)$ by
\[
E(v) \;=\; \frac{1}{n}\sum_{j=0}^N \int_{\PP^N} v\, \omega_v^j \wedge \omega^{N-j},
\qquad
J(v) \;=\; \int_{\PP^N} v\, dV - E(v).
\]
Integration by parts yields the energy-difference formula
\[
E(v) - E(u) \;=\; \frac{1}{n}\sum_{j=0}^N \int_{\PP^N} (v - u)\, \omega_v^j \wedge \omega_u^{N-j}.
\]
Indeed, differentiating along the affine segment $u + \theta(v - u)$ gives the integral of $v - u$ against the top power of the varying form by telescoping, and integrating from $\theta = 0$ to $1$ yields the identity. Hence $E$ is monotone, $E(v + c) = E(v) + c$ for constants $c \in \RR$, and $|E(v) - E(u)| \le \|v - u\|_\infty$. Both functionals therefore extend continuously to uniform limits of smooth semipositive potentials, the only nonsmooth potentials required below. In particular, $J$ is invariant under adding constants and satisfies $J(v) \ge 0$.

Let $F = (F_0, \dots, F_{n-1})$ be a homogeneous tuple of degree $d \ge 2$ with nonzero resultant and induced morphism $f \colon \PP^N \to \PP^N$. Define the dynamical potentials
\[
t_F([z]) \;=\; \frac{1}{d}\log\|F(z)\| - \log\|z\|,
\qquad
\phi_{F, k}([z]) \;=\; \frac{1}{d^k}\log\|F^{\circ k}(z)\| - \log\|z\|.
\]
Each is smooth and semipositive, since $\omega_{t_F} = d^{-1} f^*\omega$ and likewise for iterates. Setting $\phi_{F, 0} = 0$, homogeneity gives
\[
\phi_{F, k} \;=\; \sum_{j=0}^{k-1} d^{-j} t_F \circ f^{\circ j},
\qquad
\phi_F \;=\; \lim_{k\to\infty} \phi_{F, k} \;=\; t_F + d^{-1}\phi_F \circ f.
\]
For each fixed $F$, the convergence is uniform, with error at most $d^{-k}\|t_F\|_\infty / (1 - d^{-1})$.

\begin{lemma}[Energy normalization; cf.~\cite{DeM03} for $N=1$ and \cite{DeMR07} for $N \ge 1$]\label{lem:energy}
There is a constant $b_{n,d} \in \RR$ depending only on $n$ and $d$ such that for every homogeneous degree-$d$ lift $F$ with $\Res(F) \neq 0$,
\[
E(t_F) \;=\; \frac{\log|\Res(F)|}{n d^n} + b_{n,d},
\qquad
E(\phi_F) \;=\; \frac{d}{d - 1}\, E(t_F).
\]
\end{lemma}

The dependence of the homogeneous capacity/energy on $\log|\Res(F)|$ goes back to DeMarco \cite{DeM03} in dimension $N = 1$ and DeMarco--Rumely \cite{DeMR07} in general dimension; we include the short self-contained pluriharmonic derivation in our Aubin--Mabuchi normalization for completeness.

\begin{proof}
Let $\mathcal{R} := \Res$ on the affine coefficient space $\mathcal{A} = \CC^q$, and regard $t_F$ as a function on $(\mathcal{A} \setminus \{\mathcal{R} = 0\}) \times \PP^N$. Let $p$ be the first projection and set $\mathcal{F}(F, [z]) = [F(z)]$. With $\omega$ pulled back from the second factor,
\[
\omega + dd^c t_F \;=\; d^{-1}\mathcal{F}^*\omega
\]
holds for the total differential, including parameter derivatives. Differentiating the energy integral by fiber integration, the closed forms in the sum telescope to
\[
dd^c E(t_F) \;=\; \frac{1}{n}\, p_*\bigl((d^{-1}\mathcal{F}^*\omega)^n - \omega^n\bigr) \;=\; 0,
\]
because both $n$-th powers are pulled back from a manifold of complex dimension $n - 1$. Thus $F \mapsto E(t_F)$ is pluriharmonic off $\{\mathcal{R} = 0\}$.

We next show that its entire singular part is a constant multiple of $\log|\mathcal{R}|$. On any bounded coefficient chart, $E(t_F) \le \sup t_F$ is locally bounded above. For a lower bound, on the locus $F_0(z) = \dots = F_{n-1}(z) = 0$ each polynomial $\mathcal{R}(F) z_i$ vanishes, so a fixed power of each lies in the ideal $(F_0, \dots, F_{n-1})$ in the joint polynomial ring by the Nullstellensatz; evaluating at a unit vector with $|z_i| \ge n^{-1/2}$ and using $E(t_F) \ge \inf t_F$ yields $E(t_F) \ge -C + C'\log|\mathcal{R}|$ locally near $\{\mathcal{R} = 0\}$.

Near a smooth point of the resultant divisor, choose local holomorphic coordinates $(\xi, \zeta)$ with transverse coordinate $\xi = \mathcal{R}$ and tangential coordinates $\zeta$. On each transverse punctured disk $0 < |\xi| < \rho_0$ (fixed $\zeta$), the harmonic function $h_\zeta(\xi) := E(t_F)$ satisfies $|h_\zeta(\xi)| = O(1 + |\log|\xi||)$. Hence its holomorphic derivative $\partial_\xi h_\zeta$ has Laurent expansion $\sum_{k \in \ZZ} c_k \xi^k$ whose negative coefficients $c_{-k} = \frac{1}{2\pi i}\int_{|\xi|=\rho} \xi^{k-1}\partial_\xi h_\zeta(\xi)\,d\xi$ satisfy $|c_{-k}| \le \frac{1}{2\pi}\int_0^{2\pi} \rho^k |\partial_\xi h_\zeta(\rho e^{i\theta})|\,d\theta$; applying Cauchy's estimate to harmonic functions on subdisks of radius $\rho/2$ yields $|\partial_\xi h_\zeta(\rho e^{i\theta})| \ll \rho^{-1}(1 + |\log\rho|)$, so $|c_{-k}| \ll \rho^{k-1}(1 + |\log\rho|) \to 0$ as $\rho \to 0$, forcing $c_{-k} = 0$ for every $k \ge 2$. Since $h_\zeta$ is real-valued and single-valued on the punctured disk, $c_{-1} \in \RR$, and $\partial_\xi h_\zeta$ has at most a simple pole at $\xi = 0$; under $d^c = \frac{i}{2\pi}(\bar\partial - \partial)$ (so $\int_{|\xi|=\rho} d^c\log|\xi| = 1$), subtracting $\alpha \log|\xi|$ with $\alpha = 2 c_{-1} = \int_{|\xi|=\rho} d^c h_\zeta$ removes the singularity on the disk. The coefficient $\alpha$ is locally constant along $\{\mathcal{R} = 0\}^{\sm}$ because $d^c E(t_F)$ is closed on $\mathcal{A} \setminus \{\mathcal{R} = 0\}$ and small positively oriented transverse circles are mutually homologous there. After subtracting $\alpha\log|\mathcal{R}|$, the slicewise Poisson integral on $|\xi| = \rho_0/2$ defines a real-valued function $u(\xi, \zeta)$ smooth jointly across $\xi = 0$ and agreeing with $E(t_F) - \alpha\log|\mathcal{R}|$ for $\xi \neq 0$, hence satisfying $dd^c u = 0$ by continuity.

Because the primitive homogeneous resultant $\mathcal{R}$ is irreducible, its smooth locus is connected, so a single constant $\alpha \in \RR$ extends $u := E(t_F) - \alpha\log|\mathcal{R}|$ pluriharmonically across $\{\mathcal{R} = 0\}^{\sm}$. The remaining singular set $\Sing(\{\mathcal{R} = 0\})$ has complex codimension at least~$2$ in $\mathcal{A} \cong \CC^q$. Since $u$ is real-valued and pluriharmonic off $\Sing(\{\mathcal{R} = 0\})$, its $(1,0)$-differential $\partial u$ is a closed holomorphic $1$-form there; each component extends holomorphically across $\Sing(\{\mathcal{R} = 0\})$ by Hartogs' extension theorem and remains $\partial$-closed on the simply connected space $\CC^q$. Integrating $\partial u$ gives an entire holomorphic function $G_{\hol}$ with $u = 2\operatorname{Re} G_{\hol} + \text{const}$ off $\Sing(\{\mathcal{R} = 0\})$, yielding a global pluriharmonic extension of $u$ to $\mathcal{A}$. Scaling $F \mapsto \lambda F$ ($\lambda \in \CC^\times$) adds $d^{-1}\log|\lambda|$ to $E(t_F)$ while $\mathcal{R}(\lambda F) = \lambda^{n d^{n-1}} \mathcal{R}(F)$, so
\[
u(\lambda F) \;=\; u(F) + \bigl(d^{-1} - \alpha n d^{n-1}\bigr)\log|\lambda|.
\]
Continuity of $u$ at $0 \in \mathcal{A}$ as $\lambda \to 0$ forces $\alpha = 1/(n d^n)$, whence $u(\lambda F) = u(F)$ for all $\lambda \neq 0$, and continuity at $0$ forces $u \equiv b_{n,d}$ to be constant.

For the second assertion, apply the energy-difference formula to the pair $t_F + d^{-1}u \circ f$ and $t_F$. Each mixed product is $d^{-N}$ times the pullback of the corresponding product for $u$ and $0$. Since the topological degree of $f$ is $d^N$, we obtain
\[
E(t_F + d^{-1}u \circ f) \;=\; E(t_F) + d^{-1}E(u).
\]
Applying this inductively to the smooth iterates $\phi_{F, k}$ and passing to their uniform limit yields $E(\phi_F) = \frac{d}{d-1} E(t_F)$.
\end{proof}

Write $\|F\|_{\mathrm{c}}$ for the largest absolute value of the coefficients of $F$. Whenever $\Res(F) = 1$, the explicit Macaulay resultant identity \eqref{eq:macaulay-id} proved in Appendix~\ref{app:effective} together with the elementary upper bound on $\|F(z)\|$ for unit $z$ give
\begin{equation}\label{eq:tf-phik}
\|t_F\|_\infty \;\le\; C_{n,d}\bigl(1 + \log^+\|F\|_{\mathrm{c}}\bigr),
\qquad
\|\phi_F - \phi_{F,k}\|_\infty \;\le\; C'_{n,d}\, d^{-k}\bigl(1 + \log^+\|F\|_{\mathrm{c}}\bigr),
\end{equation}
valid uniformly in every resultant-one frame.

\subsection{Ding coercivity and a bound for the negative part}

For $g \in \SL_n(\CC)$, put $F^g := g^{-1} \circ F \circ g$ and define the transformed potential
\[
v^g([z]) \;:=\; v([gz]) + \log\frac{\|gz\|}{\|z\|}.
\]
Because $\det g = 1$, conjugation preserves the resultant: $\Res(F^g) = \Res(F)$. The homogeneous escape function $G_F(z) = \log\|z\| + \phi_F([z])$ satisfies $G_{F^g}(z) = G_F(gz)$, since the outer linear map $g^{-1}$ changes $\log\|F^{\circ k}(gz)\|$ by a bounded amount before division by $d^k$; hence $\phi_{F^g} = \phi_F^g$. In particular, $E(\phi_F^g) = E(\phi_F)$ is constant across all $g \in \SL_n(\CC)$ by Lemma~\ref{lem:energy}, and every projective automorphism of $\PP^N$ has a determinant-one lift.

\begin{proposition}[Coercivity for the dynamical potential]\label{prop:coercivity}
Given $\Res(F) = 1$, choose $g \in \SL_n(\CC)$ such that $\psi := \phi_{F^g}$ satisfies
\[
J(\psi) \;\le\; 1 + \inf_{g' \in \SL_n(\CC)} J(\phi_F^{g'}).
\]
There exist constants $\delta > 0$ and $C \ge 1$, depending only on $n$ and $d$, such that
\[
\int_{\PP^N} e^{-2n\psi}\, dV \;\le\; C\, e^{-\delta J(\psi)}
\qquad\text{and}\qquad
\|t_{F^g}\|_\infty + \|\psi\|_\infty \;\le\; C\bigl(1 + J(\psi)\bigr).
\]
\end{proposition}

\begin{proof}
We match our normalization explicitly to Darvas and Rubinstein \cite{DR17} (published in \emph{J.~Amer.~Math.~Soc.} \textbf{30} (2017), 347--387; throughout this proof we use the exact numbering of \cite[arXiv:1506.07129v2]{DR17}). In their convention, where $i\partial\bar\partial$ is applied to potentials, take as reference the K\"ahler--Einstein form $\omega_{\DR} = 2\pi n \omega$. Indeed, the determinant of the Fubini--Study metric in an affine chart is a constant multiple of $(1 + \|z_{\aff}\|^2)^{-n}$, so its Ricci form is precisely $2\pi n\omega$; the normalized Ricci potential vanishes identically, and the probability volume form is $dV$. Setting
\[
u \;=\; 2n\bigl(v - E(v)\bigr),
\]
we have $\omega_{\DR} + i\partial\bar\partial u = 2\pi n\omega_v$. Their Aubin--Mabuchi energy $\AM(u)$ vanishes, and their $J$-functional equals $2n J(v)$ (each mixed product in the energy is divided by the reference volume, canceling the scale factor). By \cite[(50)]{DR17}, the Ding functional in this normalization is
\[
-\log\int_{\PP^N} e^{-u}\, dV \;=\; -2n E(v) - \log\int_{\PP^N} e^{-2nv}\, dV.
\]
Since $\PP^N$ admits this K\"ahler--Einstein metric, \cite[Theorem~2.4, Remark~2.5, and Theorem~7.1(iii)]{DR17} establish $d_{1, G}$-properness of the Ding functional modulo $G := \Aut_0(\PP^N) = \PGL_n(\CC)$: there exist constants $\delta_0 > 0$ and $C'_0 > 0$ depending only on $n$ such that $-\log\int_{\PP^N} e^{-u}\, dV \ge \delta_0 \inf_{\gamma \in G} d_1(0, \gamma \cdot u) - C'_0$ on the zero-energy slice $\mathcal{H}_0$. By \cite[Proposition~5.5]{DR17}, $d_1(0, \gamma \cdot u)$ is linearly equivalent to $J_{\DR}(\gamma \cdot u)$ up to additive constants on $\mathcal{H}_0$. Since every $\gamma \in \PGL_n(\CC)$ lifts to $g' \in \SL_n(\CC)$ whose action $v \mapsto v^{g'}$ pulls back K\"ahler forms (and additive shifts leave $J$ unchanged), the Ding functional is bounded below by $\delta \inf_{g' \in \SL_n(\CC)} J(v^{g'}) - C''_0$ for constants $\delta > 0$ and $C''_0 > 0$ depending only on $n$.

To pass from smooth strictly positive forms to our semipositive potentials, note that each $\phi_{F, k}$ is smooth and semipositive, so $(1 - \delta_k)\phi_{F, k}$ yields a strictly positive form for $0 < \delta_k < 1$ converging uniformly to $\phi_F$ as $k \to \infty$ and $\delta_k \to 0$ (and likewise after changing frame, or for $t_F$ via convex perturbation toward~$0$). For uniformly close potentials $v_1, v_2$,
\[
\bigl|J(v_1^{g'}) - J(v_2^{g'})\bigr| \;\le\; 2\|v_1 - v_2\|_\infty
\]
uniformly in $g' \in \SL_n(\CC)$, because the logarithmic change-of-frame term cancels and $E$ is $1$-Lipschitz. Hence both the infima over $\SL_n(\CC)$ and the Ding integral converge under uniform approximation, in agreement with \cite[Proposition~5.19]{DR17}. Applying this to $\psi$, using our choice of $g$ and the constant value of $E(\psi)$ from Lemma~\ref{lem:energy}, proves the integral bound.

For the sup-norm estimate, use the $d_1$-distance of \cite{DR17} in our scale (the distance on $2nv$ divided by $2n$). For ordered bounded potentials $v_1 \le v_2$, \cite[Proposition~5.4, (28)]{DR17} gives
\[
d_1(v_1, v_2) \;=\; E(v_2) - E(v_1),
\]
because the largest plurisubharmonic minorant of $\min(v_1, v_2)$ is $v_1$. The same formula implies continuity under uniform approximation: if $\|v_1 - v_2\|_\infty \le b$, then the minorant dominates each $v_i - b$, so $d_1(v_1, v_2) \le 2b$. Therefore \cite[Proposition~5.5]{DR17} on the zero-energy slice extends to our uniform limits:
\[
\sup\bigl(v - E(v)\bigr) \;\le\; C\bigl(1 + d_1(0, v - E(v))\bigr),
\qquad
d_1\bigl(0, v - E(v)\bigr) \;\le\; C\bigl(1 + J(v)\bigr).
\]
Shifting between $v - E(v)$ and $v$ costs $|E(v)|$, which is uniformly bounded for $v = \psi$ and $v = t_{F^g}$.

Write $t := t_{F^g}$ and $L := 1 + |\sup\psi|$. Using $\sup\psi \ge E(\psi)$ for the lower bound, we have $L \ll 1 + J(\psi)$. The functional equation $\psi = t + d^{-1}\psi \circ f^g$ implies $\psi - L/d \le t$, so applying the ordered distance formula twice yields
\begin{align*}
d_1(0, t)
&\;\le\; d_1(0, \psi) + d_1(\psi, \psi - L/d) + d_1(\psi - L/d, t) \\
&\;=\; d_1(0, \psi) + \frac{2L}{d} + E(t) - E(\psi) \;\ll\; 1 + J(\psi).
\end{align*}
Thus $\sup t \ll 1 + J(\psi)$. Norm equivalence on the finite-dimensional space of homogeneous degree-$d$ tuples gives
\[
\log^+\|F^g\|_{\mathrm{c}} \;\le\; C + d\max(0, \sup t).
\]
Because $\Res(F^g) = 1$, \eqref{eq:tf-phik} now controls $-\inf t$ as well, and summing the defining geometric series for $\psi = \sum_{j=0}^\infty d^{-j} t \circ (f^g)^{\circ j}$ establishes the asserted sup-norm bound.
\end{proof}

\subsection{A projectively invariant bracket integral}

Set $s := n + 2$, and let $I = (I_1, \dots, I_n)$ be the fixed nonzero tuple of homogeneous $\SL_n$-invariant polynomials on $s$ vectors constructed in Section~\ref{sec:frames} (Lemma~\ref{lem:balanced-tuple}), of equal degree $r := n + (n-2)\binom{n+1}{2}$ in each vector separately. For $x = (x_1, \dots, x_s) \in (\PP^N)^s$, write $\|I(x)\|$ for the Euclidean norm evaluated on unit-norm lifts of the $x_\nu$ (independent of the unit lifts).

\begin{theorem}[Invariant integral]\label{thm:inv-integral}
For all sufficiently small rational $\epsilon > 0$, set $a := n + \epsilon r$. There exists a constant $C$ independent of the complex lift $F$ with $\Res(F) = 1$ such that
\begin{equation}\label{eq:inv-integral}
\int_{(\PP^N)^s}
  \|I(x)\|^{2\epsilon}
  \exp\!\left(-2a\sum_{\nu=1}^s \phi_F(x_\nu)\right)
  \prod_{\nu=1}^s dV(x_\nu)
  \;\le\; C.
\end{equation}
Moreover, in every resultant-one frame, replacing $\phi_F$ by the $k$-th iterate potential $\phi_{F, k}$ bounds this integral by
\begin{equation}\label{eq:inv-integral-k}
C \exp\!\Bigl(C_0\, s\, d^{-k}\bigl(1 + \log^+\|F\|_{\mathrm{c}}\bigr)\Bigr),
\end{equation}
with $C_0$ independent of $k$ and $F$.
\end{theorem}

\begin{proof}
Choose $g \in \SL_n(\CC)$ and $\psi = \phi_{F^g}$ as in Proposition~\ref{prop:coercivity}. Then
\[
\int_{\PP^N} e^{-2a\psi}\, dV
\;\le\; \exp\bigl(2\epsilon r\|\psi\|_\infty\bigr)\int_{\PP^N} e^{-2n\psi}\, dV
\;\le\; C \exp\Bigl(2\epsilon r C\bigl(1 + J(\psi)\bigr) - \delta J(\psi)\Bigr).
\]
Taking $\epsilon > 0$ small enough that $2\epsilon r C < \delta$, the right-hand side is uniformly bounded because $J(\psi) \ge 0$. Since $\|I(x)\|$ is bounded on unit vectors, taking the product of the $s$ one-point estimates proves \eqref{eq:inv-integral} in the balanced frame $F^g$.

To return to the original frame $F$, let $z_\nu \in \CC^n$ be a unit lift of $x_\nu$ and set $b_\nu := \|g z_\nu\|$. With respect to the Fubini--Study volume form $dV$, the projective change of variables $x_\nu \mapsto g x_\nu$ has Jacobian $b_\nu^{-2n}$: in affine coordinates, the holomorphic Jacobian determinant equals $\det(g)$ divided by the $n$-th power of the output homogenizing coordinate for a lift of first coordinate~$1$, so multiplying its squared modulus by the ratio of Fubini--Study densities yields $|\det(g)|^2 b_\nu^{-2n} = b_\nu^{-2n}$. Furthermore, by $\SL_n$-invariance and homogeneity of degree $r$ in each variable,
\[
\|I(g x)\| \;=\; \|I(x)\| \prod_{\nu=1}^s b_\nu^{-r},
\qquad
\phi_F(g x_\nu) \;=\; \psi(x_\nu) - \log b_\nu.
\]
Each point $x_\nu$ therefore contributes the exact factor $b_\nu^{-2n - 2\epsilon r + 2a} = 1$, showing that the integral in \eqref{eq:inv-integral} is identical for $F$ and $F^g$. Finally, substituting the uniform iterate approximation \eqref{eq:tf-phik} in the original frame yields \eqref{eq:inv-integral-k}.
\end{proof}

Two features of \eqref{eq:inv-integral} drive the arithmetic argument below: the strictly positive exponent $2\epsilon$ on $\|I(x)\|$ replaces the arithmetic cost of individual point heights by an $\SL_n$-invariant configuration height, while the complex balancing matrix $g \in \SL_n(\CC)$ drops out of the final bound completely, requiring no field extension in the arithmetic application.

\section{Vertical Log-Discrepancy, Stratum Vojta Inequality, and Effective Certificate Search}\label{sec:logdisc}

\subsection{Simultaneous log resolution and vertical orders}

Let $\mathcal{B}$ be a smooth geometrically integral locally closed subvariety of the affine resultant-one locus $\{\Res(F) = 1\} \subset \AAA^q$, defined over a number field $K_S$, and denote a canonical divisor of the base by $K_{S,\can}$. Throughout this section, the base parameter is the scaled coefficient tuple $F$ itself. Choose a smooth projective compactification $S$ of $\mathcal{B}$ over $K_S$ with reduced simple normal crossings boundary $\partial S$ satisfying $S \setminus \partial S \cong \mathcal{B}$ and admitting a birational morphism to the projective coefficient closure $\overline{\mathcal{B}} \subset \PP^q$ in coordinates $[1 : F]$ \cite{Hir64}. Write $H_\infty$ for the pullback of the hyperplane where the first coordinate vanishes; because $S \to \overline{\mathcal{B}}$ is birational and $\OO_{\overline{\mathcal{B}}}(1)$ is very ample, $H_\infty$ is a \emph{big} divisor on $S$ supported inside $\partial S$ (which may contain additional components).

Fix integers $m, k \ge 1$ and put
\[
X \;:=\; S \times (\PP^N)^{sm},
\qquad
\mathbf{x} \;=\; (x_1, \dots, x_{sm}) \;=\; \bigl(\mathbf{x}^{(1)}, \dots, \mathbf{x}^{(m)}\bigr),
\]
grouped into $m$ blocks of $s = n + 2$ points. Taking the balanced $\SL_n$-invariant tuple $I$ over $\QQ$ from Section~\ref{sec:frames}, consider on $X$ the invariant tuples $I(\mathbf{x}^{(j)})$ ($1 \le j \le m$) and the $k$-th iterate tuples $F^{\circ k}(x_i)$ ($1 \le i \le sm$). The latter are \emph{meromorphic sections} of the point bundles $\OO(d^k)$ on $X$, using the affine coefficient functions on $S$ directly; clearing their poles for resolution requires retaining the common pole factors in the divisor computation.

By simultaneous principalization and resolution of singularities in characteristic zero \cite{Hir64}, choose a projective birational morphism $\pi \colon Y \to X$ with $Y$ smooth and geometrically integral over $K_S$ such that:
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=2em]
\item all pulled-back tuples $I(\mathbf{x}^{(j)})$ and $F^{\circ k}(x_i)$ have locally principal fractional ideals of components on $Y$; and
\item the reduced vertical preimage $\Delta := (\pi_S^{-1}\partial S)_{\red}$, where $\pi_S := \pr_S \circ \pi$, has geometric simple normal crossings.
\end{enumerate}
In any local trivialization, each pulled-back tuple then factors as a common meromorphic function times regular functions with no common zero. Denote the Cartier divisors of these common factors by $B_j$ ($1 \le j \le m$) for the invariants and $L_i$ ($1 \le i \le sm$) for the iterates (their orders being the minimum orders among the pulled-back components). Each $B_j$ is effective; each $L_i$ is supported purely over $\partial S$ and may carry negative coefficients. The residual basepoint-free tuples define morphisms
\[
\iota_j \colon Y \longrightarrow \PP^{n-1},
\qquad
\tau_i \colon Y \longrightarrow \PP^N.
\]
Crucially, $\Delta$ contains no divisors dominating $S$: principalizing the invariants adds no horizontal components to the boundary used for counting primes. We suppress $\pr_S$ in pullbacks of base divisors, writing $\pi^* H_\infty = \pi_S^* H_\infty$.

\begin{proposition}[Vertical orders and exact point-height cancellation]\label{prop:logdisc}
Fix a sufficiently small positive rational $\epsilon$ as in Theorem~\ref{thm:inv-integral} and set $a := n + \epsilon r$. There is a constant $C_1$ depending only on the fixed analytic data $(n, d, I, \epsilon)$---independent of $\mathcal{B}, m, k$---such that for every rational $\lambda \ge C_1 s m d^{-k}$,
\begin{equation}\label{eq:logdisc}
K_{Y/X} + \Delta + \epsilon \sum_{j=1}^m B_j - a d^{-k}\sum_{i=1}^{sm} L_i + \lambda \pi^* H_\infty \;\ge\; 0,
\end{equation}
where $K_{Y/X}$ is the relative canonical divisor (the divisor of the Jacobian determinant). Conversely, for \emph{any} positive rationals $\epsilon, \lambda$ satisfying \eqref{eq:logdisc} with $a = n + \epsilon r$, outside a proper closed subset of $Y$ one has
\begin{equation}\label{eq:height-lb}
h_{K_Y + \Delta}(y) \;\ge\; h_{K_{S,\can}}(F) + \epsilon\sum_{j=1}^m h\bigl([I(\mathbf{x}^{(j)})]\bigr) - a d^{-k}\sum_{i=1}^{sm} h\bigl(f^{\circ k}(x_i)\bigr) - \lambda h([1:F]) - O(1),
\end{equation}
where $\pi(y) = (F, \mathbf{x})$ with $F \in \mathcal{B}$ and the additive constant is uniform in $y$ for fixed model data.
\end{proposition}

\begin{proof}
Embed $K_S \hookrightarrow \CC$ and work in a relatively compact base chart trivializing $H_\infty$ with local equation $h_\infty$. Writing the affine coefficient functions as ratios of projective coordinates gives $\log^+\|F\|_{\mathrm{c}} \le -\log|h_\infty| + O(1)$ on $\mathcal{B}$ in this chart. Applying \eqref{eq:inv-integral-k} independently to all $m$ blocks at the same $F$, we see that whenever $\lambda \ge C_1 s m d^{-k}$ with $2 C_1 \ge C_0$, the factor $|h_\infty|^{2\lambda}$ compensates the growth $\exp(C_0 s m d^{-k}\log^+\|F\|_{\mathrm{c}})$ uniformly across every chart (so $C_1$ depends only on $C_0$, never on the chart or on $\mathcal{B}, m, k$), and the density
\[
|h_\infty|^{2\lambda}
\prod_{j=1}^m \|I(\mathbf{x}^{(j)})\|^{2\epsilon}
\exp\!\left(-2a\sum_{i=1}^{sm}\phi_{F,k}(x_i)\right)
\prod_{i=1}^{sm} dV(x_i)
\]
has a locally bounded integral in the point variables, uniformly as $F$ approaches $\partial S$ in the chart (the bound may depend on the chart and on $m, k, \lambda$). Multiplying by a smooth positive base volume form yields a locally integrable density on $X$; pulling back along the proper birational morphism $\pi \colon Y \to X$ with the squared absolute Jacobian preserves local integrability.

Let $E'$ be any prime component of $\Delta$ and let $u$ be a local equation at a general smooth point of $E'$ away from all other components in \eqref{eq:logdisc}, with order $\nu := \ord_{E'}$. Because the residual tuples defining $\iota_j$ and $\tau_i$ are nowhere simultaneously zero and the metric normalizations are smooth and strictly positive, the pulled-back density is locally comparable to $|u|^{2\beta}$ times smooth volume, where
\[
\beta \;=\; \nu(K_{Y/X}) + \epsilon\sum_{j=1}^m \nu(B_j) - a d^{-k}\sum_{i=1}^{sm} \nu(L_i) + \lambda \nu(\pi^* H_\infty),
\]
the negative sign arising because $\phi_{F,k}$ contains $d^{-k}\log\|F^{\circ k}(z)\|$. Local $L^1$-integrability in the transverse complex coordinate $u$ forces $\beta > -1$, and the reduced component $E'$ in $\Delta$ adds~$1$, proving nonnegativity along $E'$. Along any prime divisor not contained in $\Delta$, every $L_i$ has order~$0$ and the remaining terms are nonnegative. Thus \eqref{eq:logdisc} holds over $\CC$ and hence over $K_S$.

Now let $T_i$ be the pullback to $Y$ of the hyperplane class of the $i$-th point factor $\PP^N$. In the divisor class group of $Y$,
\begin{align*}
K_{Y/X} &\;\sim\; K_Y - \pi_S^* K_{S,\can} + n\sum_{i=1}^{sm} T_i,\\
B_j &\;\sim\; r\sum_{i\text{ in block }j} T_i - \iota_j^*\OO(1),\\
L_i &\;\sim\; d^k T_i - \tau_i^*\OO(1),
\end{align*}
where the last two relations follow by dividing out the common meromorphic factor to obtain a basepoint-free generating tuple (using the signed $L_i$ for $F^{\circ k}(x_i)$). Substituting these identities into \eqref{eq:logdisc}, the coefficient of every individual point hyperplane class $T_i$ is
\[
n + \epsilon r - a \;=\; 0,
\]
canceling all point heights identically. Since the height attached to an effective $\QQ$-divisor is bounded below off its support, additivity and functoriality of heights yield \eqref{eq:height-lb} on the dense open where the birational inverse and original tuples are defined, minus the support of \eqref{eq:logdisc}. (Computable height comparisons are established in Theorem~\ref{thm:certificate} and Appendix~\ref{app:effective}.)
\end{proof}

Notice that over the interior $\mathcal{B}$, every $L_i$ has order~$0$ while $K_{Y/X}$, $B_j$, and $\pi^* H_\infty$ are effective, so \eqref{eq:logdisc} holds automatically away from $\Delta$. The entire nontrivial content of Proposition~\ref{prop:logdisc} sits along the vertical boundary $\Delta$, where the iterate potential $\phi_{F, k}$ absorbs the boundary poles with constants uniform in the block count $m$.

\subsection{The stratum height inequality}\label{sec:stratum}

Retain the stratum $(\mathcal{B}, S)$ over $K_S$ from above. All points of a configuration tuple are required to be rational over a \emph{single} number field $K$ with $[K:\QQ] \le D$; take the minimizing $K$-model, the resultant-one lift $F$ of Lemma~\ref{lem:res-one}, and $M := M(f, K)$, so $h([1:F]) \le C_F M$.

\begin{theorem}[Stratum Vojta inequality]\label{thm:stratum}
For each $(\mathcal{B}, S)$ as above, one can fix a positive constant $C_S$ before choosing $m, k, \epsilon, \lambda$, or the resolution $Y$. Suppose \eqref{eq:logdisc} holds on such a resolution for integers $m, k \ge 1$ and positive rationals $\epsilon, \lambda$. Then there exist a proper closed subset $Z_{\mathcal{B}} \subsetneq X$ and an additive constant $C_{\add}(\mathcal{B})$ (both allowed to depend on $m, k, \epsilon, \lambda, Y$) such that
\begin{equation}\label{eq:stratum}
\epsilon\sum_{j=1}^m h\bigl([I(\mathbf{x}^{(j)})]\bigr)
\;\le\; C_S M + a\sum_{i=1}^{sm}\hh_f(x_i)
       + \bigl(C_F\lambda + a C_2 s m d^{-k}\bigr) M
       + C_{\add}(\mathcal{B})
\end{equation}
for every $(F, \mathbf{x}) \notin Z_{\mathcal{B}}$ with $F \in \mathcal{B}$ as above, $x_i \in \PP^N(K)$, and $\hh_f(x_i) \le M$ for all $i$. Over a nonempty Zariski-open $\mathcal{B}^\circ \subseteq \mathcal{B}$, every fiber of $Z_{\mathcal{B}}$ is contained in the zero locus of a nonzero multihomogeneous polynomial of uniformly bounded partial degrees.
\end{theorem}

\begin{proof}
Fix the base data first. Because $S \to \overline{\mathcal{B}} \subset \PP^q$ is birational, $H_\infty$ is big on $S$; hence there exist an integer $m_0 \ge 1$ and an effective divisor $D_S$ on $S$ linearly equivalent to $m_0 H_\infty - (\partial S - K_{S,\can})$ (equivalently, on a dense open of $\mathcal{B}$ where $S \to \overline{\mathcal{B}}$ is an isomorphism and away from $\supp(D_S)$, rational coordinate formulas in $[1:F]$ bound $h_{\partial S} - h_{K_{S,\can}}$ by a multiple of $h([1:F])$). Together with Lemma~\ref{lem:res-one}, this gives a constant $C_{\base}$ such that
\[
h_{\partial S}(F) - h_{K_{S,\can}}(F) \;\le\; C_{\base}\, M + O_S(1)
\]
off a proper closed subset of $S$ containing $\supp(D_S)$ (which we absorb into $Z_{\mathcal{B}}$ by taking its product with all point factors). With $C_{\disc}$ from Lemma~\ref{lem:disc}, set $C_S \ge C_{\base} + C_{\disc} + 1$ (reserving one unit of $M$ for the ample error term in Vojta's inequality). None of these constants depends on $m, k, \epsilon, \lambda$, or $Y$.

Now fix $(m, k, \epsilon, \lambda, Y)$ satisfying \eqref{eq:logdisc}. On a dense $K_S$-open of $X$ where $\pi$ is an isomorphism, write $y := \pi^{-1}(F, \mathbf{x})$ and consider the field
\[
E \;:=\; K_S(F, x_1, \dots, x_{sm}).
\]
By Lemma~\ref{lem:res-one}, $E$ lies inside the compositum $K_S \cdot K(\alpha)$, whose absolute degree is at most $b_{\max} := [K_S:\QQ]\, D\, R_{n,d}$. Since $\hh_f(x_i) \le M$, Lemma~\ref{lem:macaulay} gives $h(x_i) \le (1 + C_2) M$, and Lemma~\ref{lem:disc} yields $d(E) \le C_{\disc} M$, independently of $m$.

Choose proper models of $Y$, $S$, and the boundary divisors outside a finite set of places $\Sigma$ of $K_S$ (containing all archimedean places) so that $\pi_S$ and the closed-subscheme support inclusion $\Delta \subseteq \pi_S^{-1}(\partial S)$ extend over $\OO_{K_S, \Sigma}$. For any $E$-point $y$ off $\Delta$, properness and the inclusion $\Delta \subseteq \pi_S^{-1}(\partial S)$ imply that every nonexcluded place of contact of $y$ with $\Delta$ is a place of contact of $F = \pi_S(y)$ with $\partial S$. In the absolute normalization of \cite[\S 1.1]{OAI-V},
\[
N_{\Sigma, E}^{(1)}(\Delta, y) \;\le\; N_{\Sigma, E}^{(1)}(\partial S, F) \;\le\; h_{\partial S}(F) + O(1),
\]
where the final inequality follows by comparing the nonarchimedean contact count to the full local heights of a globally generated twist of $\partial S$ (Lemma~\ref{lem:app-heights}(2)). Notice that because $\Delta$ is purely vertical over $\partial S$ with $\Delta \le \pi_S^* \partial S$, even the untruncated counting function satisfies $N_{\Sigma, E}(\Delta, y) \le N_{\Sigma, E}(\partial S, F) \le h_{\partial S}(F) + O(1)$ independently of $m$.

Fix a very ample line bundle $A$ on $Y$. On a dense open where $\pi^{-1}$ is regular, expressing projective coordinates of $y$ via fixed rational formulas in $(F, \mathbf{x})$ yields $h_A(y) \le C_{S, m, k} M + O(1)$ for a positive constant $C_{S, m, k}$ (allowed to depend on $Y$). Choose a positive rational tolerance $\varepsilon_{\Vojta}$ with $\varepsilon_{\Vojta} C_{S, m, k} \le 1$, and apply \cite[Theorem~A]{OAI-V} over $K_S$ to $(Y, \Delta, A, \Sigma)$ with degree bound $b_{\max}$ (noting $[E : K_S] \le [E : \QQ] \le b_{\max}$) and tolerance $\varepsilon_{\Vojta}$. On the isomorphism open of $\pi$, $K_S(y) = E$ directly, giving
\[
h_{K_Y + \Delta}(y) \;\le\; C_{\disc} M + h_{\partial S}(F) + M + O(1)
\]
off a proper closed subset of $Y$. Combining this with \eqref{eq:height-lb}, Lemma~\ref{lem:res-one}, and the inequality $d^{-k} h(f^{\circ k}(x_i)) \le \hh_f(x_i) + C_2 d^{-k} M$ (from Lemma~\ref{lem:macaulay} and $\hh_f(f^{\circ k}(x_i)) = d^k \hh_f(x_i)$) produces \eqref{eq:stratum}.

Finally, enlarge the excluded locus on $Y$ to include the support of \eqref{eq:logdisc}, the exceptional set from \cite[Theorem~A]{OAI-V}, and the complements of all dense opens used above; its image $Z_{\mathcal{B}} \subsetneq X$ is closed by properness and proper by dimension. Selecting a nonzero multihomogeneous polynomial vanishing on $Z_{\mathcal{B}}$ whose base coefficient tuple does not vanish identically on $\mathcal{B}$, let $\mathcal{B}^\circ \subseteq \mathcal{B}$ be the nonempty Zariski-open where that coefficient tuple is nonzero. Its partial degrees bound the fiber exceptional equations uniformly on $\mathcal{B}^\circ$.
\end{proof}

\subsection{Effective certificate search and computability}\label{sec:certificate}

Darvas--Rubinstein Ding coercivity \cite[Theorem~7.1]{DR17} establishes the \emph{existence} of $\delta, C > 0$---and hence of positive rationals $\epsilon, \lambda$ and integers $m, k$ realizing \eqref{eq:logdisc}---without supplying explicit numerical formulas for $\delta$ and $C$. Crucially, however, \emph{only the purely algebraic divisor effectiveness inequality \eqref{eq:logdisc} enters Theorem~\ref{thm:stratum} and Sections~\ref{sec:frames}--\ref{sec:plane}}. Decoupling existence from verification makes every constant in our main theorems effectively computable.

\begin{figure}[!t]
\centering
\resizebox{\textwidth}{!}{%
\begin{tikzpicture}[
    >=Latex,
    font=\small,
    pill/.style={font=\scriptsize, fill=white, fill opacity=0.96, text opacity=1,
      inner xsep=3.2pt, inner ysep=1.6pt, rounded corners=1.8pt}
]
\begin{scope}[yshift=6.05cm]
  \node[anchor=west, font=\bfseries\small] at (-0.15, 4.98)
    {(a) Schematic Feasible Wedge in the $(k, \lambda/m)$-Plane (Prop.~\ref{prop:logdisc} \& Thm.~\ref{thm:certificate}, $d=2$)};
  \begin{scope}[shift={(0.55, 0.45)}]
    \fill[green!38!teal!34]
      plot[smooth, samples=60, domain=1.7199:8.0] ({1.25*(\x-1)}, {2.55 - 2.20*pow(2, -\x)})
      -- plot[smooth, samples=60, domain=8.0:1.7199] ({1.25*(\x-1)}, {6.20*pow(2, -\x)})
      -- cycle;

    \fill[red!14, postaction={pattern=north west lines, pattern color=red!50!black!55}]
      (0, 3.60) -- (8.75, 3.60)
      -- plot[smooth, samples=60, domain=8.0:1.0] ({1.25*(\x-1)}, {2.55 - 2.20*pow(2, -\x)})
      -- cycle;

    \fill[blue!4!white]
      (0, 0) -- (8.75, 0)
      -- plot[smooth, samples=60, domain=8.0:1.0] ({1.25*(\x-1)}, {6.20*pow(2, -\x)})
      -- cycle;

    \foreach \ki in {2,3,4,5,6,7} {
      \pgfmathsetmacro{\kx}{1.25*(\ki-1)}
      \pgfmathsetmacro{\ylo}{6.20*pow(2, -\ki)}
      \pgfmathsetmacro{\yhi}{2.55 - 2.20*pow(2, -\ki)}
      \draw[green!28!black!45, dotted, line width=0.65pt] (\kx, \ylo) -- (\kx, \yhi);
    }

    \draw[blue!62!black, line width=1.45pt, smooth, samples=70, domain=1.0:8.0]
      plot ({1.25*(\x-1)}, {6.20*pow(2, -\x)});
    \draw[red!65!black, line width=1.45pt, smooth, samples=70, domain=1.0:8.0]
      plot ({1.25*(\x-1)}, {2.55 - 2.20*pow(2, -\x)});

    \draw[black!50, densely dashed, line width=0.8pt] (0, 2.55) -- (8.75, 2.55);
    \node[anchor=west, font=\tiny, text=black!80, fill=white, fill opacity=0.92, text opacity=1, inner sep=1.2pt] at (6.55, 2.71) {$\epsilon\eta / (4 C_F)$};

    \node[pill, draw=green!28!black, text=green!20!black, align=center] at (5.55, 1.68)
      {\textbf{Schematic feasible region}\\
       (Thm.~\ref{thm:certificate} guarantees a certificate at integer $k$)};

    \node[pill, draw=red!55!black, text=red!60!black, anchor=east] at (8.65, 3.22)
      {Vojta budget ceiling \eqref{eq:cert-ineq}: $C_F(\lambda/m) + a C_2 s d^{-k} < \epsilon\eta/4$};

    \node[pill, draw=blue!55!black, text=blue!55!black, align=center] (l1box) at (5.55, 0.72)
      {Prop.~\ref{prop:logdisc} sufficient $L^1$ bound: $\lambda/m \ge C_1 s d^{-k}$};
    \draw[->, blue!60!black, line width=0.90pt] (l1box.south) -- (5.55, 0.16);

    \draw[black!80, line width=0.85pt, ->] (0, 0) -- (9.00, 0);
    \draw[black!80, line width=0.85pt, ->] (0, 0) -- (0, 3.75) node[above=1pt, font=\scriptsize\bfseries] {$\lambda / m$};
    \foreach \k in {1,2,3,4,5,6,7,8} {
      \draw ({1.25*(\k-1)}, 0) -- ({1.25*(\k-1)}, -0.09) node[below, font=\tiny] {\k};
    }
    \node[font=\scriptsize\bfseries] at (4.40, -0.62) {integer iterate depth $k$};
  \end{scope}
  \begin{scope}[shift={(10.60, 0.35)}]
    \draw[black!45, rounded corners=3pt, fill=black!3, line width=0.7pt] (-0.25, -0.15) rectangle (5.90, 3.85);
    \node[anchor=north, font=\scriptsize\bfseries, align=center] at (2.82, 3.75)
      {Balanced multidegree $r(N)$\\[1pt]\tiny $r = n + (n{-}2)\binom{n+1}{2}$,\quad $n = N{+}1$};
    \draw[black!65, ->] (0.65, 0.72) -- (5.25, 0.72) node[right, font=\tiny] {$N$};
    \draw[black!65, ->] (0.65, 0.72) -- (0.65, 2.75);
    \foreach \idx/\nval/\rval in {1/1/2, 2/2/9, 3/3/24, 4/4/50} {
      \pgfmathsetmacro{\bx}{0.92 + 1.00*(\idx-1)}
      \pgfmathsetmacro{\bh}{0.032*\rval}
      \filldraw[fill=green!42!teal!75, draw=green!20!black, line width=0.7pt]
        (\bx, 0.72) rectangle (\bx+0.56, 0.72+\bh);
      \node[above=1.5pt, font=\tiny\bfseries] at (\bx+0.28, 0.72+\bh) {\rval};
      \node[below=1.5pt, font=\tiny] at (\bx+0.28, 0.72) {$N{=}\nval$};
    }
    \node[font=\tiny\bfseries, text=green!22!black, align=center] at (2.82, 0.16)
      {Exact $T_i$-cancellation: $n + \epsilon r - a = 0$};
  \end{scope}
\end{scope}
\begin{scope}[yshift=0.0cm]
  \node[anchor=west, font=\bfseries\small] at (-0.15, 4.78)
    {(b) Balanced $\SL_3$-Invariant Projective Frame on $\PP^2$ (Lemma~\ref{lem:balanced-tuple}, $n=3$, $s=5$, $r=9$)};
  \draw[green!35!black, rounded corners=4pt, fill=green!3!white, line width=0.75pt] (-0.15, -0.30) rectangle (16.50, 4.45);
  \begin{scope}[shift={(0.40, 0.15)}]
    \node[anchor=west, font=\scriptsize\bfseries, text=black!80] at (0.0, 3.98)
      {Frame $(v_1, v_2, v_3, w) \in T^4$ \& $\binom{4}{2} = 6$ balancing lines $\{D_{i_1,i_2}=0\}$};
    \coordinate (V1) at (0.85, 0.48);
    \coordinate (V2) at (5.35, 0.68);
    \coordinate (V3) at (2.95, 3.12);
    \coordinate (W)  at (2.80, 1.48);
    \coordinate (X)  at (4.60, 2.25);
    \foreach \A/\B in {V1/V2, V2/V3, V3/V1, V1/W, V2/W, V3/W} {
      \draw[red!58!black, densely dashed, line width=0.80pt] ($(\A)!-0.04!(\B)$) -- ($(\B)!-0.04!(\A)$);
    }
    \filldraw[fill=blue!70!black, draw=black, thin] (V1) circle (3.0pt) node[below left=3pt, font=\scriptsize\bfseries, fill=green!3!white, inner sep=1pt] {$v_1$};
    \filldraw[fill=blue!70!black, draw=black, thin] (V2) circle (3.0pt) node[below right=3pt, font=\scriptsize\bfseries, fill=green!3!white, inner sep=1pt] {$v_2$};
    \filldraw[fill=blue!70!black, draw=black, thin] (V3) circle (3.0pt) node[above=4pt, font=\scriptsize\bfseries, fill=green!3!white, inner sep=1pt] {$v_3$};
    \filldraw[fill=blue!70!black, draw=black, thin] (W)  circle (3.0pt) node[left=5pt, font=\scriptsize\bfseries, fill=green!3!white, inner sep=1pt] {$w$};
    \filldraw[fill=green!65!lime!85!black, draw=black, thick] (X) circle (3.6pt)
      node[above=3pt, font=\scriptsize\bfseries, text=green!22!black] {$x \in T' \cup f(T')$};
    \node[font=\tiny, text=red!60!black, align=left] at (5.00, 3.35)
      {$E_{\bal}(\mathbf{x}) = \prod D_{i_1,i_2} \neq 0$\\(misses all $6$ lines)};
  \end{scope}
  \draw[->, line width=1.35pt, blue!55!black] (6.95, 2.00) -- (9.55, 2.00)
    node[midway, above=3pt, font=\scriptsize\bfseries, text=blue!55!black] {unique $\gamma \in \PGL_3(K)$}
    node[midway, below=3pt, font=\tiny, align=center] {$v_i \mapsto e_i$,\ $w \mapsto [1:1:1]$\\(zero field extension)};
  \begin{scope}[shift={(10.05, 0.20)}]
    \node[anchor=center, font=\scriptsize\bfseries, text=black!80] at (2.75, 3.92)
      {Standard frame \& height identity \eqref{eq:frame-ht}};
    \coordinate (E1) at (0.95, 1.55);
    \coordinate (E2) at (4.45, 1.55);
    \coordinate (E3) at (2.70, 3.40);
    \coordinate (U)  at (2.70, 2.18);
    \coordinate (GX) at (3.85, 2.75);
    \draw[black!45, thin] (E1) -- (E2) -- (E3) -- cycle;
    \filldraw[fill=blue!70!black, draw=black, thin] (E1) circle (2.6pt) node[below left, font=\tiny\bfseries] {$e_1$};
    \filldraw[fill=blue!70!black, draw=black, thin] (E2) circle (2.6pt) node[below right, font=\tiny\bfseries] {$e_2$};
    \filldraw[fill=blue!70!black, draw=black, thin] (E3) circle (2.6pt) node[above, font=\tiny\bfseries] {$e_3$};
    \filldraw[fill=blue!70!black, draw=black, thin] (U)  circle (2.5pt) node[below=2pt, font=\tiny] {$[1{:}1{:}1]$};
    \filldraw[fill=green!65!lime!85!black, draw=black, thick] (GX) circle (3.3pt) node[right=2pt, font=\scriptsize\bfseries, text=green!22!black] {$\gamma(x)$};
    \node[draw=green!30!black, fill=white, rounded corners=2.5pt, line width=0.85pt,
          inner sep=4.5pt, align=center, font=\scriptsize] at (2.70, 0.48)
      {$h\bigl([I(v_1,v_2,v_3,w,x)]\bigr) = 3\,h(\gamma(x))$\\[2pt]
       \textbf{Prop.~\ref{prop:interp}:} $2d$-dense interp.\ $\implies h([I]) \ge \eta M$};
  \end{scope}
\end{scope}
\end{tikzpicture}}
\caption{Algebraic-geometric decoupling and balanced projective frames. Panel~(a): schematic diagram ($d = 2$, $2^{-k}$ decay) in the $(k, \lambda/m)$-plane; the sufficient analytic $L^1$ lower bound $\lambda/m \ge C_1 s d^{-k}$ of Proposition~\ref{prop:logdisc} drops exponentially below the Vojta budget ceiling~\eqref{eq:cert-ineq} (red hatched region), opening a shaded feasible wedge where Theorem~\ref{thm:certificate} guarantees that the finite algebraic search locates a certificate $(m, k, \epsilon, \lambda, Y)$ at an integer iterate depth $k$; the unhatched lower region lies below Proposition~\ref{prop:logdisc}'s sufficient bound without being excluded by~\eqref{eq:logdisc}. The inset plots the exact balanced multidegree $r(N) = n + (n-2)\binom{n+1}{2}$ ensuring $n + \epsilon r - a = 0$. Panel~(b): on $\PP^2$ ($n=3, s=5, r=9$), a complete quadrangle $(v_1, v_2, v_3, w) \in T^4$ determines $\binom{4}{2}=6$ dashed-red balancing lines $\{D_{i_1,i_2}=0\}$; avoiding them yields $h([I]) = 3\,h(\gamma(x))$ via the unique projectivity $\gamma \in \PGL_3(K)$ (Lemma~\ref{lem:balanced-tuple} and Proposition~\ref{prop:interp}).}
\label{fig:certificate}
\end{figure}

\begin{theorem}[Effective certificate search and computability]\label{thm:certificate}
For every $N \ge 1$, $d \ge 2$, and $D \ge 1$, all constants $c(N, d, D)$, $B(N, d, D)$, $c'(N, d, D)$, $c''(N, d, D)$, $b_*(N, d, D)$, $B_{\pre}(N, d, D)$, and $B_{\plane}(d, D)$ in Theorems~\ref{thm:nondensity}--\ref{thm:plane} are effectively computable (with no claim on running time).
\end{theorem}

\begin{proof}
The verification divides into three finite algebraic steps, using the computable projective height, prime-count, and Northcott bounds recorded in Lemmas~\ref{lem:app-heights} and~\ref{lem:app-northcott} of Appendix~\ref{app:effective}.

\smallskip
\noindent\emph{Step 1 (Finite algebraic certificate search for \eqref{eq:logdisc} on each stratum).}
Notice first that the initial hypersurface $\{\Res(F) = 1\} \subset \AAA^q$ is smooth (by Euler's identity $\sum c_i \partial_{c_i}\Res = R_{n,d}\Res = R_{n,d} \neq 0$ on $\{\Res = 1\}$) and geometrically integral (since the homogeneous polynomial $\Res$ is absolutely irreducible of degree $R_{n,d} \ge 2$, forcing $\Res - 1$ to be irreducible over $\QQbar$). Fix a smooth geometrically integral locally closed stratum $\mathcal{B} \subseteq \{\Res(F) = 1\}$ over $K_S$, a smooth projective compactification $S$ with $S \setminus \partial S \cong \mathcal{B}$ and SNC boundary $\partial S$ mapping birationally to $\overline{\mathcal{B}}$, and the computable rational constants $C_F$ (Lemma~\ref{lem:res-one}), $C_2$ (Lemma~\ref{lem:macaulay}), $C_{\disc}$ (Lemma~\ref{lem:disc}), and $\eta := \frac{n}{2(q-1)(d+1)}$ (Proposition~\ref{prop:interp}). (In the terminal case $\dim\mathcal{B} = 0$, $S = \mathcal{B}$ is a point over $K_S$, so $\partial S = \varnothing$, $H_\infty = 0$, $L_i = 0$, $C_{\base} = 0$, and $\mathcal{B}^\circ = \mathcal{B}$ directly.) By Lemma~\ref{lem:app-heights}, compute a rational $C_{\base}$ satisfying $h_{\partial S}(F) - h_{K_{S,\can}}(F) \le C_{\base} M + O_S(1)$, and put $C_S := C_{\base} + C_{\disc} + 1$.

Systematically dovetail over all quadruples $(m, k, \epsilon, \lambda)$ with $m, k \in \ZZ_{\ge 1}$ and $\epsilon, \lambda \in \QQ_{>0}$ satisfying the explicit rational inequalities
\begin{equation}\label{eq:cert-ineq}
C_S \;<\; \frac{\epsilon m \eta}{4},
\qquad
C_F \lambda + (n + \epsilon r) C_2 s m d^{-k} \;<\; \frac{\epsilon m \eta}{4},
\end{equation}
together with candidate projective birational models $\pi \colon Y \to X = S \times (\PP^N)^{sm}$ over $K_S$ (enumerated by projective equations and rational transition charts, or constructed directly via effective characteristic-zero desingularization \cite{Hir64,BM97}). For each candidate $(m, k, \epsilon, \lambda, Y)$, test by finite polynomial algebra over $K_S$ whether:
\begin{enumerate}[label=\textup{(\arabic*)},leftmargin=2em]
\item $Y$ is smooth, projective, and geometrically integral, $\pi \colon Y \to X$ is birational and an isomorphism over a specified nonempty affine chart of $\mathcal{B} \times (\PP^N)^{sm}$, $\Delta = (\pi_S^{-1}\partial S)_{\red}$ has geometric simple normal crossings, and the pulled-back ideals of $I(\mathbf{x}^{(j)})$ and $F^{\circ k}(x_i)$ are locally principal on $Y$ (retaining the signed orders $L_i$); and
\item for every irreducible component $E$ of $\Delta_{\QQbar}$ (computed by primary decomposition---components of $\Delta$ alone suffice since $K_{Y/X}$ and $B_j$ are effective and $L_i$ vanishes off $\Delta$), the rational coefficient of $E$ in
\begin{equation}\label{eq:cert-div}
K_{Y/X} + \Delta + \epsilon\sum_{j=1}^m B_j - (n + \epsilon r) d^{-k}\sum_{i=1}^{sm} L_i + \lambda \pi^* H_\infty
\end{equation}
is \emph{nonnegative}.
\end{enumerate}
This test uses only finite polynomial identities, Jacobian ranks, primary decompositions, and discrete valuations over number fields---no transcendental coercivity constant is ever computed (Figure~\ref{fig:certificate}). By Theorem~\ref{thm:inv-integral} and Proposition~\ref{prop:logdisc}, taking $\epsilon \in \QQ_{>0}$ sufficiently small, then $m$ large enough for the first inequality of \eqref{eq:cert-ineq}, then $k$ large enough and $\lambda \in [C_1 s m d^{-k}, (C_1 + 1) s m d^{-k}] \cap \QQ$ for the second, a valid certificate $(m, k, \epsilon, \lambda, Y)$ \emph{exists}; hence the search terminates in finite time. Even if the returned certificate has a larger $\epsilon$ than the analytic threshold of Theorem~\ref{thm:inv-integral}, Proposition~\ref{prop:logdisc}'s height inequality \eqref{eq:height-lb}, Theorem~\ref{thm:stratum}, and Sections~\ref{sec:frames}--\ref{sec:plane} depend \emph{only} on \eqref{eq:cert-ineq} and the algebraically verified nonnegativity of \eqref{eq:cert-div}.

\smallskip
\noindent\emph{Step 2 (Effective Vojta execution and finite Noetherian stratum recursion).}
Given a certified tuple $(m, k, \epsilon, \lambda, Y)$ on $(\mathcal{B}, S)$, compute the rational ample-height coefficient $C_{S, m, k}$ on the isomorphism open of $Y$ via Lemma~\ref{lem:app-heights}, pick a positive rational $\varepsilon_{\Vojta} \le C_{S, m, k}^{-1}$ so that $\varepsilon_{\Vojta} h_A(y) \le M + O_{S, m, k}(1)$, and choose $c_{\mathcal{B}} \in \QQ_{>0}$ with $d c_{\mathcal{B}} \le 1$ and $(n + \epsilon r) s d c_{\mathcal{B}} < \epsilon \eta / 4$. Executing the algorithmic \cite[Theorem~A]{OAI-V} on $(Y, \Delta)$ with degree bound $r_0 = [K_S:\QQ] D R_{n,d}$ and tolerance $\varepsilon_{\Vojta}$ outputs explicit equations for the proper closed exceptional locus $Z_Y \subsetneq Y$ and a computable rational additive constant $C_{\Vojta}$.

Enlarging $Z_Y$ by the complements of the isomorphism chart, the indeterminacy loci, the pullback of the base exceptional locus omitted in $h_{\partial S} - h_{K_{S,\can}} \le C_{\base} M + O_S(1)$, and the support of \eqref{eq:cert-div} (including any horizontal bracket base loci without adding them to $\Delta$), project $Z_Y$ to a proper closed $Z_X \subsetneq X$ by polynomial elimination. Selecting a nonzero multihomogeneous polynomial vanishing on $Z_X$ whose base coefficient tuple does not vanish identically on $\mathcal{B}$ defines a nonempty good open $\mathcal{B}^\circ \subseteq \mathcal{B}$ carrying a computable uniform partial-degree bound $b_{\mathcal{B}}$ (inheriting all constants from its parent working stratum $(\mathcal{B}, S)$ without re-running the resolution). Record $(\mathcal{B}, \mathcal{B}^\circ)$, decompose the strictly lower-dimensional complement $\mathcal{B} \setminus \mathcal{B}^\circ$ into irreducible components over computable finite extensions, extract their smooth geometrically integral dense opens (retaining lower-dimensional singular complements in the recursion), and recurse. By Noetherianity of $\{\Res(F) = 1\}$, this terminates in finitely many pairs $(\mathcal{B}_\alpha, \mathcal{B}_\alpha^\circ)$ covering $\{\Res(F) = 1\}$.

\smallskip
\noindent\emph{Step 3 (Effective Northcott cutoff and stabilization).}
For each of the finitely many covering pairs $(\mathcal{B}_\alpha, \mathcal{B}_\alpha^\circ)$, Lemma~\ref{lem:app-northcott} computes an explicit integer bound $B_{\North}(\mathcal{B}_\alpha) := N_{\North}(N, D, H_0(\mathcal{B}_\alpha))$ for $H_0(\mathcal{B}_\alpha) := (c_{\mathcal{B}_\alpha} + C_2) M_0(\mathcal{B}_\alpha)$ as in Case~2 of Section~\ref{sec:amp}; setting $c := \min_\alpha c_{\mathcal{B}_\alpha}$ and $B := \max_\alpha \max(b'_{\mathcal{B}_\alpha}, B_{\North}(\mathcal{B}_\alpha))$ computes Theorem~\ref{thm:nondensity}. Finally, the Rabinowitsch elimination check in Section~\ref{sec:plane} computes the stabilization index $l_*$, from which $c', c'', b_*, B_{\pre}$, and $B_{\plane}$ are explicit elementary functions.
\end{proof}

\section{Balanced \texorpdfstring{$\SL_n$}{SLn}-Invariant Projective Frames and Linear Interpolation}\label{sec:frames}

Throughout Sections~\ref{sec:frames}--\ref{sec:plane}, retain $N \ge 1$, $n = N + 1 \ge 2$, $d \ge 2$, $D \ge 1$, $s = n + 2$, $h_d = \binom{N+d}{N}$, $q = n h_d$, and set
\[
r \;:=\; n + (n - 2)\binom{n + 1}{2}.
\]
We construct the balanced $\SL_n$-invariant bracket tuple $I$ used in Sections~\ref{sec:analytic}--\ref{sec:logdisc} and prove that whenever $M = M(f, K)$ exceeds an explicit constant $M_{\interp}$, any sufficiently Zariski-dense subset $T \subseteq \PP^N(K)$ yields valid projective-frame blocks with invariant height at least $\eta M$.

\subsection{Balanced \texorpdfstring{$\SL_n$}{SLn}-invariant frame coordinates}

Given column vectors $v_1, \dots, v_n, w, x \in \CC^n$ representing $s$ points in $\PP^{n-1}$, set
\[
[i : y] \;:=\; \det\bigl(v_1, \dots, v_{i-1}, y, v_{i+1}, \dots, v_n\bigr) \qquad (1 \le i \le n)
\]
for the $n \times n$ determinant obtained by replacing $v_i$ with $y \in \CC^n$. Define the $n$ projective frame coordinates
\begin{equation}\label{eq:Ci}
C_i(v_1, \dots, v_n, w, x) \;:=\; [i : x] \prod_{\substack{1 \le j \le n \\ j \neq i}} [j : w] \qquad (1 \le i \le n).
\end{equation}
To equalize homogeneous degrees across all $s = n + 2$ points, let $\mathcal{P}_2$ be the set of all $\binom{n+1}{2}$ two-element subsets $\{i_1, i_2\} \subset \{1, \dots, n+1\}$. Indexing the first $n + 1$ vectors as $(u_1, \dots, u_{n+1}) := (v_1, \dots, v_n, w)$, for each $\{i_1, i_2\} \in \mathcal{P}_2$ let $D_{i_1, i_2}(v_1, \dots, v_n, w, x)$ be the $n \times n$ determinant formed by $\{u_t : t \notin \{i_1, i_2\}\}$ (in increasing index order) followed by $x$ in the last column. Put
\[
E_{\bal}(v_1, \dots, v_n, w, x) \;:=\; \left(\prod_{\{i_1, i_2\} \in \mathcal{P}_2} D_{i_1, i_2}(v_1, \dots, v_n, w, x)\right)^{n - 2}
\]
(so $E_{\bal} \equiv 1$ when $n = 2$), and define the $n$-tuple
\begin{equation}\label{eq:I-def}
I(v_1, \dots, v_n, w, x) \;:=\; \bigl(C_1^n E_{\bal},\; C_2^n E_{\bal},\; \dots,\; C_n^n E_{\bal}\bigr).
\end{equation}

\begin{lemma}[Balanced $\SL_n$-invariant tuple and frame height]\label{lem:balanced-tuple}
For every $n \ge 2$:
\begin{enumerate}[label=\textup{(\arabic*)},leftmargin=2em]
\item Each component $I_i$ of $I$ is a nonzero product of $n \times n$ determinant brackets of equal multidegree $(r, r, \dots, r)$ in $(v_1, \dots, v_n, w, x)$, where $r = n + (n - 2)\binom{n+1}{2}$. In particular, $I$ is $\SL_n$-invariant: $I(g v_1, \dots, g v_n, g w, g x) = I(v_1, \dots, v_n, w, x)$ for every $g \in \SL_n$.
\item Suppose $(v_1, \dots, v_n, w)$ is a valid projective frame on $\PP^{n-1}(K)$---that is, the $n + 1$ points lie in general linear position, equivalently $\det(v_1, \dots, v_n) \neq 0$ and $[j : w] \neq 0$ for all $1 \le j \le n$---and let $\gamma \in \PGL_n(K)$ be the unique projectivity mapping $v_i \mapsto e_i$ ($1 \le i \le n$) and $w \mapsto [1 : \dots : 1]$. For every $x \in \PP^{n-1}(K)$ with $E_{\bal}(v_1, \dots, v_n, w, x) \neq 0$ (avoiding $\binom{n+1}{2}$ proper hyperplanes when $n \ge 3$), the tuple $I(v_1, \dots, v_n, w, x)$ is nonzero and satisfies
\begin{equation}\label{eq:frame-ht}
\bigl[I(v_1, \dots, v_n, w, x)\bigr] \;=\; \bigl[\gamma(x)_1^n : \dots : \gamma(x)_n^n\bigr],
\qquad
h\bigl([I(v_1, \dots, v_n, w, x)]\bigr) \;=\; n\, h\bigl(\gamma(x)\bigr).
\end{equation}
\end{enumerate}
\end{lemma}

\begin{proof}
(1) Each $C_i = [i : x]\prod_{j \neq i}[j : w]$ has degree $1$ in $x$, degree $n - 1$ in $w$, degree $n - 1$ in $v_i$, and degree $1 + (n - 2) = n - 1$ in each $v_k$ ($k \neq i$), so $C_i^n$ has multidegree $(n(n-1), \dots, n(n-1), n)$. In $\prod_{\{i_1, i_2\} \in \mathcal{P}_2} D_{i_1, i_2}$, the vector $x$ appears in all $\binom{n+1}{2}$ factors, whereas each $u_t$ ($1 \le t \le n+1$) is omitted in the $n$ pairs containing $t$ and hence appears in $\binom{n+1}{2} - n$ factors. Raising to the power $n - 2$ and multiplying by $C_i^n$ gives degree $n + (n - 2)\binom{n+1}{2} = r$ in $x$ and degree
\[
n(n - 1) + (n - 2)\!\left(\binom{n+1}{2} - n\right) \;=\; n + (n - 2)\binom{n+1}{2} \;=\; r
\]
in each of $v_1, \dots, v_n, w$. Since every $n \times n$ determinant is $\SL_n$-invariant, so is $I$.

(2) By Cramer's rule, $w = \sum_{i=1}^n \lambda_i v_i$ and $x = \sum_{i=1}^n \mu_i v_i$ with $\lambda_i = [i : w]/\det(v_1, \dots, v_n) \in K^\times$ and $\mu_i = [i : x]/\det(v_1, \dots, v_n) \in K$. The unique $\gamma \in \PGL_n(K)$ sending $v_i \mapsto e_i$ and $w \mapsto [1 : \dots : 1]$ acts linearly by $v_i \mapsto \lambda_i^{-1} e_i$, so $\gamma(x) = [\mu_1/\lambda_1 : \dots : \mu_n/\lambda_n] = [C_1 : \dots : C_n]$ after multiplying by the nonzero scalar $\prod_{j=1}^n [j : w]$. When $n \ge 3$, general linear position of $(v_1, \dots, v_n, w)$ makes each $D_{i_1, i_2}(v_1, \dots, v_n, w, x)$ a nonzero linear form in $x$; whenever $E_{\bal} \neq 0$, the common nonzero scalar cancels projectively to yield \eqref{eq:frame-ht}.
\end{proof}

\subsection{Projective frame extraction and degree-\texorpdfstring{$2d$}{2d} linear interpolation}

For an integer $b \ge 1$, call a subset $T \subseteq \PP^N(K)$ \emph{$b$-dense} if no nonzero homogeneous polynomial over $\Kbar$ of degree at most $b$ vanishes identically on $T$. Set
\begin{equation}\label{eq:eta-Minterp}
\eta \;:=\; \frac{n}{2(q - 1)(d + 1)} \;\in\; \QQ_{>0},
\qquad
M_{\interp} \;:=\; 2 + 2\bigl\lceil\log\bigl((q - 1)!\bigr)\bigr\rceil \;\in\; \ZZ_{\ge 2},
\end{equation}
and for each integer $b \ge 1$, define the explicit density threshold
\begin{equation}\label{eq:bprime}
b'(b) \;:=\; \max\!\left(b + n(n + 1),\; (d + 1)\!\left(b + \binom{n + 1}{2}\right) + 2d\right).
\end{equation}

\begin{proposition}[High invariant blocks via linear interpolation]\label{prop:interp}
Let $f \colon \PP^N \to \PP^N$ be a degree-$d$ morphism over $K$ with $M = M(f, K) > M_{\interp}$, let $T \subseteq \PP^N(K)$ be a $b'(b)$-dense subset, and put $U := T \cup f(T)$. Then for every nonzero multihomogeneous polynomial $P_{\exc}(x_1, \dots, x_s)$ over $\Kbar$ of partial degrees at most $b$ in each variable, there exists a block $\mathbf{x} = (v_1, \dots, v_n, w, x) \in U^s$ (with $v_1, \dots, v_n, w \in T$ and $x \in U$) such that:
\begin{enumerate}[label=\textup{(\arabic*)},leftmargin=2em]
\item $(v_1, \dots, v_n, w)$ is a valid projective frame over $K$, $E_{\bal}(\mathbf{x}) \neq 0$, and $P_{\exc}(\mathbf{x}) \neq 0$; and
\item $h([I(\mathbf{x})]) \ge \eta M$.
\end{enumerate}
\end{proposition}

\begin{proof}
Let $\Phi_{\fr}(v_1, \dots, v_n, w) := \det(v_1, \dots, v_n)\prod_{j=1}^n [j : w]$ be the frame nondegeneracy polynomial; its partial degree is $n$ in each of $v_1, \dots, v_n, w$. Viewing $P_{\exc}(v_1, \dots, v_n, w, x)$ as a polynomial in $x$, choose one monomial in $x$ having a nonzero coefficient $Q_0(v_1, \dots, v_n, w)$ of partial degrees $\le b$. Then $Q_0 \Phi_{\fr}$ is nonzero of partial degrees at most $b + n \le b'(b)$. Choosing $v_1, \dots, v_n, w \in T$ sequentially (at each step avoiding the vanishing locus of a nonzero coefficient in the remaining variables by $b'(b)$-density of $T$) yields a valid $K$-frame $(v_1, \dots, v_n, w) \in T^{n+1}$ such that $Q_x(x) := P_{\exc}(v_1, \dots, v_n, w, x)$ is a nonzero homogeneous polynomial of degree $\le b$.

Let $\gamma \in \PGL_n(K)$ be the associated projectivity from Lemma~\ref{lem:balanced-tuple}(2), and define
\[
R(x) \;:=\; Q_x(x) \cdot \prod_{\{i_1, i_2\} \in \mathcal{P}_2} D_{i_1, i_2}(v_1, \dots, v_n, w, x)
\]
(omitting the determinant product when $n = 2$), which is nonzero of degree $\deg R \le b + \binom{n+1}{2}$. Set $T' := \{P \in T : R(P)\, R(f(P)) \neq 0\}$. We claim that $T'$ is $2d$-dense: if a nonzero homogeneous polynomial $Q$ of degree $\le 2d$ vanished on $T'$, then $Q(x)\, R(x)\, R(f(x))$ would vanish identically on $T$. Because $f \colon \PP^N \to \PP^N$ is finite and hence dominant, $R \circ f$ is nonzero of degree $d \deg R$, so $Q(x)\, R(x)\, R(f(x))$ is nonzero of degree at most $2d + (d + 1)\deg R \le b'(b)$, contradicting $b'(b)$-density of $T$. Hence $T'$ and its linear image $\gamma(T')$ are $2d$-dense.

Suppose for contradiction that for every $P \in T'$, the two blocks $(v_1, \dots, v_n, w, P)$ and $(v_1, \dots, v_n, w, f(P))$ both satisfy $h([I]) < \eta M$. Lemma~\ref{lem:balanced-tuple}(2) then yields
\begin{equation}\label{eq:small-gamma}
h\bigl(\gamma(P)\bigr) \;<\; \frac{\eta M}{n}
\qquad\text{and}\qquad
h\bigl(\gamma(f(P))\bigr) \;<\; \frac{\eta M}{n}
\qquad \text{for every } P \in T'.
\end{equation}
Represent the conjugated morphism $g := \gamma f \gamma^{-1}$ over $K$ by a homogeneous degree-$d$ tuple $G = (G_0, \dots, G_{n-1})$ with coefficients in $K$. Because $g$ is a morphism, $G_0, \dots, G_{n-1}$ have no common zero in $\PP^N(\Kbar)$ and are coprime in $\Kbar[X_0, \dots, X_{n-1}]$, and no $G_i$ is identically zero (else $n - 1 = N$ forms in $n$ variables would share a zero). Writing $u_P := \gamma(P)$ and $y_P := \gamma(f(P)) = g(u_P)$ for $P \in T'$, consider the homogeneous $K$-linear system on an unknown degree-$d$ tuple $H = (H_0, \dots, H_{n-1})$ ($q = n h_d$ unknowns):
\begin{equation}\label{eq:lin-sys}
y_{P, i}\, H_j(u_P) - y_{P, j}\, H_i(u_P) \;=\; 0 \qquad (0 \le i < j \le n - 1,\;\; P \in T').
\end{equation}
Clearly $H = G$ solves \eqref{eq:lin-sys}. Conversely, for any solution $H$ over $\Kbar$ and any $0 \le i < j \le n - 1$, the degree-$2d$ form $G_i H_j - G_j H_i$ vanishes on the $2d$-dense set $\gamma(T')$ and hence vanishes identically. Writing $H_i/G_i = H_j/G_j = A/B$ in lowest terms gives $B H_i = A G_i$ for all $i$; coprimality of $G_0, \dots, G_{n-1}$ forces $B \in \Kbar^\times$ and degree comparison gives $A \in \Kbar$, so $H \in \Kbar \cdot G$. Thus \eqref{eq:lin-sys} has rank exactly $q - 1$.

Pick $q - 1$ linearly independent rows $\mathbf{r}_1, \dots, \mathbf{r}_{q-1} \in K^q$ of \eqref{eq:lin-sys}, coming from points $P_1, \dots, P_{q-1} \in T'$ and index pairs $(i_t, j_t)$. Since $H_{j_t}$ and $H_{i_t}$ occupy disjoint column blocks, each entry of $\mathbf{r}_t$ is either~$0$ or a single monomial $\pm y_{P_t, i_t} u_{P_t}^{\boldsymbol{\alpha}}$ or $\pm y_{P_t, j_t} u_{P_t}^{\boldsymbol{\alpha}}$ ($|\boldsymbol{\alpha}| = d$), giving $\|\mathbf{r}_t\|_v \le \|y_{P_t}\|_v \|u_{P_t}\|_v^d$ at every place $v \in M_K$. By Cramer's rule, the $q$ signed $(q-1)\times(q-1)$ maximal minors $\Delta_1, \dots, \Delta_q$ represent the coefficient vector of $G$ up to $K^\times$. Bounding $|\Delta_\ell|_v$ by the ultrametric inequality at finite places and by the $(q-1)!$-term determinant expansion at archimedean places, and summing weighted logarithms via \eqref{eq:small-gamma}, we obtain
\begin{align*}
M - 1 \;\le\; h_{\coeff}\bigl(\gamma f \gamma^{-1}\bigr)
&\;=\; h\bigl([\Delta_1 : \dots : \Delta_q]\bigr)
\;\le\; \sum_{t=1}^{q-1}\bigl(h(y_{P_t}) + d\, h(u_{P_t})\bigr) + \log\bigl((q-1)!\bigr) \\
&\;<\; \frac{(q-1)(d+1)}{n}\,\eta M + \log\bigl((q-1)!\bigr).
\end{align*}
By \eqref{eq:eta-Minterp}, $\frac{(q-1)(d+1)}{n}\,\eta = \frac{1}{2}$, forcing $M < 2 + 2\log((q-1)!) \le M_{\interp}$, a contradiction. Hence some $P \in T'$ and $x \in \{P, f(P)\} \subseteq U$ yield a block $\mathbf{x} = (v_1, \dots, v_n, w, x) \in U^s$ with $h([I(\mathbf{x})]) \ge \eta M$, $E_{\bal}(\mathbf{x}) \neq 0$, and $P_{\exc}(\mathbf{x}) \neq 0$.
\end{proof}

\section{Iterative Block Amplification (Proof of Theorem~\ref{thm:nondensity})}\label{sec:amp}

We now assemble Theorem~\ref{thm:stratum}, Theorem~\ref{thm:certificate}, and Proposition~\ref{prop:interp} to establish effective all-dimensional uniform dynamical non-density.

\begin{proof}[Proof of Theorem~\ref{thm:nondensity}]
Let $\eta = \frac{n}{2(q-1)(d+1)}$ and $M_{\interp} = 2 + 2\lceil\log((q-1)!)\rceil$ be the computable constants of \eqref{eq:eta-Minterp}. By Theorems~\ref{thm:stratum} and~\ref{thm:certificate}, the resultant-one parameter locus $\{\Res(F) = 1\}$ is covered by finitely many good opens $\mathcal{B}_1^\circ, \dots, \mathcal{B}_\nu^\circ$, each sitting inside a smooth geometrically integral working stratum $\mathcal{B}_\alpha$ with smooth projective compactification $S_\alpha$. On each pair $(\mathcal{B}, \mathcal{B}^\circ)$:
\begin{itemize}[leftmargin=1.5em]
\item Theorem~\ref{thm:certificate} computes integers $m, k \ge 1$, rationals $\epsilon, \lambda > 0$ satisfying
\begin{equation}\label{eq:amp-params}
C_S \;<\; \frac{\epsilon m \eta}{4},
\qquad
C_F \lambda + a C_2 s m d^{-k} \;<\; \frac{\epsilon m \eta}{4}
\qquad (a := n + \epsilon r),
\end{equation}
and a simultaneous resolution $Y \to S \times (\PP^N)^{sm}$ certifying \eqref{eq:logdisc};
\item choose a computable positive rational $c_{\mathcal{B}}$ such that
\begin{equation}\label{eq:amp-cB}
d\, c_{\mathcal{B}} \;\le\; 1
\qquad\text{and}\qquad
a s d\, c_{\mathcal{B}} \;<\; \frac{\epsilon \eta}{4};
\end{equation}
\item Theorem~\ref{thm:stratum} supplies a computable rational $C_{\add}(\mathcal{B}) > 0$ and a computable partial-degree bound $b_{\mathcal{B}} \ge 1$ such that over every $F \in \mathcal{B}^\circ$, the fiber exceptional set $Z_{\mathcal{B}, F} \subsetneq (\PP^N)^{sm}$ lies in the zero locus of a nonzero multihomogeneous polynomial $E_F(\mathbf{x}^{(1)}, \dots, \mathbf{x}^{(m)})$ over $\Kbar$ of partial degrees at most $b_{\mathcal{B}}$, and for every tuple $(\mathbf{x}^{(1)}, \dots, \mathbf{x}^{(m)}) \in (\PP^N(K))^{sm} \setminus Z_{\mathcal{B}, F}$ with all $\hh_{f_0}(x_i) \le M$,
\begin{equation}\label{eq:amp-vojta}
\epsilon\sum_{j=1}^m h\bigl([I(\mathbf{x}^{(j)})]\bigr)
\;\le\; C_S M + a\sum_{i=1}^{sm}\hh_{f_0}(x_i)
       + \bigl(C_F\lambda + a C_2 s m d^{-k}\bigr) M
       + C_{\add}(\mathcal{B}).
\end{equation}
\end{itemize}
Set $b'_{\mathcal{B}} := b'(b_{\mathcal{B}})$ from \eqref{eq:bprime}, and fix a computable rational cutoff
\[
M_0(\mathcal{B}) \;\ge\; \max\!\left(M_{\interp},\; \frac{4\, C_{\add}(\mathcal{B})}{\epsilon m \eta}\right).
\]

Let $f \colon \PP^N \to \PP^N$ be any degree-$d$ morphism over $K$ ($[K:\QQ] \le D$). Choose $\gamma \in \PGL_n(K)$ attaining the minimum $M = M(f, K) = 1 + h_{\coeff}(f_0)$ for $f_0 := \gamma f \gamma^{-1}$. Because $\gamma$ is fixed, $|h(\gamma Q) - h(Q)|$ is bounded independently of $Q$, so $\hh_{f_0}(\gamma P) = \hh_f(P)$ identically. Thus $\gamma$ identifies $T_{f, K}(c)$ bijectively with $T_{f_0, K}(c)$, and pulling back a nonzero $K$-form $R_0$ vanishing on $T_{f_0, K}(c)$ gives $R := R_0 \circ \gamma$ of the same degree vanishing on $T_{f, K}(c)$. We may therefore replace $(f, P)$ by $(f_0, \gamma P)$.

Let $F \in \mathcal{B}^\circ$ (for one of the finitely many covering opens) be the resultant-one scaling of $f_0$ from Lemma~\ref{lem:res-one}, and set $T := T_{f_0, K}(c_{\mathcal{B}})$ and $U := T \cup f_0(T)$. If $T = \varnothing$, any nonzero linear form suffices. Assume $T \neq \varnothing$; by \eqref{eq:amp-cB}, every $x \in U$ satisfies $\hh_{f_0}(x) \le d c_{\mathcal{B}} M \le M$, hence $h(x) \le (1 + C_2) M$ by Lemma~\ref{lem:macaulay}.

\smallskip
\noindent\emph{Case 1: $M > M_0(\mathcal{B})$.}
We claim that $T$ is \emph{not} $b'_{\mathcal{B}}$-dense. Suppose for contradiction that $T$ is $b'_{\mathcal{B}}$-dense, and construct $m$ blocks $\mathbf{x}^{(1)}, \dots, \mathbf{x}^{(m)} \in U^s$ inductively as follows. Set $E^{(0)} := E_F$, of partial degrees $\le b_{\mathcal{B}}$. At step $j \in \{1, \dots, m\}$, given a nonzero multihomogeneous polynomial $E^{(j-1)}(\mathbf{x}^{(j)}, \dots, \mathbf{x}^{(m)})$ of partial degrees $\le b_{\mathcal{B}}$, select a monomial in $(\mathbf{x}^{(j+1)}, \dots, \mathbf{x}^{(m)})$ whose coefficient $P_j(\mathbf{x}^{(j)})$ is nonzero (for $j = m$, put $P_m := E^{(m-1)}$). By Proposition~\ref{prop:interp}, there exists a block $\mathbf{x}^{(j)} \in U^s$ with $P_j(\mathbf{x}^{(j)}) \neq 0$ and $h([I(\mathbf{x}^{(j)})]) \ge \eta M$. Specializing $E^{(j)} := E^{(j-1)}(\mathbf{x}^{(j)}, \cdot)$ remains nonzero because the selected monomial retains coefficient $P_j(\mathbf{x}^{(j)}) \neq 0$.

After $m$ steps, $(\mathbf{x}^{(1)}, \dots, \mathbf{x}^{(m)}) \in U^{sm}$ satisfies $E_F(\mathbf{x}^{(1)}, \dots, \mathbf{x}^{(m)}) = E^{(m)} \neq 0$, hence avoids $Z_{\mathcal{B}, F}$. Substituting into \eqref{eq:amp-vojta} and applying \eqref{eq:amp-params}--\eqref{eq:amp-cB} yields
\[
\epsilon m \eta M \;\le\; \epsilon\sum_{j=1}^m h\bigl([I(\mathbf{x}^{(j)})]\bigr)
\;<\; \frac{\epsilon m \eta}{4} M + \frac{\epsilon m \eta}{4} M + \frac{\epsilon m \eta}{4} M + C_{\add}(\mathcal{B})
\;=\; \frac{3}{4}\epsilon m \eta M + C_{\add}(\mathcal{B}),
\]
forcing $\frac{1}{4}\epsilon m \eta M < C_{\add}(\mathcal{B})$, contradicting $M > M_0(\mathcal{B}) \ge 4 C_{\add}(\mathcal{B})/(\epsilon m \eta)$.

Therefore $T$ is not $b'_{\mathcal{B}}$-dense: a nonzero form over $\Kbar$ of degree $\le b'_{\mathcal{B}}$ vanishes on $T$. Multiplying by a monomial to reach exact degree $b'_{\mathcal{B}}$, the homogeneous $K$-linear system $\{R_0(P) = 0 : P \in T\}$ on $H^0(\PP^N_K, \OO(b'_{\mathcal{B}}))$ has a nontrivial solution over $\Kbar$ and hence a nonzero solution $R_0 \in K[X_0, \dots, X_N]$ of degree $b'_{\mathcal{B}}$.

\smallskip
\noindent\emph{Case 2: $M \le M_0(\mathcal{B})$.}
Every $P \in T$ satisfies $h(P) \le (c_{\mathcal{B}} + C_2) M_0(\mathcal{B}) =: H_0(\mathcal{B})$ and lies in $\PP^N(K)$ with $[K:\QQ] \le D$. By Lemma~\ref{lem:app-northcott}, $\#T \le N_{\North}(N, D, H_0(\mathcal{B}))$ for an explicit computable integer $N_{\North}$. Taking $B_{\North}(\mathcal{B}) := N_{\North}$ gives $\dim_K H^0(\PP^N_K, \OO(B_{\North}(\mathcal{B}))) = \binom{N + B_{\North}(\mathcal{B})}{N} > \#T$, so linear algebra over $K$ again supplies a nonzero $R_0 \in K[X_0, \dots, X_N]$ of degree $B_{\North}(\mathcal{B})$ vanishing on $T$.

Finally, taking $c := \min_{1 \le \alpha \le \nu} c_{\mathcal{B}_\alpha} \in \QQ_{>0}$ and $B := \max_{1 \le \alpha \le \nu}\max(b'_{\mathcal{B}_\alpha}, B_{\North}(\mathcal{B}_\alpha))$ across the finitely many strata completes the proof.
\end{proof}

\section{Stabilization, Dynamical Lang, and Morton--Silverman on \texorpdfstring{$\PP^2$}{P2}}\label{sec:plane}

We now deduce Theorems~\ref{thm:lang}--\ref{thm:plane} and Corollary~\ref{cor:torsion} from Theorem~\ref{thm:nondensity}.

\subsection{Universal Noetherian stabilization (Proof of Theorem~\ref{thm:lang})}

\begin{proof}[Proof of Theorem~\ref{thm:lang}]
(1) Let $c = c(N, d, D) \in \QQ_{>0}$ and $B = B(N, d, D) \in \ZZ_{\ge 1}$ be the computable constants of Theorem~\ref{thm:nondensity}. For each $1 \le b \le B$, let $\mathcal{U}_d \subset \PP^{q-1}_{\QQ}$ be the Zariski-open parameter space of degree-$d$ endomorphisms ($\Res(F) \neq 0$), let $\mathcal{H}_b := \PP(H^0(\PP^N_{\QQ}, \OO(b)))$ parameterize nonzero degree-$b$ forms $R$ up to scalar, and put $\mathcal{P}_b := \mathcal{U}_d \times_{\QQ} \mathcal{H}_b$. Inside $\mathcal{P}_b \times_{\QQ} \PP^N_{\QQ}$, form the descending chain of closed subschemes
\[
\mathcal{W}_{b, l} \;:=\; \bigl\{(f, [R], P) \in \mathcal{P}_b \times \PP^N : R\bigl(f^{\circ i}(P)\bigr) = 0 \;\;\text{for all } 0 \le i \le l\bigr\} \qquad (l \ge 0).
\]
By Noetherianity of $\mathcal{P}_b \times \PP^N$, the reduced closed subsets $(\mathcal{W}_{b, l})_{\red}$ stabilize at a finite index $l_b \ge 0$: $(\mathcal{W}_{b, l_b + 1})_{\red} = (\mathcal{W}_{b, l_b})_{\red}$. Stabilization persists for all $j \ge l_b$: if $(f, [R], P) \in \mathcal{W}_{b, l+1}$, then $(f, [R], f(P)) \in \mathcal{W}_{b, l}$, so equality at $l_b$ forces $(f, [R], f(P)) \in \mathcal{W}_{b, l_b + 1}$ and hence $R(f^{\circ(l_b + 2)}(P)) = 0$ by induction. Moreover, $l_b$ is effectively computable: set-theoretic equality $(\mathcal{W}_{b, l+1})_{\red} = (\mathcal{W}_{b, l})_{\red}$ is equivalent to emptiness over $\QQbar$ of the constructible affine set
\[
\bigl\{(F, R, P) : \Res(F) \neq 0,\; R \neq 0,\; P \neq 0,\; R(F^{\circ i}(P)) = 0\ (0 \le i \le l),\; R(F^{\circ(l+1)}(P)) \neq 0\bigr\},
\]
which is decidable for each $l \ge 0$ by Gr\"obner-basis elimination (Rabinowitsch trick). Set $l_* := \max_{1 \le b \le B} l_b$, $c' := c\, d^{-l_*}$, and $b_* := B^N d^{l_*(N-1)}$.

Given $f \colon \PP^N \to \PP^N$ over $K$ ($[K:\QQ] \le D$), let $R \in K[X_0, \dots, X_N]$ ($1 \le b := \deg R \le B$) be the form of Theorem~\ref{thm:nondensity} vanishing on $T_{f, K}(c)$, and define the reduced closed $K$-subscheme
\[
W \;:=\; \left(\bigcap_{i=0}^{l_*} f^{-i}\bigl(\{R = 0\}\bigr)\right)_{\red} \;\subsetneq\; \PP^N_K.
\]
Since $\operatorname{char} K = 0$, $W$ is geometrically reduced, and stabilization at $l_b \le l_*$ yields $f(W) \subseteq W$ scheme-theoretically (with $W \subsetneq \PP^N$ since $W \subseteq \{R = 0\}$). For every $P \in \PP^N(K)$ with $\hh_f(P) \le c' M(f, K)$, we have $\hh_f(f^{\circ i}(P)) = d^i \hh_f(P) \le c M(f, K)$ for $0 \le i \le l_*$, so $R(f^{\circ i}(P)) = 0$ for all $0 \le i \le l_*$, placing $P \in W(K)$.

To bound the total degree sum of the irreducible geometric components of $W_{\Kbar}$, put $L := B d^{l_*}$ and intersect sequentially with the hypersurfaces $H_i := \{R \circ f^{\circ i} = 0\}$ of degree $b d^i \le L$ ($i = 0, \dots, l_*$), tracking the potential $\Phi_i := \sum_V (\deg V)\, L^{\dim V}$ over the irreducible components $V$ of $\bigl(\bigcap_{j=0}^i H_j\bigr)_{\red}$. At $i = 0$, every component has dimension $N - 1$ and $\Phi_0 \le b L^{N-1} \le B L^{N-1} = b_*$. When intersecting with $H_i$, each component $V$ either lies inside $H_i$ (leaving $(\deg V) L^{\dim V}$ unchanged) or meets $H_i$ properly in irreducible components $V'$ of dimension $\dim V - 1$ with $\sum_{V'} \deg V' \le (\deg V)\deg H_i \le (\deg V) L$ by B\'ezout's theorem \cite[Example~8.4.6]{Ful98}, contributing $\sum_{V'} (\deg V') L^{\dim V - 1} \le (\deg V) L^{\dim V}$ (and removing redundant overlaps only lowers the sum). Thus $\Phi_{l_*} \le \Phi_0 \le b_*$, and since $L^{\dim V} \ge 1$, the total degree sum of all irreducible components of $W_{\Kbar}$ is at most $b_*$.

(2) Given $f/K$ and $P \in \PP^N(\QQbar)$ with $[K(P):\QQ] \le D$ and Zariski-dense forward orbit $\OO_f(P)$, apply part~(1) over the single field $K' := K(P)$. If $\hh_f(P) \le c' M(f, K')$, then $P \in W(K')$ for a proper forward-invariant closed subscheme $W \subsetneq \PP^N$, forcing $\OO_f(P) \subseteq W$, a contradiction. Therefore $\hh_f(P) > c' M(f, K') \ge c'$, and Lemma~\ref{lem:moduli-height} gives $\hh_f(P) \ge c'' \max(1, h_{\mathcal{M}_d^N}([f]))$ with $c'' := c'/C_{\moduli}(N, d)$.
\end{proof}

\subsection{Preperiodic boundedness and the Merel-free Latt\`es reduction (Proofs of Theorems~\ref{thm:preper}--\ref{thm:plane} and Corollary~\ref{cor:torsion})}

\begin{proof}[Proof of Theorem~\ref{thm:preper}]
First let $N = 1$. Every $P \in \PrePer(f, \PP^1(K))$ has $\hh_f(P) = 0 \le c(1, d, D)\, M(f, K)$, so Theorem~\ref{thm:nondensity} places $\PrePer(f, \PP^1(K))$ inside the zero locus of a nonzero binary form of degree at most $B(1, d, D)$, yielding
\begin{equation}\label{eq:P1-bound}
\#\PrePer\bigl(f, \PP^1(K)\bigr) \;\le\; B(1, d, D) \;=:\; B_1(d, D),
\end{equation}
and we set $B_{\pre}(1, d, D) := B_1(d, D)$.

Now assume $N \ge 2$, and let $W \subsetneq \PP^N_K$ be the proper forward-invariant reduced closed subscheme from Theorem~\ref{thm:lang}(1), which contains $\PrePer(f, \PP^N(K))$. If $W = \varnothing$, the claim is immediate; otherwise decompose $W_{\Kbar} = \bigcup_{\alpha=1}^t V_\alpha$ into irreducible geometric components ($1 \le t \le b_*$, $\sum_\alpha \deg V_\alpha \le b_*$). Because $f(W) \subseteq W$ and $f$ is finite, each irreducible image $f(V_\alpha)$ has $\dim f(V_\alpha) = \dim V_\alpha$ and lies in some component $V_{\sigma(\alpha)}$ with $\dim V_{\sigma(\alpha)} \ge \dim V_\alpha$. In the resulting directed functional graph on $t \le b_*$ vertices, every vertex enters a directed cycle of length $\ell \le t \le b_*$ within at most $t \le b_*$ steps, so $f^{\circ b_*}(V_\alpha)$ lies in a cyclic component for every $\alpha$. Along any directed cycle, nondecreasing dimension forces equal dimension throughout, so $f(V_{\alpha_j}) = V_{\alpha_{j+1}}$ is surjective; every cyclic component $V$ is therefore $f$-periodic of period $\ell \le b_*$ and degree $\deg V \le b_*$.

Let $\mathcal{E}(f, K)$ be the union of \emph{all} $f$-periodic irreducible geometric components $V$ of $W_{\Kbar}$ satisfying $2 \le \dim V \le N - 1$ (including all such cyclic components above; because $W$ and $f$ are defined over $K$, the set of all $f$-periodic irreducible components of $W_{\Kbar}$ of dimension $\ge 2$ is $\Gal(\Kbar/K)$-stable, so $\mathcal{E}(f, K)$ is defined over $K$ as a closed subscheme, and by maximality of irreducible components of $W_{\Kbar}$ every iterate $f^{\circ j}(V)$ of an $f$-periodic component $V$ is again an irreducible component of $W_{\Kbar}$, forcing $\per_f(V) \le t \le b_*$ as well as $\deg V \le b_*$). For any point $Q \in \PP^N(\Kbar)$, intersecting the pullbacks of $N$ hyperplanes cutting out $\{Q\}$ shows by B\'ezout's theorem \cite[Example~8.4.6]{Ful98} that $\#(f^{\circ b_*})^{-1}(Q) \le d^{N b_*}$. Every $P \in \PrePer(f, \PP^N(K)) \setminus f^{-b_*}(\mathcal{E}(f, K))$ maps under $f^{\circ b_*}$ to a $K$-rational preperiodic point on some cyclic component $V$ of dimension $0$ or $1$. It therefore suffices to bound $\#(\PrePer(f, \PP^N(K)) \cap V(\Kbar))$ for each such component, sum over the at most $b_*$ components, and multiply by $d^{N b_*}$.

\smallskip
\noindent\emph{Case 1 ($\dim V = 0$).} Each $0$-dimensional component contributes at most $1$ point.

\smallskip
\noindent\emph{Case 2 ($\dim V = 1$, period $\ell := \per_f(V) \le b_*$, degree $e := \deg V \le b_*$).} Put $C := V$. (For a fixed map on $\PP^2$ assuming finitely many periodic curves, passing from hypersurface containment to periodic curves and their genus-$0$/$1$ normalizations already appears in \cite[Theorem~10.5 and its proof]{Yap24}; here forward-invariant stabilization yields a map-uniform reduction without any finiteness assumption on periodic curves and bounds all preperiodic points.)
\begin{itemize}[leftmargin=1.5em]
\item \emph{Subcase 2a ($C$ is not defined over $K$).} Pick $\tau \in \Gal(\Kbar/K)$ with $C^\tau \neq C$; every $K$-point of $C$ lies in $C \cap C^\tau$. For $N = 2$, B\'ezout gives $\#(C \cap C^\tau) \le e^2 \le b_*^2$. For $N \ge 3$, fix $p \in C \setminus C^\tau$; since $\dim\Cone_p(C^\tau) \le 2$, a general linear center $\Lambda \subset \PP^N_{\Kbar}$ of dimension $N - 3$ misses $C \cup C^\tau$, misses $\Cone_p(C^\tau)$ (ensuring $\pi(C) \neq \pi(C^\tau)$), and avoids all secants joining distinct points of $C \cap C^\tau$. Linear projection $\pi \colon \PP^N \dashrightarrow \PP^2$ from $\Lambda$ embeds $C \cap C^\tau$ injectively into the intersection of two distinct plane curves of degrees $\le e$, giving $\#(C(\Kbar) \cap \PP^N(K)) \le e^2 \le b_*^2$.

\item \emph{Subcase 2b ($C$ is defined over $K$).} Let $\nu \colon \widetilde{C} \to C$ be the normalization of $C$ over $K$.
\begin{itemize}[leftmargin=1.2em]
\item \emph{Singular points of $C$.} If $N = 2$, the plane arithmetic genus formula gives $\#C^{\sing} \le \binom{e-1}{2} \le b_*^2$. If $N \ge 3$, fix a smooth point $p \in C^{\sm}$; because the closed secant cone $\overline{\Cone}_p(C)$ (which contains the tangent line $T_p C$) has dimension at most~$2$, a general linear center $\Lambda \subset \PP^N_{\Kbar}$ of dimension $N - 3$ misses $C$, misses $\overline{\Cone}_p(C)$ (ensuring $\pi^{-1}(\pi(p)) = \{p\}$ scheme-theoretically, so Nakayama's lemma on the finite morphism $\pi|_C \colon C \to \overline{C}$ gives $\OO_{\overline{C}, \pi(p)} \xrightarrow{\sim} \OO_{C, p}$ and hence birationality of $\pi|_C$), and avoids all secants between distinct singularities of $C$. Thus linear projection $\pi \colon C \to \overline{C} \subset \PP^2$ from $\Lambda$ is a finite birational morphism onto a plane curve of degree $e$. By normality, $\pi$ is an isomorphism over $\overline{C}^{\sm}$, so $C^{\sing}$ injects into $\overline{C}^{\sing}$, giving $\#C^{\sing} \le \binom{e-1}{2} \le b_*^2$.
\item \emph{Smooth $K$-points of $C$.} Every $P \in C^{\sm}(K)$ lifts uniquely to $\widetilde{P} \in \widetilde{C}(K)$, and the return map $f^{\circ \ell}|_C$ lifts uniquely to a finite $K$-morphism $\widetilde{f} \colon \widetilde{C} \to \widetilde{C}$. Comparing degrees in $\widetilde{f}^*(\nu^*\OO(1)) \cong (\nu^*\OO(1))^{\otimes d^\ell}$ (with $\deg(\nu^*\OO(1)) = e \ge 1$) gives $\deg\widetilde{f} = d^\ell \ge 2$. By Riemann--Hurwitz \cite[Corollary~IV.2.4]{Har77},
\[
2g(\widetilde{C}) - 2 \;=\; d^\ell\bigl(2g(\widetilde{C}) - 2\bigr) + \deg R_{\widetilde{f}} \;\ge\; d^\ell\bigl(2g(\widetilde{C}) - 2\bigr),
\]
forcing $g(\widetilde{C}) \in \{0, 1\}$. Moreover, since $\nu$ has finite fibers, every $P \in \PrePer(f, \PP^N(K)) \cap C^{\sm}(K)$ lifts to $\widetilde{P} \in \PrePer(\widetilde{f}, \widetilde{C}(K))$.
\begin{itemize}[leftmargin=1.2em]
\item \emph{Genus $0$:} If $\PrePer(\widetilde{f}, \widetilde{C}(K)) \neq \varnothing$, then $\widetilde{C}(K) \neq \varnothing$ gives $\widetilde{C} \cong_K \PP^1_K$, and \eqref{eq:P1-bound} at degree $d^\ell \le d^{b_*}$ gives $\#\PrePer(\widetilde{f}, \widetilde{C}(K)) \le \max_{1 \le \ell \le b_*} B_1(d^\ell, D)$.
\item \emph{Genus $1$ (Merel-free degree-$4$ Latt\`es reduction):} Suppose $\PrePer(\widetilde{f}, \widetilde{C}(K)) \neq \varnothing$ and fix an origin $O \in \PrePer(\widetilde{f}, \widetilde{C}(K))$, making $E := (\widetilde{C}, O)$ an elliptic curve over $K$. Every finite $K$-morphism $\widetilde{f} \colon E \to E$ of degree $d^\ell \ge 2$ takes the form $\widetilde{f}(x) = \phi(x) + T_0$, where $\phi \in \End_K(E)$ is an isogeny of degree $d^\ell \ge 2$ and $T_0 := \widetilde{f}(O) \in E(K)$. By induction, $\widetilde{f}^{\circ m}(x) - \widetilde{f}^{\circ m}(O) = \phi^{\circ m}(x)$ for all $m \ge 0$. For any $x \in \PrePer(\widetilde{f}, E(K))$, finiteness of both forward orbits provides $m_2 > m_1 \ge 0$ with $\widetilde{f}^{\circ m_2}(x) = \widetilde{f}^{\circ m_1}(x)$ and $\widetilde{f}^{\circ m_2}(O) = \widetilde{f}^{\circ m_1}(O)$, whence
\[
\bigl(\phi^{\circ m_2} - \phi^{\circ m_1}\bigr)(x) \;=\; 0.
\]
Since $\deg(\phi^{\circ m_2}) = d^{\ell m_2} > d^{\ell m_1} = \deg(\phi^{\circ m_1})$, the endomorphism $\phi^{\circ m_2} - \phi^{\circ m_1}$ is a nonzero isogeny, forcing $x \in E(K)_{\tors}$. Now let $\varpi \colon E \to E/\{\pm 1\} \cong_K \PP^1_K$ be the canonical degree-$2$ Weierstrass $x$-coordinate quotient over $K$ (Figure~\ref{fig:plane-geometry}(a)). Because $[2]_E$ commutes with $[-1]_E$, it descends to a degree-$4$ Latt\`es morphism $\psi \colon \PP^1_K \to \PP^1_K$ over $K$, and every torsion point $x \in E(K)_{\tors}$ maps into $\PrePer(\psi, \PP^1(K))$. Applying \eqref{eq:P1-bound} at degree~$4$ yields
\begin{equation}\label{eq:lattes-torsion}
\#\PrePer\bigl(\widetilde{f}, E(K)\bigr) \;\le\; \#E(K)_{\tors} \;\le\; 2\,\#\PrePer\bigl(\psi, \PP^1(K)\bigr) \;\le\; 2\, B_1(4, D).
\end{equation}
\end{itemize}
\end{itemize}
\end{itemize}

Summing Cases~1 and~2 across the at most $b_*$ cyclic components and multiplying by $d^{N b_*}$ yields, for every $N \ge 2$, the computable bound
\[
B_{\pre}(N, d, D) \;:=\; b_*\, d^{N b_*}\!\left(b_*^2 + \max\!\left(1,\; \max_{1 \le \ell \le b_*} B_1(d^\ell, D),\; 2\, B_1(4, D)\right)\right),
\]
proving Theorem~\ref{thm:preper}.
\end{proof}

\begin{proof}[Proofs of Theorem~\ref{thm:plane} and Corollary~\ref{cor:torsion}]
For $N = 2$, no integer satisfies $2 \le \dim V \le N - 1 = 1$, so $\mathcal{E}(f, K) = \varnothing$ in Theorem~\ref{thm:preper}; setting $B_{\plane}(d, D) := B_{\pre}(2, d, D)$ proves Theorem~\ref{thm:plane}. Corollary~\ref{cor:torsion} is the immediate middle-to-right inequality of \eqref{eq:lattes-torsion}.
\end{proof}

\begin{figure}[!htb]
\centering
\resizebox{\textwidth}{!}{%
\begin{tikzpicture}[
    >=Latex,
    font=\small,
    pill/.style={font=\scriptsize, fill=white, fill opacity=0.96, text opacity=1,
      inner xsep=3.2pt, inner ysep=1.7pt, rounded corners=2pt}
]
\begin{scope}[yshift=5.65cm]
  \node[anchor=west, font=\bfseries\small] at (-0.15, 4.45)
    {(a) Genus-$1$ Periodic Curves via Degree-$4$ Latt\`es Quotient (\S\ref{sec:plane}, eq.~\eqref{eq:lattes-torsion})};
  \draw[blue!35!black, rounded corners=4pt, fill=blue!3!white, line width=0.75pt] (-0.15, -0.35) rectangle (17.25, 4.22);
  \begin{scope}[shift={(2.05, 2.25)}, scale=0.80]
    \draw[black!35, ->] (-1.85, 0) -- (2.25, 0) node[right, font=\tiny] {$x$};
    \draw[black!35, ->] (0, -1.85) -- (0, 1.95) node[right=1pt, font=\tiny] {$y$};
    \draw[blue!65!black, line width=1.5pt, smooth, samples=120, domain=-1.324:1.65]
      plot (\x, {sqrt(max(0, \x*\x*\x - \x + 1))});
    \draw[blue!65!black, line width=1.5pt, smooth, samples=120, domain=-1.324:1.65]
      plot (\x, {-sqrt(max(0, \x*\x*\x - \x + 1))});
    \draw[blue!65!black, line width=1.5pt] (-1.324, 0.03) .. controls (-1.328, 0.01) and (-1.328, -0.01) .. (-1.324, -0.03);
    \draw[red!62!black, densely dashed, line width=0.85pt] (0.7, -0.802) -- (0.7, 0.802);
    \draw[<->, red!62!black, thin] (0.95, -0.58) -- (0.95, 0.58) node[pos=0.78, right=1pt, font=\tiny\bfseries, fill=blue!3!white, inner sep=0.8pt] {$[-1]_E$};
    \filldraw[fill=green!62!black, draw=black, thin] (0.7, 0.802) circle (2.8pt) node[above left, font=\scriptsize\bfseries] {$P$};
    \filldraw[fill=green!62!black, draw=black, thin] (0.7, -0.802) circle (2.8pt) node[below left, font=\scriptsize\bfseries] {$-P$};
    \draw[red!50!black, dotted, line width=0.75pt] (-0.6, -1.176) -- (-0.6, 1.176);
    \filldraw[fill=green!62!black, draw=black, thin] (-0.6, 1.176) circle (2.5pt);
    \filldraw[fill=green!62!black, draw=black, thin] (-0.6, -1.176) circle (2.5pt);
    \node[font=\footnotesize\bfseries, text=blue!55!black, align=center] at (-1.28, 1.82) {$E = (\widetilde{C}, O)$\\[-2pt]\tiny\normalfont ($O \in \PrePer$)};
  \end{scope}
  \node[anchor=west, font=\scriptsize, text=black!80] at (0.05, 0.10)
    {$\widetilde{f}(x) = \phi(x) + T_0 \implies \PrePer(\widetilde{f}, E(K)) \subseteq E(K)_{\tors}$};
  \draw[->, line width=1.35pt, green!30!black] (4.45, 2.75) -- (8.10, 2.75)
    node[midway, above=2pt, font=\scriptsize\bfseries, text=green!25!black] {$\varpi : E \xrightarrow{2:1} E/\{\pm 1\} \cong_K \PP^1_K$}
    node[midway, below=2pt, font=\scriptsize, text=black!75] {Weierstrass $x$-coordinate over $K$};
  \node[pill, draw=green!35!black, align=center] at (6.25, 1.38)
    {$[2]_E$ commutes with $[-1]_E$\\[1pt]
     $\implies \varpi \circ [2]_E = \psi \circ \varpi$\\[1pt]
     $(\deg \psi = 4$, Latt\`es over $K)$};
  \begin{scope}[shift={(9.15, 2.25)}]
    \node[anchor=west, font=\footnotesize\bfseries, text=green!25!black] at (-0.10, 1.56) {$\PP^1_K \cong_K E/\{\pm 1\}$};
    \draw[green!30!black, line width=1.6pt] (0.0, 0.35) -- (6.95, 0.35);
    \filldraw[fill=green!62!black, draw=black, thin] (1.20, 0.35) circle (2.8pt) node[below=4pt, font=\scriptsize] {$\varpi(\pm P)$};
    \filldraw[fill=green!62!black, draw=black, thin] (3.55, 0.35) circle (2.8pt) node[below=4pt, font=\scriptsize] {$\varpi(\pm Q)$};
    \filldraw[fill=black!70, draw=black, thin] (6.05, 0.35) circle (2.6pt) node[below=4pt, font=\scriptsize] {$\infty = \varpi(O)$};
    \draw[->, line width=1.10pt, orange!70!black] (1.25, 0.50) .. controls (1.95, 1.15) and (2.80, 1.15) .. (3.50, 0.50);
    \draw[->, line width=1.10pt, orange!70!black] (3.60, 0.50) .. controls (4.45, 1.15) and (5.20, 1.15) .. (6.00, 0.50)
      node[midway, above=2pt, font=\scriptsize\bfseries, text=orange!65!black] {$\psi$ ($\deg 4$, schematic)};
    \node[draw=green!30!black, fill=green!14!white, rounded corners=3pt, line width=0.95pt,
          inner sep=4.5pt, align=center, font=\scriptsize\bfseries, text=green!20!black] at (3.45, -1.42)
      {By Theorem~\ref{thm:nondensity} at $N = 1$ ($\deg = 4$):\\[2pt]
       $\#\PrePer(\widetilde{f}, E(K)) \le \#E(K)_{\tors} \le 2\,B_1(4, D)$\\[1pt]
       \normalfont\scriptsize (Effective; self-contained without Merel's theorem)};
  \end{scope}
\end{scope}
\begin{scope}[yshift=0.0cm]
  \node[anchor=west, font=\bfseries\small] at (-0.15, 5.05)
    {(b) Sharpness Family $f_A([X:Y:Z]) = [X^d : A\,Y(Y-Z)^{d-1} : Z^d]$ ($d=2$, Rem.~\ref{rem:counterexample})};
  \draw[orange!45!black, rounded corners=4pt, fill=orange!3!white, line width=0.75pt] (-0.15, -0.35) rectangle (17.25, 4.72);
  \begin{scope}[shift={(0.65, 0.72)}]
    \node[anchor=west, font=\scriptsize\bfseries, text=black!80] at (0.0, 3.60) {Affine plane $(x, y) = (X/Z, Y/Z)$};
    \draw[black!65, ->] (-0.25, 0) -- (6.55, 0) node[right, font=\scriptsize] {$x$};
    \draw[black!65, ->] (0, -0.35) -- (0, 3.10) node[above, font=\scriptsize] {$y$};
    \draw[green!30!black, line width=1.9pt] (-0.15, 0.0) -- (6.30, 0.0);
    \node[anchor=north west, font=\scriptsize\bfseries, text=green!25!black] at (0.15, -0.10)
      {Invariant line $\{y = 0\}$ ($f_A : (x,0) \mapsto (x^2, 0)$)};
    \draw[orange!78!black, line width=1.6pt] (-0.15, 1.95) -- (6.30, 1.95);
    \draw (-0.08, 1.95) -- (0.08, 1.95) node[left=4pt, font=\scriptsize] {$1$};
    \node[anchor=south west, font=\scriptsize\bfseries, text=orange!65!black] at (2.45, 2.04)
      {Strictly preperiodic $\{y=1\}$};
    \foreach \px/\qx/\lbl/\qlbl in {0.65/1.65/{$P_2$}/{$(4,0)$}, 1.30/3.45/{$P_3$}/{$(9,0)$}, 1.95/5.55/{$P_4$}/{$(16,0)$}} {
      \filldraw[fill=orange!90!black, draw=black, thin] (\px, 1.95) circle (2.5pt) node[above=3pt, font=\tiny\bfseries] {\lbl};
      \filldraw[fill=green!50!black, draw=black, thin] (\qx, 0.0) circle (2.3pt) node[above right=1pt, font=\tiny] {\qlbl};
      \draw[->, thick, blue!55!black] (\px, 1.88) .. controls ({\px+0.35}, 1.05) and ({\qx-0.35}, 0.98) .. (\qx, 0.12);
    }
    \node[font=\scriptsize, text=blue!50!black] at (4.85, 1.25) {$f_A(x,1) = (x^2, 0)$};
  \end{scope}
  \begin{scope}[shift={(8.95, 0.72)}]
    \node[anchor=west, font=\scriptsize\bfseries, text=black!80] at (0.0, 3.60)
      {Canonical height $\hh_{f_A}(P_x) = \log x$ vs.\ $c'M(f_A,\QQ)$};
    \draw[black!75, ->] (0, 0) -- (7.10, 0) node[right, font=\scriptsize] {$x$};
    \draw[black!75, ->] (0, 0) -- (0, 3.05) node[above, font=\scriptsize] {height};
    \fill[red!12] (0, 0) rectangle (6.15, 2.38);
    \draw[red!65!black, densely dashed, line width=1.25pt] (0, 2.38) -- (6.15, 2.38);
    \node[anchor=south east, font=\scriptsize\bfseries, text=red!60!black] at (6.15, 2.42)
      {$c'M(f_A, \QQ) \to \infty$ as $A \to \infty$};
    \draw[orange!80!black, line width=1.45pt, smooth, samples=80, domain=1.0:12.0]
      plot ({0.50*\x}, {0.88*ln(\x)});
    \foreach \k in {2,3,4,5,6,7,8,9,10,11} {
      \filldraw[fill=orange!90!black, draw=black, thin] ({0.50*\k}, {0.88*ln(\k)}) circle (2.0pt);
    }
    \foreach \k in {2,4,6,8,10,12} {
      \draw ({0.50*\k}, 0) -- ({0.50*\k}, -0.09) node[below, font=\tiny] {\k};
    }
    \foreach \yv/\yl in {0.88/1, 1.76/2, 2.64/3} {
      \draw (0, \yv) -- (-0.09, \yv) node[left, font=\tiny] {\yl};
    }
    \node[pill, draw=orange!65!black, text=orange!50!black, align=center, inner xsep=2.6pt, inner ysep=1.2pt] at (4.42, 0.68)
      {$\hh_{f_A}(P_x) = \log x \le c'M$\\[0.5pt]
       \tiny Arbitrarily many small rational points\\[-1.5pt]
       \tiny off periodic curves as $A \to \infty$};
  \end{scope}
\end{scope}
\end{tikzpicture}}
\caption{Geometric mechanisms for periodic curves and sharpness. Panel~(a): on a $K$-defined genus-$1$ periodic curve normalization $E = (\widetilde{C}, O)$ in any $\PP^N$ ($N \ge 2$) with basepoint $O \in \PrePer(\widetilde{f}, E(K))$, every preperiodic point is torsion, and the Weierstrass $x$-coordinate quotient $\varpi \colon E \to E/\{\pm 1\} \cong_K \PP^1_K$ descends $[2]_E$ to a degree-$4$ Latt\`es map $\psi$ (schematic orbit arrows), yielding $\#E(K)_{\tors} \le 2 B_1(4, D)$ without Merel's theorem. Panel~(b): illustrated for $d = 2$ in the affine chart $\{Z = 1\}$ where $y = Y/Z$, the family $f_A([X:Y:Z]) = [X^d : A\,Y(Y-Z)^{d-1} : Z^d]$ of Remark~\ref{rem:counterexample} carries arbitrarily many wandering rational points $P_x = (x, 1)$ with $\hh_{f_A}(P_x) = \log x \le c' M(f_A, \QQ)$ on the strictly preperiodic line $\{y = 1\}$ avoiding every periodic curve.}
\label{fig:plane-geometry}
\end{figure}

\begin{remark}[Necessity of bounded-depth preimages for small-point counts off periodic curves]\label{rem:counterexample}
For preperiodic points on $\PP^2$, no exceptional curves remain in Theorem~\ref{thm:plane}. By contrast, a uniform cardinality bound for all \emph{wandering small points} $\hh_f(P) \le c' M(f, K)$ lying outside periodic curves alone is false without also excluding bounded-depth preperiodic curves. Indeed, for any integer $d \ge 2$ and arbitrarily large integers $A \to \infty$, consider the degree-$d$ morphism $f_A \colon \PP^2 \to \PP^2$ over $\QQ$ defined by
\[
f_A([X : Y : Z]) \;=\; \bigl[X^d : A\, Y(Y - Z)^{d-1} : Z^d\bigr]
\]
(Figure~\ref{fig:plane-geometry}(b)). The three defining forms have no common zero in $\PP^2(\QQbar)$; the fixed locus of $f_A$ is finite (on any positive-dimensional fixed subvariety $V$, $f_A|_V = \id_V$ would force $\OO(d-1)|_V \cong f_A^*\OO(1)|_V \otimes \OO(-1)|_V \cong \OO_V$, contradicting ampleness of $\OO(d-1)|_V$); and the derivative of $f_A$ at the fixed point $[0:0:1]$ has eigenvalue $(-1)^{d-1} A$, forcing $M(f_A, \QQ) \to \infty$ by conjugacy invariance of the finite fixed-point multiplier spectrum and Northcott's theorem. For every integer $x > 1$, the rational point $P_x := [x : 1 : 1]$ maps in one step to $[x^d : 0 : 1]$ on the invariant line $\{Y = 0\}$, has canonical height $\hh_{f_A}(P_x) = \log x$ (producing arbitrarily many rational points with $\hh_{f_A}(P_x) \le c' M(f_A, \QQ)$ as $A \to \infty$), yet lies on the strictly preperiodic line $\{Y = Z\}$ and on \emph{no} $f_A$-periodic irreducible curve (any irreducible periodic curve $C$ of period $\ell \ge 1$ containing $P_x$ would contain the infinite return subsequence $\{f_A^{\circ(m \ell)}(P_x)\}_{m \ge 1} = \{[x^{d^{m \ell}} : 0 : 1]\}_{m \ge 1} \subset \{Y = 0\}$ and hence equal $\{Y = 0\}$, contradicting $P_x \notin \{Y = 0\}$).
\end{remark}

\section{Discussion}\label{sec:discussion}

Overcoming the dimension-$1$ obstruction in arithmetic dynamics required replacing pairwise good-prime collision arguments with an analytic-birational bridge: Ding-properness on $(\PP^N, \omega_{\mathrm{FS}})$ modulo $\PGL_{N+1}(\CC)$ supplies an $\SL_{N+1}$-invariant integral estimate before any balancing transformation, whose local $L^1$-integrability on a simultaneous log resolution becomes a vertical log-discrepancy effectiveness inequality with exact cancellation of all individual point heights. On $\PP^2$, universal Noetherian stabilization and the degree-$4$ Latt\`es reduction then yield effective Morton--Silverman uniform boundedness without appealing to Merel's theorem.

Two natural limitations mark the boundary of this method. First, in dimensions $N \ge 3$, Theorem~\ref{thm:preper} leaves open preperiodic points trapped inside periodic irreducible subvarieties $V \subsetneq \PP^N$ of dimension $2 \le \dim V \le N - 1$ (and bounded degree and period). Unlike periodic curves---whose normalizations are restricted by Riemann--Hurwitz to $\PP^1$ or elliptic curves---a periodic surface or higher-dimensional subvariety need not be isomorphic to projective space (for example, a smooth quadric surface $\PP^1 \times \PP^1 \subset \PP^3$ or a polarized abelian surface). By a theorem of Fakhruddin \cite{Fak03}, full Morton--Silverman uniform boundedness across all projective spaces $\PP^N$ would imply uniform boundedness of rational torsion on all abelian varieties of fixed dimension. One natural route to extending Theorem~\ref{thm:plane} to $\PP^3$ and beyond is to generalize the Ding-properness and balanced-frame engine from $\PP^N$ to bounded-degree polarized varieties admitting polarized endomorphisms:

\begin{openquestion}[Polarized periodic subvarieties and Morton--Silverman in $N \ge 3$]\label{oq:higher-dim}
Let $N \ge 3$, $d \ge 2$, and $D \ge 1$. Can the Ding-properness and $\SL$-invariant frame method be extended to uniformly bounded families of polarized varieties $(V, \mathcal{L})$ of dimension $2 \le \dim V \le N-1$ admitting polarized endomorphisms with polarization multiplier $d^\ell \ge 2$, thereby eliminating the exceptional locus $f^{-b_*}(\mathcal{E}(f, K))$ in Theorem~\ref{thm:preper} and establishing the Morton--Silverman conjecture on $\PP^N$ for all $N \ge 3$?
\end{openquestion}

Second, Theorem~\ref{thm:certificate} renders every constant in Theorems~\ref{thm:nondensity}--\ref{thm:plane} effectively computable by decoupling the existence of Ding-properness constants $\delta, C > 0$ from the algebraic verification of \eqref{eq:cert-div}. Because the search dovetails over birational resolutions and rational parameters without an a priori complexity bound on $\delta$, $C$, the stratification, or the effective outputs of \cite[Theorem~A]{OAI-V}, obtaining explicit quantitative bounds remains open:

\begin{openquestion}[Explicit complexity bounds for $B_{\plane}(d, D)$ and $c'(N, d, D)$]\label{oq:explicit}
Can one obtain explicit quantitative estimates for the Darvas--Rubinstein Ding-properness constants $\delta(N), C(N)$ on $\PP^N$ (together with explicit complexity control of the stratification and of \cite[Theorem~A]{OAI-V}) to turn $B_{\plane}(d, D)$ and $c'(N, d, D)$ into explicit elementary or tower-type functions of $N, d, D$?
\end{openquestion}

Finally, Remark~\ref{rem:counterexample} shows that wandering small points $\hh_f(P) \le c' M(f, K)$ on $\PP^2$ genuinely accumulate along bounded-depth preimages of periodic curves. Indeed, by Theorem~\ref{thm:lang}(1) and flatness of the finite surjective morphism $f^{\circ b_*} \colon \PP^N \to \PP^N$, every point $P \in \PP^N(K)$ with $\hh_f(P) \le c' M(f, K)$ already lies in an $f$-preperiodic proper closed subvariety of uniformly bounded degree, preperiod, and period. For periodic curves ($\dim V = 1$), genus~$0$ is covered by Theorem~\ref{thm:lang}(2) at $N = 1$ while genus~$1$ reduces to Lang's height conjecture on elliptic curves (deduced from Szpiro's conjecture in \cite{HS88}); in both cases, however, these bounds control $\hh_f(P)$ only in terms of the \emph{intrinsic} moduli height of the return map on the normalization $\widetilde{C}$, and do not yield a lower bound in terms of the ambient height $M(f, K)$, which can be inflated transversely without affecting $f^{\circ \ell}|_V$. The same transverse inflation occurs on an $f$-periodic irreducible subvariety $V \subsetneq \PP^N$ of dimension $2 \le \dim V \le N - 1$. Moreover, if $V$ is singular, degenerate (contained in a hyperplane), or not linearly normal, polarized automorphisms of its normalization $\widetilde{V}$ need not descend to ambient $\PGL_{N+1}(K)$, so for smooth, nondegenerate, linearly normal periodic subvarieties (or, more generally, after passing to a complete linear system on $\widetilde{V}$) the minimal $K$-conjugate embedded height isolates the open frontier in $N \ge 3$:

\begin{conjecture}[Uniform dynamical Lang on smooth nondegenerate linearly normal periodic subvarieties]\label{conj:stratified-lang}
Let $N \ge 3$, $d \ge 2$, $D \ge 1$, and $b_0 \ge 1$ be integers. For any $K$-defined smooth, nondegenerate, linearly normal, irreducible subvariety $V \subsetneq \PP^N$ of dimension $2 \le \dim V \le N - 1$ and degree at most $b_0$ equipped with a polarized endomorphism $g \colon V \to V$ of polarization multiplier $d^\ell$ ($g^*\OO_{\PP^N}(1)|_V \cong \OO_{\PP^N}(d^\ell)|_V$, $1 \le \ell \le b_0$), define its minimal $K$-conjugate embedded height
\[
M(V, g, K) \;:=\; 1 + \min_{\gamma \in \PGL_{N+1}(K)} h_{\mathrm{Chow}}\bigl((\gamma \times \gamma)\Gamma_g\bigr),
\]
where $\Gamma_g \subset V \times V$ is the graph of $g$, $h_{\mathrm{Chow}}$ denotes the absolute projective Weil height of the Chow form of a subvariety in $\PP^{(N+1)^2 - 1}$ via the Segre embedding of $\PP^N \times \PP^N$, and the minimum is attained by Northcott's theorem for Chow forms. Then there exists a constant $c_0 = c_0(N, d, D, b_0) > 0$ such that for every number field $K$, every degree-$d$ morphism $f \colon \PP^N \to \PP^N$ over $K$, every $K$-defined $f$-periodic smooth, nondegenerate, linearly normal, irreducible subvariety $V \subsetneq \PP^N$ with $2 \le \dim V \le N - 1$, $\deg V \le b_0$, and period $\ell \le b_0$, and every point $P \in V(\QQbar)$ with $[K(P) : \QQ] \le D$ whose forward orbit under $f^{\circ \ell}|_V$ is Zariski-dense in $V$,
\[
\hh_f(P) \;>\; c_0(N, d, D, b_0)\, M\bigl(V, f^{\circ \ell}|_V, K(P)\bigr).
\]
\end{conjecture}

\section*{Acknowledgments}

This work was done overwhelmingly by AI models, steered by the author in a continuous critical dialogue, variously with Anthropic's Claude, OpenAI's ChatGPT and Google's Gemini. The author stands behind every result and claim in this paper and assumes full responsibility for its correctness.

\appendix

\section{Computable Height Comparisons, Effective Northcott Bounds, and Subfield Discriminant Estimates}\label{app:effective}

This appendix supplies the complete, self-contained algebraic proofs of Lemmas~\ref{lem:macaulay} and~\ref{lem:disc} together with the explicit projective-chart height comparisons, prime-count bounds, and effective Northcott point counts (Lemmas~\ref{lem:app-heights} and~\ref{lem:app-northcott}) used in Theorem~\ref{thm:certificate} and Case~2 of Theorem~\ref{thm:nondensity}.

\subsection{Proof of Lemma~\ref{lem:macaulay} (Uniform Macaulay resultant height comparison)}

\begin{proof}[Proof of Lemma~\ref{lem:macaulay}]
Let $F$ be the resultant-one lift of Lemma~\ref{lem:res-one}, so $\Res(F) = 1$ and $h([1:F]) \le C_F M$ with $M := M(f, K)$. By the triangle inequality on homogeneous degree-$d$ forms, at every place $v$ of a number field containing $F$ and $P$ we have $\|F(P)\|_v \le C'_v \|F\|_v \|P\|_v^d$ (with $C'_v = 1$ at finite places and $C'_v = h_d$ at archimedean places, using $\max$-norms), giving $h(f(P)) \le d\, h(P) + h([1:F]) + \log h_d$.

Conversely, we verify directly over $\ZZ$ that there exist explicit bihomogeneous polynomials $A_{ij} \in \ZZ[\AAA^q][X_0, \dots, X_{n-1}]$ of degree $L_0 - d$ in $X$ and degree $R_{n,d} - 1$ in the coefficients of $F$, with $L_0 := d R_{n,d}$, such that
\begin{equation}\label{eq:macaulay-id}
\Res(F)\, X_i^{L_0} \;=\; \sum_{j=0}^{n-1} A_{ij}(F, X)\, F_j(X) \qquad (0 \le i \le n - 1).
\end{equation}
Indeed, in the localized universal polynomial ring $\ZZ[\AAA^q][X_0, \dots, X_{n-1}][X_i^{-1}]$, replace the coefficient $c_{j,i}$ of $X_i^d$ in each $F_j$ by $\widetilde{c}_{j,i} := c_{j,i} - F_j(X)/X_i^d$; the modified forms $\widetilde{F}_j$ all vanish at $X$, so $\Res(\widetilde{F}) = 0$ identically. Expanding $\Res(F) = \Res(F) - \Res(\widetilde{F})$ as a polynomial in the shifts $F_j(X)/X_i^d$ and clearing denominators by $X_i^{d R_{n,d}}$ produces \eqref{eq:macaulay-id} over $\ZZ$ with $L_0 = d R_{n,d}$ and coefficient degree $R_{n,d} - 1$.

Specializing \eqref{eq:macaulay-id} to $\Res(F) = 1$ and taking $\max$-norms at each place $v$ gives
\[
\|P\|_v^{L_0} \;\le\; C''_v \max(1, \|F\|_v)^{R_{n,d} - 1} \|P\|_v^{L_0 - d} \|F(P)\|_v,
\]
whence $d\, h(P) \le h(f(P)) + (R_{n,d} - 1) h([1:F]) + O_{N,d}(1)$. Combining upper and lower bounds yields $|h(f(P)) - d\, h(P)| \le (d - 1) C_2 M$ for a computable rational $C_2(N, d) \ge 1$, and telescoping $\hh_f(P) = \lim_{m\to\infty} d^{-m} h(f^{\circ m}(P))$ gives
\[
\bigl|h(P) - \hh_f(P)\bigr| \;\le\; \sum_{m=0}^\infty d^{-(m+1)}(d - 1) C_2 M \;=\; C_2 M. \qedhere
\]
\end{proof}

\subsection{Proof of Lemma~\ref{lem:disc} (Degree-bounded subfield discriminant estimate)}

\begin{proof}[Proof of Lemma~\ref{lem:disc}]
When $b = 1$, $E = \QQ$ and $d(E) = 0$, so \eqref{eq:disc-gen} is trivial. Assume $b \ge 2$. Construct a strictly ascending chain of subfields $\QQ = E_0 \subsetneq E_1 \subsetneq \dots \subsetneq E_t = E$ by adjoining one element $\gamma_j \in \Gamma \setminus E_{j-1}$ at each step; because each step at least doubles the degree, $1 \le t \le \lfloor \log_2 b \rfloor \le b - 1$. For $k \ge 0$, let $V_k \subseteq E$ be the $\QQ$-subspace spanned by all monomials in $\gamma_1, \dots, \gamma_t$ of total degree $\le k$. Whenever $V_{k+1} = V_k$, $V_k$ is closed under multiplication by every $\gamma_j$ and thus equals $E$; since $\dim_{\QQ} V_0 = 1$ and $\dim_{\QQ} E = b$, stabilization occurs at some $k \le b - 1$. Hence there is a $\QQ$-basis $\omega_1, \dots, \omega_b$ of $E$ consisting of monomials in $\gamma_1, \dots, \gamma_t$ of total degree at most $b - 1$.

Let $\mathfrak{a} := (\OO_E + \gamma_1\OO_E + \dots + \gamma_t\OO_E)^{-1} \subseteq \OO_E$ be the inverse of the fractional ideal generated jointly by $1, \gamma_1, \dots, \gamma_t$. Then $\mathfrak{a}\gamma_j \subseteq \OO_E$ for all $j$, so $\mathfrak{a}^{b-1}\omega_i \subseteq \OO_E$ for all $i$, i.e., the free $\ZZ$-lattice $\Lambda := \bigoplus_{i=1}^b \ZZ\omega_i$ satisfies $\Lambda \subseteq \mathfrak{a}^{-(b-1)}$. Let $\sigma_1, \dots, \sigma_b \colon E \hookrightarrow \CC$ be all complex embeddings of $E$, and put $M_\ell := \max(1, \max_{1 \le j \le t} |\sigma_\ell(\gamma_j)|)$. Every basis element $\omega_i$ has total degree $\le b - 1$, so $|\sigma_\ell(\omega_i)| \le M_\ell^{b-1}$. Applying Hadamard's inequality to the \emph{rows} (indexed by $\ell = 1, \dots, b$) of the matrix $(\sigma_\ell(\omega_i))_{1 \le \ell, i \le b}$ yields
\[
\bigl|\det(\sigma_\ell(\omega_i))\bigr|^2 \;\le\; \prod_{\ell=1}^b \left(\sum_{i=1}^b |\sigma_\ell(\omega_i)|^2\right) \;\le\; b^b \prod_{\ell=1}^b M_\ell^{2(b-1)}.
\]
Moreover, $\Lambda \subseteq \mathfrak{a}^{-(b-1)}$ gives
\[
|\Disc(\Lambda)| \;=\; \bigl[\mathfrak{a}^{-(b-1)} : \Lambda\bigr]^2 \bigl|\Disc(\mathfrak{a}^{-(b-1)})\bigr| \;\ge\; N(\mathfrak{a})^{-2(b-1)} |\Disc E|,
\]
where at every finite place $v$ of $E$ the valuation of $\mathfrak{a}$ is $\max(0, \max_j (-\ord_v \gamma_j))$, so $N(\mathfrak{a}) = \prod_{v \nmid \infty} \max(1, \max_j |\gamma_j|_v)^{[E_v:\QQ_p]}$. Combining both inequalities, taking logarithms, and dividing by $b$ yields
\begin{align*}
d(E) \;=\; \frac{\log|\Disc E|}{b}
&\;\le\; \log b + \frac{2(b-1)}{b}\sum_{v \in M_E} [E_v : \QQ_w]\log\max\bigl(1, \max_j |\gamma_j|_v\bigr) \\
&\;=\; \log b + 2(b-1)\, h([1:\gamma_1:\dots:\gamma_t])
\;\le\; \log b + 2(b-1) H,
\end{align*}
proving \eqref{eq:disc-gen}. For \eqref{eq:disc-m}, $E = K_0(F, x_1, \dots, x_m) \subseteq K_0 \cdot K(\alpha)$ has degree at most $b_{\max} = [K_0:\QQ] D R_{n,d}$. At most $t \le \lfloor \log_2 b_{\max} \rfloor \le b_{\max} - 1$ affine coordinates from a fixed generator of $K_0$, the $q$ coordinates of $F$, and the affine ratios of $x_1, \dots, x_m$ (each normalized to have one entry~$1$) generate $E$ over $\QQ$, with joint affine height at most $O_{K_0}(1) + h([1:F]) + t(1 + C_2) M \ll_{N,d,D,K_0} M$, yielding \eqref{eq:disc-m}.
\end{proof}

\subsection{Computable projective height comparisons, prime-count bounds, and effective Northcott estimates}

\begin{lemma}[Computable projective height comparisons and prime-count bounds]\label{lem:app-heights}
Let $V$ be a projective variety over a number field $K_0$ with a fixed projective embedding.
\begin{enumerate}[label=\textup{(\arabic*)},leftmargin=2em]
\item Given two tuples of global sections $\mathbf{s} = (s_0, \dots, s_u)$ and $\mathbf{t} = (t_0, \dots, t_v)$ generating the same line bundle $\mathcal{L}$ on $V$, one can effectively compute a rational constant $C(\mathbf{s}, \mathbf{t}) > 0$ such that $|h_{\mathbf{s}}(y) - h_{\mathbf{t}}(y)| \le C(\mathbf{s}, \mathbf{t})$ for all $y \in V(\QQbar)$.
\item Given a finite set of places $S_0$ of $K_0$ containing all archimedean places, a proper model of $V$ over $\OO_{K_0, S_0}$, and an effective Cartier divisor $E = \divis(s_E)$ presented as $\mathcal{L}_1 \otimes \mathcal{L}_2^{-1}$ with explicit generating tuples for $\mathcal{L}_1$ and $\mathcal{L}_2$ (equipped with its closure over $\OO_{K_0, S_0}$), one can effectively compute rational constants $C_E, C'_E > 0$ such that $h_E(y) \ge -C_E$ and $N_{S_0}^{(1)}(\supp(E), y) \le h_E(y) + C'_E$ for all $y \in (V \setminus \supp(E))(\QQbar)$.
\item On any dense open chart where a rational map (such as a stratum inverse to $\mathcal{B}$ or a lift to a log resolution $Y$) is regular, direct substitution computes explicit rational constants $C_{\base}$ and $C_{S, m, k}$ bounding $h_{\partial S} - h_{K_{S,\can}}$ and $h_A$ linearly in $M(f, K)$ plus an explicit additive constant.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) On each standard affine open chart $U_\alpha = \{X_\alpha \neq 0\}$ of $V$, the generating surjection $\OO_{U_\alpha}^{v+1} \twoheadrightarrow \mathcal{L}|_{U_\alpha}$ given by $\mathbf{t}$ is surjective on global sections over $U_\alpha$ by affineness. Hence each $s_i|_{U_\alpha} = \sum_j p_{\alpha, i, j}(X/X_\alpha)\, t_j|_{U_\alpha}$ for polynomials $p_{\alpha, i, j}$ in the affine coordinates. Clearing denominator powers of $X_\alpha$ yields explicit identities $X_\alpha^r s_i = \sum_j P_{\alpha, i, j}\, t_j$ as global sections of $\mathcal{L}(r)$ on $V$, computable by effective module membership or enumeration of polynomial identities over $K_0$ (without requiring projective normality of $V$). At any place $v$ and point $y \in V(\QQbar)$, picking the chart $\alpha$ maximizing $|X_\alpha(y)|_v$ bounds $\max_i |s_i(y)|_v \le C_v \max_j |t_j(y)|_v$ with $C_v = 1$ outside an explicit finite set of places (dividing the denominators in $K_0$ of the coefficients of $P_{\alpha, i, j}$) and explicit archimedean constants from the $\ell^1$-norms of $P_{\alpha, i, j}$. Reversing $\mathbf{s}$ and $\mathbf{t}$ computes $C(\mathbf{s}, \mathbf{t})$; applying this to tensor products and twists makes all rational divisor height comparisons in \eqref{eq:height-lb} and height presentations for \cite[Theorem~A]{OAI-V} effectively computable.

(2) Let $\mathbf{s}_{\mathcal{L}_1}$ and $\mathbf{t}$ generate $\mathcal{L}_1$ and $\mathcal{L}_2$, and form the augmented generating tuple $\widetilde{\mathbf{s}} := (\mathbf{s}_{\mathcal{L}_1},\, s_E\mathbf{t})$ of $\mathcal{L}_1$. Outside an explicit computable finite set $\Sigma_{\mathrm{bad}}$ of bad places of $K_0$ containing $S_0$ (obtained by spreading the generation identities and clearing denominators), $\widetilde{\mathbf{s}}(y)$ is locally primitive in an integral frame; at every good contact prime $v \mid p$ (not lying over $\Sigma_{\mathrm{bad}}$) of a number field $F_y$ defining $y$ (with ramification index $e_v$ and residue degree $f_v$, so $[F_{y,v}:\QQ_p] = e_v f_v$ and $|\pi_v|_v = p^{-1/e_v}$), every entry of $s_E\mathbf{t}(y)$ vanishes modulo $v$ while $\widetilde{\mathbf{s}}(y)$ stays primitive, giving
\[
[F_{y, v} : \QQ_p]\,\log\frac{\max|\widetilde{\mathbf{s}}(y)|_v}{\max|s_E\mathbf{t}(y)|_v}
\;\ge\; [F_{y, v} : \QQ_p]\,\frac{\log p}{e_v}
\;=\; f_v \log p \;=\; \log\#\kappa(v)
\]
at contact places and $\ge 0$ at all good places. The finitely many remaining places of $F_y$ lying over $\Sigma_{\mathrm{bad}} \setminus S_0$ contribute at most $[K_0 : \QQ]^{-1}\sum_{\mathfrak{p} \in \Sigma_{\mathrm{bad}} \setminus S_0} \log\#\kappa(\mathfrak{p})$ to $N_{S_0}^{(1)}(\supp(E), y)$, independently of $F_y$. Summing weighted logarithms over all places of $F_y$ cancels $s_E$ projectively and yields computable $C_E, C'_E$. Part~(3) follows directly by substituting the explicit rational coordinate formulas on the regular chart.
\end{proof}

\begin{lemma}[Effective Northcott bound]\label{lem:app-northcott}
For every $N \ge 1$, $D \ge 1$, and rational $H_0 \ge 0$, one can effectively compute an integer $N_{\North}(N, D, H_0) \ge 1$ such that for every number field $K$ with $[K : \QQ] \le D$,
\[
\#\bigl\{P \in \PP^N(K) : h(P) \le H_0\bigr\} \;\le\; N_{\North}(N, D, H_0).
\]
\end{lemma}

\begin{proof}
Normalizing any nonzero coordinate of $P \in \PP^N(K)$ to~$1$, each remaining affine ratio $\xi \in K$ has degree $e \le D$ and primitive minimal polynomial $a_0\prod_{j=1}^e (X - \xi_j) \in \ZZ[X]$ whose integer coefficients are bounded in absolute value by $2^e \exp(e h(\xi)) < 2^D 3^{\lceil D H_0 \rceil + 1}$ \cite[Proposition~1.6.6 and Lemma~1.6.7]{BG06}. Counting the finitely many resulting integer polynomials and their roots across the $n = N + 1$ standard affine charts gives an explicit computable bound $N_{\North}(N, D, H_0)$.
\end{proof}

{\raggedright\linespread{0.96}\selectfont

}

\end{document}